\documentclass[11pt]{article}
\usepackage[a4paper,top=22mm,bottom=22mm,left=23mm,right=23mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{mathrsfs}
\usepackage[unicode,hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Non-degeneracy and the support of matroid Kazhdan\textendash Lusztig polynomials},pdfauthor={Alice L. L. Gao and Matthew H. Y. Xie},
  pdflang={en},bookmarksdepth=2,bookmarksopen=true,bookmarksopenlevel=1}
\DeclareMathOperator{\si}{si}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Par}{Par}
\newcommand{\OS}{\mathrm{OS}}
\newcommand{\IH}{\mathrm{IH}}
\newcommand{\LL}{\mathcal L}

\newcommand{\Soc}{\operatorname{Soc}}
\newcommand{\st}{\operatorname{St}}
\newcommand{\oo}{\varnothing}
\newcommand{\one}{\mathbf 1}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\del}{\mathbin{\setminus}}
\newcommand{\topdeg}{\lfloor (r-1)/2\rfloor}
\newcommand{\kk}{\mathbb K}
\newcommand{\Nm}{\mathcal N}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\dhat}{\widehat d}
\newcommand{\CC}{\mathcal C}
\newcommand{\BE}{\overline E}
\newcommand{\BC}{\overline{\mathcal C}}
\allowdisplaybreaks[1]

\DeclareMathOperator{\PG}{PG}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{Non-degeneracy and the support of\\
matroid Kazhdan--Lusztig polynomials}
\author{Alice L.~L.~Gao
    \\[4pt]\small School of Mathematics and Statistics
    \\ \small Northwestern Polytechnical University
    \\ \small Xi'an, Shaanxi 710072, P.R. China
    \\ \small\href{mailto:llgao@nwpu.edu.cn}{\texttt{llgao@nwpu.edu.cn}}
  \and Matthew H.~Y.~Xie\thanks{Corresponding author.}
    \\[4pt]\small School of Mathematical Sciences
    \\ \small Tianjin University of Technology
    \\ \small Tianjin 300384, P.R. China
    \\ \small\href{mailto:xie@email.tjut.edu.cn}{\texttt{xie@email.tjut.edu.cn}}}
\date{}
\newcommand{\subjclass}[2][2020]{%
  \begingroup\begin{NoHyper}\renewcommand{\thefootnote}{}%
  \footnotetext{#1 \emph{Mathematics Subject Classification.} #2.}%
  \end{NoHyper}\endgroup}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\@title\par}
    \vspace{9pt}
    \renewcommand{\arraystretch}{0.88}%
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}}
\makeatother
\begin{document}
\maketitle

\begin{abstract}
Let $P_M(t)$ and $Q_M(t)$ denote the Kazhdan--Lusztig polynomial and the
inverse Kazhdan--Lusztig polynomial of a loopless matroid $M$. We prove
that the differences $P_M(t)-P_{M|F}(t)P_{M/F}(t)$ and
$Q_M(t)-Q_{M|F}(t)Q_{M/F}(t)$ have nonnegative coefficients for every
flat $F$ of $M$. From these inequalities we deduce that $P_M(t)$ and
$Q_M(t)$ have the same support, and hence the same degree. We further
prove that this common support is an interval $\{0,1,\ldots,d(M)\}$, and
we characterize $d(M)$ in terms of flags of flats.

If $M$ is a connected matroid of rank $r>0$ representable over a field
of characteristic zero, we prove that $P_M(t)$ and $Q_M(t)$ have degree
$\lfloor(r-1)/2\rfloor$. Moreover, the coefficients of $t^j$ in both
polynomials are at least $r-2j$ for $0<2j<r$. In particular, every
connected regular matroid is non-degenerate, as conjectured by Gedeon,
Proudfoot, and Young. Using intersection cohomology, we show that a
vector space built from the Orlik--Solomon algebras of contractions has
dimension $[t^j]Q_M(t)$. We construct nonzero classes in this space by
interpolation on bases and deduce the lower bound $r-2j$ by contracting
points successively while preserving connectedness.

For all loopless paving matroids we determine $d(M)$ without any
assumption of representability. Finally, although $Q_M(t)$ has no
internal zeros, the sequence of its coefficients need not be unimodal.
We construct infinitely many simple connected matroids $M$ of rank $11$
with $[t]Q_M(t)>[t^2]Q_M(t)<[t^3]Q_M(t)$.
\end{abstract}
\makeatletter
\renewcommand*\l@section[2]{\vskip 3.5pt\@dottedtocline{1}{0em}{2em}{#1}{#2}}
\makeatother
{\small\tableofcontents}
\clearpage
\setlength{\abovedisplayskip}{9pt plus 3pt minus 5pt}
\setlength{\belowdisplayskip}{\abovedisplayskip}

\section{Introduction}

Let $M$ be a connected matroid of rank $r>0$ representable over a field
of characteristic zero. We prove that the Kazhdan--Lusztig polynomial of
$M$ and its inverse Kazhdan--Lusztig polynomial both have degree
$\topdeg$. In particular, every connected regular matroid is
non-degenerate, as conjectured by Gedeon, Proudfoot, and
Young~\cite[Conjecture~2.5]{GPY}. For an arbitrary loopless matroid, we
prove that the two polynomials have the same support and that this
support is an interval starting at zero.

Throughout the paper, all matroids are finite and loopless unless we
state otherwise, and $M$ denotes a matroid of rank $r$ on a ground set
$E$ with lattice of flats $\LL(M)$. Elias, Proudfoot, and
Wakefield~\cite[Theorem~2.2]{EPW} introduced the Kazhdan--Lusztig
polynomial $P_M(t)$, and Gao and Xie~\cite[Theorems~1.2 and~1.3]{GX}
defined the inverse Kazhdan--Lusztig polynomial $Q_M(t)$ by inversion in
the incidence algebra of $\LL(M)$. Both polynomials are $1$ in rank zero
and have degree less than $r/2$ for $r>0$. Braden, Huh, Matherne,
Proudfoot, and Wang proved that all coefficients of
$P_M(t)$~\cite[Theorem~1.2(1)]{SH} and of
$Q_M(t)$~\cite[Theorem~1.5]{SH} are nonnegative. Write
$p_j(M)=[t^j]P_M(t)$ and $q_j(M)=[t^j]Q_M(t)$, with $p_j(M)=q_j(M)=0$
for $j<0$.

Following Gedeon, Proudfoot, and Young~\cite{GPY}, we say that $M$ is
\emph{non-degenerate} if $r=0$ or if $r>0$ and $\deg P_M(t)=\topdeg$. A
connected matroid can have $\deg P_M(t)$ arbitrarily far from $\topdeg$.
For example, the projective geometry $\PG(r-1,q)$ over $\mathbb F_q$ is
connected for $r\ge3$, yet its lattice of flats is modular and hence
$P_{\PG(r-1,q)}(t)=1$~\cite[Proposition~2.14]{EPW}. More generally, we
ask which degrees $j$ with $0\le 2j<r$ have $p_j(M)>0$ or $q_j(M)>0$,
and whether the answer is the same for $P_M(t)$ and $Q_M(t)$.

Xie and Zhang~\cite[Conjecture~4.2]{XZ} conjectured that $P_M(t)$ and
$Q_M(t)$ have the same degree. Elias, Proudfoot, and
Wakefield~\cite[Conjecture~2.5]{EPW} conjectured that the coefficients
of $P_M(t)$ form a log-concave sequence with no internal zeros, and Gao
and Xie~\cite[Conjecture~4.2]{GX} made the same conjecture for $Q_M(t)$.
Although log-concavity can fail for both
polynomials~\cite{ChengLiu,Bad}, we prove that neither polynomial has
internal zeros.

To compare the supports of $P_M(t)$ and $Q_M(t)$, consider a flag
$\mathcal F$ of flats of $M$ and its successive minors
\[
 \mathcal F\colon\ \oo=F_0<F_1<\cdots<F_m=E,\qquad
 K_i=(M|F_i)/F_{i-1}.
\]
We expand the convolution inverse over flags and obtain
\begin{equation}\label{inversion}
 Q_M(t)=\sum_{\mathcal F}(-1)^{r+m}\prod_{i=1}^m P_{K_i}(t),
\end{equation}
where the sum runs over all flags $\mathcal F$ from $\oo$ to $E$ and $m$
is the length of $\mathcal F$. The same formula holds with $P$ and $Q$
interchanged. Since $(-1)^{r+m}$ alternates in sign with $m$, terms from
flags of different lengths can cancel in \eqref{inversion}, so we bound
each product $\prod_{i=1}^m P_{K_i}(t)$ by $P_M(t)$ and $\prod_{i=1}^m
Q_{K_i}(t)$ by $Q_M(t)$ coefficientwise.

Write $A(t)\succeq B(t)$ when $A(t)-B(t)$ has nonnegative coefficients.
Braden, Huh, Matherne, Proudfoot, and Wang proved $P_M(t)\succeq
P_{M/F}(t)$ for every nonempty flat $F$ of $M$~\cite[Theorem~1.4]{SH}
and established $Z_M(t)\succeq Z_{M|F}(t)Z_{M/F}(t)$ for the
$Z$-polynomial~\cite[Corollary~1.22]{Parity}. We prove the product
inequality for $P_M(t)$ and $Q_M(t)$ as well.

\begin{theorem}\label{product}
For every flat $F$ of a loopless matroid $M$ we have
\[
 P_M(t)\succeq P_{M|F}(t)P_{M/F}(t),\qquad
 Q_M(t)\succeq Q_{M|F}(t)Q_{M/F}(t).
\]
\end{theorem}

When we apply Theorem~\ref{product} along $\mathcal F$, we obtain
$P_M(t)\succeq\prod_{i=1}^m P_{K_i}(t)$ and $Q_M(t)\succeq\prod_{i=1}^m
Q_{K_i}(t)$. If $p_j(M)=0$, then $[t^j]\prod_{i=1}^m P_{K_i}(t)=0$ for
every flag $\mathcal F$, so $q_j(M)=0$ by \eqref{inversion}. By
symmetry, $p_j(M)$ and $q_j(M)$ vanish for the same indices $j$. Let
$\supp A(t)$ denote the set of exponents with nonzero coefficients in
$A(t)$. Using the minimal Rouquier complex of $M$, we show that this
common support has no internal zeros.

\begin{theorem}\label{support}
For every loopless matroid $M$ there is a nonnegative integer $d(M)$
such that
\[
       \supp P_M(t)=\supp Q_M(t)=\{0,1,\ldots,d(M)\}.
\]
\end{theorem}

To find the right endpoint $d(M)$, we examine which minors of $M$ of odd
rank are non-degenerate. When $r=2b+1$ is odd, a product over a flag of
length $m\ge2$ in \eqref{inversion} has degree at most $(r-m)/2<b$, and
hence only the flag $\oo<E$ of length one can contribute to the
coefficient of $t^b$. Thus $p_b(M)=q_b(M)$, as noted by
Vecchi~\cite[Theorem~4.1]{Vecchi}. We follow Braden and
Vysogorets~\cite[Definition~2.6]{BV} in setting $\tau(M)=p_b(M)$ when
$r=2b+1$ and $\tau(M)=0$ when $r$ is even. In odd rank, $M$ is
non-degenerate if and only if $\tau(M)>0$.

A flag $\mathcal F$ is called \emph{admissible} if all of its successive
minors $K_i$ have odd rank and are non-degenerate, and $\lambda(M)$
denotes the minimum length of an admissible flag of $M$. Since
$P_K(t)=1$ whenever $r(K)=1$, all maximal chains of flats are
admissible, while in rank zero the unique flag has length zero. Along an
admissible flag of length $m=r-2j$, the degrees of the factors
$P_{K_i}(t)$ or $Q_{K_i}(t)$ sum to $j$, and Theorem~\ref{product} gives
\begin{equation}\label{weights}
       \min\{p_j(M),q_j(M)\}\ge\prod_{i=1}^m\tau(K_i)>0.
\end{equation}
We show that the existence of such a flag is also necessary for
$p_j(M)>0$.

\begin{theorem}\label{flagchar}
Let $M$ be a loopless matroid of rank $r$. For $j\ge0$ we have
$p_j(M)>0$ if and only if $M$ has an admissible flag of length $r-2j$.
In particular,
\[
                         d(M)=\frac{r-\lambda(M)}2.
\]
\end{theorem}

For $r>0$, we ask when $d(M)$ attains its maximum possible value
$\topdeg$. Ferroni and Vecchi~\cite[Theorem~4.4]{FV} proved that every
matroid with a free basis is non-degenerate, and Ferroni, Nasr, and
Vecchi~\cite[Corollary~4.7]{FNV} extended their result to matroids with
a free subset containing a basis.

For regular matroids, having a free subset is restrictive, since a
regular matroid with a free subset is the cycle matroid of a cycle with
parallel copies allowed on at most one edge~\cite[Proposition~4.8]{FNV}.
While preparing this paper we learned that Fang~\cite[Theorem~A]{Fang}
had independently proved non-degeneracy for connected regular matroids
of rank at most eight and for certain trees of $2$-sums of regular
matroids. Every regular matroid is representable over $\QQ$, so we
settle the conjecture of Gedeon, Proudfoot, and Young by proving
non-degeneracy for all connected matroids representable in
characteristic zero.

\begin{theorem}\label{charzero}
Let $M$ be a connected matroid of rank $r>0$ representable over a field
of characteristic zero. Then
\[
                         \deg P_M(t)=\deg Q_M(t)=\topdeg.
\]
\end{theorem}

In particular, the cycle matroid of every $2$-connected loopless graph
is non-degenerate. For $M$ as in Theorem~\ref{charzero} and any nonempty
proper flat $F$, we show in Theorem~\ref{strict} that both
$P_M(t)-P_{M|F}(t)P_{M/F}(t)$ and $Q_M(t)-Q_{M|F}(t)Q_{M/F}(t)$ have
positive coefficients in all degrees $j$ with $0<2j<r$. When $F$ is a
hyperplane, the coefficient of $t^j$ in each difference is at least
$r-2j$ by Theorem~\ref{strict}, and hence
\[
                    p_j(M)\ge r-2j,\qquad q_j(M)\ge r-2j\qquad(0<2j<r).
\]

More generally, suppose that $M$ is representable over a field of
characteristic zero and has $o$ connected components of odd rank and $e$
of even rank. Since $P_M(t)$ and $Q_M(t)$ are multiplicative on direct
sums, Theorems~\ref{flagchar} and~\ref{charzero} give
\[
          d(M)=\frac{r-o-2e}{2},\qquad \lambda(M)=o+2e.
\]

A matroid is \emph{paving} if every circuit has size at least the rank
of the matroid, and we determine $d(M)$ for all paving matroids without
any representability hypothesis. For a paving matroid $M$ of rank
$r\ge4$ on $n>r$ elements, Xie and Zhang~\cite[Proposition~4.3]{XZ}
showed that $q_j(M)>0$ for $0\le j<\topdeg$, and a characterization of
those sparse paving matroids with $\deg P_M(t)<\topdeg$ is known as
well~\cite[Theorem~5.2]{XZZ}. Thus we need only decide when the
coefficient in degree $\topdeg$ is nonzero.

\begin{theorem}\label{thm:paving}
Let $M$ be a paving matroid of rank $r\ge4$ on $n>r$ elements. Then
\[
 d(M)=
 \begin{cases}
  \lfloor(r-1)/2\rfloor,&\text{if $M$ has no coloops},\\
  \lfloor(r-2)/2\rfloor,&\text{if $M$ has a coloop}.
 \end{cases}
\]
\end{theorem}

Thus a paving matroid of rank $r\ge4$ on $n>r$ elements fails to be
non-degenerate if and only if $r$ is odd and $M$ has a coloop. The rank
hypothesis $r\ge4$ is sharp. In rank three, $M$ is simple and $p_1(M)$
is the number of lines minus the number of
points~\cite[Proposition~2.12]{EPW}. By the theorem of de Bruijn and
Erd\H{o}s~\cite[Theorem~1]{dBE}, a coloopless paving matroid of rank
three is degenerate if and only if it is a finite projective plane. When
$n=r$, we have $M=U_{r,r}$ with $P_M(t)=Q_M(t)=1$, where $U_{r,n}$
denotes the uniform matroid of rank $r$ on $n$ elements.

Although $P_M(t)$ and $Q_M(t)$ have no internal zeros by
Theorem~\ref{support}, their coefficients need not be unimodal. Examples
where $P_M(t)$ fails to be unimodal were found by Cheng and
Liu~\cite{ChengLiu}. Badalov~\cite[Theorem~C]{Bad} proved that any
nonempty finite subset of $\{2,3,\ldots\}$ occurs as the set of indices
$j$ where $q_j(M)^2<q_{j-1}(M)q_{j+1}(M)$, although in his constructions
the sequence of coefficients of $Q_M(t)$ is strictly decreasing and
hence unimodal. We show that the coefficients of $Q_M(t)$ can have a
strict local minimum.

\begin{theorem}\label{valley}
There are infinitely many pairwise nonisomorphic simple connected
matroids $M$ of rank $11$ for which $q_1(M)>q_2(M)<q_3(M)$.
\end{theorem}

We turn now to the proofs, starting with Theorem~\ref{product}. To prove
the inequality for $P_M(t)$, we extend maps of graded modules from upper
sets of flats to $\LL(M)$. At $\oo$, we obtain a graded surjection from
the stalk of $\IH(M)$ onto the tensor product of the stalks of
$\IH(M|F)$ and $\IH(M/F)$. For $Q_M(t)$, we rewrite \eqref{inversion} as
a sum over flags in which each successive minor $K$ contributes a
polynomial $D_e(K;t)$ depending on a chosen element $e\in E(K)$. When
$0\le 2i<r(K)$, we form the parallel connection $\Par_e(K,R)$ with a
projective geometry $R$ of suitable rank and check that
$\tau(\Par_e(K,R))$ is a positive multiple of $[t^i]D_e(K;t)$.

We use the same formula for parallel connections to construct the
matroids in Theorem~\ref{valley}. In Corollary~\ref{inverseproducts} we
apply the corresponding flag expansion to the inverse $Z$-polynomial
$Y_M(t)$ and show that for every flat $F$, the coefficients of
$Y_M(t)-Y_{M|F}(t)Y_{M/F}(t)$ in degrees $0$ through $r$ are
nonnegative, symmetric, and unimodal. Thus $Y_M(t)$ has unimodal
coefficients, as conjectured by Gao, Ruan, and
Xie~\cite[Conjecture~1.4]{GRX}.

To build admissible flags and show that the support is an interval, we
look at the two differentials adjacent to a single term in the minimal
Rouquier complex of $M$. Let
\[
 \Sigma_j(M)=\sum_{b\ge0}\ \sum_{r(F)=2b+1}\tau(M|F)q_{j-b}(M/F)
\]
for $r>0$. From the incoming differential on stalks we see that
$q_j(M)\le\Sigma_j(M)$ when $0\le 2j<r$. Whenever $q_j(M)>0$, there is a
flat $F$ of odd rank $2b+1$ with $\tau(M|F)q_{j-b}(M/F)>0$, and we
obtain an admissible flag of $M$ with first nonempty flat $F$ by
adjoining $\oo$ to an admissible flag of $M/F$. From the outgoing
differential on costalks we obtain $q_j(M)\le\Sigma_{j-1}(M)$ for
$0<2j<r$. Since no term in $\Sigma_{j-1}(M)$ exceeds $q_{j-1}(M)$ by
Theorem~\ref{product}, we have $q_{j-1}(M)>0$ whenever $j>0$ and
$q_j(M)>0$.

When $r>0$ is even, $M$ is non-degenerate if and only if it has an
admissible flag of length two by Theorem~\ref{flagchar}. In odd rank
$r=2d+1$, no nonempty proper flat $F$ can give degree $d$, since one of
$r(F)$ and $r-r(F)$ is even and
\[
         \deg\bigl(P_{M|F}(t)P_{M/F}(t)\bigr)\le d-1
                        \qquad(\oo<F<E),
\]
with the same bound for $Q_{M|F}(t)Q_{M/F}(t)$. Since $p_d(M)=q_d(M)$ in
rank $2d+1$, non-degeneracy of $M$ is equivalent to $q_d(M)>0$.

To prove positivity in odd rank by induction on $r$, we work in all
allowed degrees and construct a vector space $B_j(M)$ of dimension
$q_j(M)$ for every integer $j$ with $0\le 2j<r$. Coron~\cite[Lemma~5.7
and Theorem~5.8]{Cor} gave cohomological interpretations of the
coefficients of $P_M(t)$ and $Q_M(t)$ using complexes indexed by flags.
We define the relations in $B_j(M)$ from Orlik--Solomon residues on
contractions and use the fibers of $\IH(M)$ to prove exactness of the
complexes computing $\dim B_j(M)=q_j(M)$. The space $B_0(M)$ is the top
graded piece $O_M$ of $\OS(M)$. For $0<2j<r$, the space $B_j(M)$ is a
quotient of a direct sum in which each proper flat $F$ contributes
$q_{r(F)-j}(M|F)$ copies of $O_{M/F}$.

Suppose now that $M$ is connected and represented over a field of
characteristic zero by columns spanning a vector space $V_M$. Write
$V_F\subseteq V_M$ for the span of $F\subseteq E$. A linear map
$\gamma\colon V_M\to O_M$ is \emph{normal} if the $L$-component of
$\partial\gamma(z)$ is zero for all hyperplanes $L$ of $M$ and all
vectors $z\in V_L$. The space of normal maps has dimension equal to
Crapo's beta invariant $\beta(M)$, and every nonzero normal map is
injective.

Given a nonzero vector $z\in V_M$, in each copy of $O_{M/F}$ for $F<E$
we evaluate normal maps for $M/F$ at the image of $z$ in $V_M/V_F$. Let
$\varepsilon_d(M,z)$ denote the dimension of the subspace of $B_d(M)$
spanned by these values. At $d=0$ we have
$\varepsilon_0(M,z)=\beta(M)>0$. By induction on $r$, we prove that
\[
         \varepsilon_d(M,z)>0\qquad(0\le 2d<r,\ 0\ne z\in V_M).
\]
To carry out this induction, we need all degrees $0\le 2d<r$ and all
nonzero vectors $z\in V_M$ at once. Even if we begin with $d=\topdeg$
and a column of $M$, in the minors we encounter smaller degrees and
vectors that are not multiples of any column.

When $d>0$, we pass to the simplification of $M$ and choose a flat $X$
that is maximal among flats for which $M|X$ is connected and $z\notin
V_X$. Then $M/X$ is also connected, and in odd rank $r=2d+1$ we have
either $r(X)\le d$ or $r(X)\ge r-d$.

If $r(X)\le d$, we lift a class of degree $d-r(X)$ from $M/X$ to $M$.
Since $X$ is maximal, any flat $G$ of $M/X$ whose span in $V_M/V_X$ does
not contain the image of $z$ satisfies $M|(X\cup
G)=(M|X)\oplus((M/X)|G)$, and hence the boundary relations over $X\cup
G$ split between $X$ and $G$. On the other hand, if $r(X)=r-d+j$ with
$j\ge0$, we combine a class of degree $j$ on $M|X$ with interpolation
over the bases of $M/X$. The columns in a basis of $M/X$ span the image
of a linear section of $V_M\to V_M/V_X$. The columns outside $X$ do not
all lie in a single complement to $V_X$ since $M$ is connected, and
hence these linear sections are not all equal. We pair these linear
sections with cycles of bases of $M/X$ to obtain nonzero classes in
$B_d(M)$.

When $r(X)=r-d$ and both $M|X$ and $M/X$ are connected, we obtain
\[
                     q_d(M)\ge\beta(M|X)\beta(M/X).
\]
For general degrees $0<2d<r$, where $d<r(X)<r-d$ can occur, we combine
lifting and interpolation with products of classes from $M|X$ and $M/X$
and treat the remaining cases in Section~\ref{nondeg}.

In each of these constructions, the main technical step is to show that
the classes we build remain nonzero modulo the defining relations of
$B_d(M)$. To control which flats appear, we identify $B_d(M)$ with a
homology group of a truncated complex supported on proper flats. When we
contract elements outside a flat, independent subsets of that flat can
become dependent under the induced linear projection, and composite
comparison maps formed in different orders agree only up to chain
homotopy. We construct higher homotopies across larger independent sets
and use a vanishing theorem for the resulting total complex to detect
nonzero classes in $B_d(M)$.

In Theorem~\ref{pointrank} we show that if a point $e$ of $M$ is
represented by a column vector denoted again by $e$, then
$[t^j]D_e(M;t)=\varepsilon_j(M,e)$ for $0\le 2j<r$. When $M$ is
connected, we obtain $[t^j]D_e(M;t)>0$, and by contracting points of $M$
one by one we deduce the strict inequality for $Q_M(t)$ in
Theorem~\ref{strict} from the flag expansion.

In the proof of Theorem~\ref{thm:paving}, the main case is that of odd
rank $r\ge5$ without coloops. There we pick a basis of $M$ uniformly at
random, remove two distinct elements separately, and compare the sizes
of the hyperplanes spanned by the two $(r-1)$-element subsets.

We prove Theorem~\ref{product} for $P_M(t)$ in Section~\ref{modules},
and in Section~\ref{flags} we prove Theorem~\ref{product} for $Q_M(t)$
along with Theorems~\ref{support} and~\ref{flagchar}. The spaces
$B_d(M)$ are constructed in Section~\ref{scalar}. After developing
products over a flat and higher homotopies for projections in
Sections~\ref{products} and~\ref{sec:higher-homotopies}, we prove
Theorems~\ref{charzero}, \ref{pointrank}, and~\ref{strict} in
Section~\ref{nondeg}. In Section~\ref{jointsec} we study simultaneous
lifts of classes from several point contractions and derive further
lower bounds on $\tau(M)$ in odd rank. Theorems~\ref{thm:paving}
and~\ref{valley} are proved in Sections~\ref{sec:paving}
and~\ref{shape}.

\section{Intersection cohomology and restriction to flats}\label{modules}

Let $F$ be a flat of a loopless matroid $M$. Since the intersection
cohomology module $\IH(M)$ maps onto its fiber at $F$, we obtain
$P_M(t)\succeq P_{M/F}(t)$ when we pass to stalks. In this section we
prove the product inequality $P_M(t)\succeq P_{M|F}(t)P_{M/F}(t)$ by
extending degree-zero maps that are defined on the fibers over an upper
set of flats and commute with restrictions and inclusions.

\subsection{Stalks, costalks, and fibers}

For a matroid $M$, we write $E(M)$ for its ground set, $\LL(M)$ for its
lattice of flats, and $r_M(X)$ or $r(X)$ for the rank of a subset
$X\subseteq E(M)$, with $r(M)=r_M(E(M))$. A \emph{point} of $M$ is a
flat of rank one, or equivalently a parallel class, and we often denote
a point by a representative element. For $p\in E(M)$ we write
$X+p=X\cup\{p\}$ and $X-p=X\setminus\{p\}$. When $F$ is a flat of $M$,
the contraction $M/F$ is loopless, and we keep all labels outside $F$ in
$M/F$ unless we pass to its simplification $\si(M/F)$.

Over $\QQ$, the graded M\"obius algebra of $M$ has the basis
$\{y_F:F\in\LL(M)\}$ with $\deg y_F=r(F)$ and unit $y_\oo=1$, where
$y_Fy_G=y_{F\vee G}$ whenever $r(F\vee G)=r(F)+r(G)$ and $y_Fy_G=0$
otherwise. If we write $y_p=y_{\cl_M\{p\}}$ for $p\in E(M)$, then $y_F$
is the product of the elements $y_p$ over any basis of $F$. For a graded
module $U$ over the graded M\"obius algebra, we define its stalk and
costalk at $\oo$ by
\[
     \st U=U\big/\sum_p y_p U,\qquad
     \Soc U=\bigcap_p\ker y_p,
\]
so that the costalk is the socle of $U$.

The intersection cohomology module $\IH(M)$ contains the graded M\"obius
algebra as a submodule with $\IH(M)^0=\QQ 1$. Poincar\'e duality for
$\IH(M)$~\cite[Theorem~1.6(1)]{SH} equips $\IH(M)$ with a perfect
symmetric pairing in complementary degrees summing to $r(M)$ with
respect to which every operator $y_p$ is self-adjoint, and since
$y_{E(M)}1\ne0$ we normalize this pairing so that $(1,y_{E(M)}1)=1$. By
a theorem of Braden, Huh, Matherne, Proudfoot, and
Wang~\cite[Theorem~1.9]{SH}, the Hilbert series of $\st\IH(M)$ and
$\IH(M)$ are given by
\begin{equation}\label{ih}
 \operatorname{Hilb}\st \IH(M)=P_M(t),\qquad
 \operatorname{Hilb}\IH(M)=Z_M(t)
   =\sum_{F\in\LL(M)}t^{r(F)}P_{M/F}(t),
\end{equation}
where $Z_M(t)$ denotes the $Z$-polynomial introduced by Proudfoot, Xu,
and Young~\cite[Definition~2.1]{PXY}. Set $S(M)=\Soc\IH(M)$.

\begin{lemma}\label{socle}
The pairing on $\IH(M)$ identifies $S(M)^j$ with the dual of
$(\st\IH(M))^{r(M)-j}$. In particular,
\begin{equation}\label{soc}
 \dim S(M)^j=p_{r(M)-j}(M),\qquad
 S(M)^j=0\quad(r(M)>0,\ 2j\le r(M)).
\end{equation}
When $r(M)=2b+1$, the first possibly nonzero component of the socle is
$S(M)^{b+1}$, of dimension $\tau(M)$.
\end{lemma}

\begin{proof}
Since all operators $y_p$ are self-adjoint under the pairing, the
subspace $\sum_p y_p\IH(M)$ has orthogonal complement equal to
$\bigcap_p\ker y_p=S(M)$. Both \eqref{soc} and the assertion in odd rank
then follow directly from \eqref{ih} and the degree bound on $P_M(t)$.
\end{proof}

To compare the stalks of $M$, $M|F$, and $M/F$, we work with fibers of
graded modules. For any flat $F$ of $M$, the \emph{fiber} of a graded
module $U$ at $F$ is the graded vector space $U_F$ defined by
$U_F^j=(y_FU)^{j+r(F)}$, so that $U_\oo=U$. The operators $y_p$ with
$p\notin F$ make $U_F$ a module over the graded M\"obius algebra of
$M/F$, since for any subset $J\subseteq E(M)\setminus F$ the product
$y_F\prod_{p\in J}y_p$ equals $y_{\cl_M(F\cup J)}$ when $J$ is
independent in $M/F$ and is zero when $J$ is dependent in $M/F$. For
$U=\IH(M)$, we identify $\IH(M)_F$ with $\IH(M/F)$ as graded modules,
taking the identity map at $F=\oo$ and using for $F\ne\oo$ the
isomorphism
\[
 y_F\IH(M)\simeq\IH(M/F)\langle r(F)\rangle
\]
that places the unit on the right-hand side in degree $r(F)$%
~\cite[Lemma~6.2(1), Theorem~3.21, and Remark~3.22]{SH}.

Whenever $F\le G$ in $\LL(M)$, we have a restriction map $\rho_G^F$ and
an inclusion map $\iota_G^F$ between fibers given by
\[
 \begin{array}{rlll}
  \rho_G^F\colon &U_F\longrightarrow U_G,& y_Fv\longmapsto y_Gv
       &\text{of degree }0,\\
  \iota_G^F\colon &U_G\longrightarrow U_F,& y_Gv\longmapsto y_Gv
       &\text{of degree }r(G)-r(F).
 \end{array}
\]
Since any basis of $F$ extends to a basis of $G$, we can factor $y_G$
through $y_F$ in the graded M\"obius algebra, and hence $\rho_G^F(y_Fv)$
depends only on $y_Fv$ and not on $v$. Along flags of flats, $\rho$ and
$\iota$ both compose transitively. At $F=\oo$ we drop the superscript
and write $\rho_G$ and $\iota_G$.

When $U=\IH(M)$, we define a symmetric pairing on $\IH(M)_F$ in
complementary degrees summing to $r(M)-r(F)$ by setting
$(y_Fv,y_Fw)_F=(v,y_Fw)$. From $\ker y_F=(y_F\IH(M))^\perp$ we see that
this pairing is well defined and perfect, and under these pairings on
fibers the maps $\rho_G^F$ and $\iota_G^F$ are mutually adjoint. If $U$
is any graded module and $G,H\ge F$ are flats, we have
\begin{equation}\label{commute}
 \rho_G^F\iota_H^F=
 \begin{cases}
  \iota_{G\vee H}^G\rho_{G\vee H}^H,&r(G)+r(H)=r(F)+r(G\vee H),\\
  0,&\text{otherwise}.
 \end{cases}
\end{equation}
To verify \eqref{commute}, we extend a basis of $F$ to a basis of $G$.
The elements added to the basis of $F$ span $G\vee H$ over $H$, and they
are independent in $M/H$ if and only if $r(G\vee H)-r(H)=r(G)-r(F)$.
Once we fix a graded linear projection onto the socle in every fiber of
$\IH(M)$, all restriction maps between these fibers simultaneously take
the form of coordinate projections.

\begin{lemma}\label{coordinates}
Identify each fiber $\IH(M)_G$ with $\IH(M/G)$ and choose a graded
linear projection $\pi_G$ onto its socle $S(M/G)$. For every flat $F$
the map
\begin{equation}\label{coords}
 \IH(M)_F\xrightarrow{\ \sim\ }\bigoplus_{G\ge F} S(M/G),
 \qquad v\longmapsto (\pi_G\rho_G^F v)_{G\ge F}
\end{equation}
is an isomorphism of graded vector spaces. In these coordinates
$\rho_H^F$ for $H\ge F$ is the projection onto the summands indexed by
$G\ge H$.
\end{lemma}

\begin{proof}
Suppose that $v\in\IH(M)_F$ is nonzero, and choose a maximal flat $G\ge
F$ with $\rho_G^F v\ne0$. For all $p\notin G$ we have $\rho_{G\vee p}^F
v=0$, and hence all generators $y_p$ of $M/G$ annihilate $\rho_G^F v$.
Thus $\rho_G^F v$ lies in $S(M/G)$ and $\pi_G\rho_G^F v=\rho_G^F v\ne0$,
which proves that \eqref{coords} is injective. From \eqref{ih} and
\eqref{soc} we see that both sides of \eqref{coords} have dimension
$Z_{M/F}(1)$, and hence \eqref{coords} is an isomorphism. Whenever $G\ge
H\ge F$ we have $\pi_G\rho_G^H\rho_H^F=\pi_G\rho_G^F$, which gives the
stated formula for $\rho_H^F$.
\end{proof}

\subsection{Maps of graded modules}

In later sections we compare matroids whose ground sets are subsets of a
fixed finite set $R$ of labels. When $B$ is a matroid with
$E(B)\subseteq R$, we let all labels in $R\setminus E(B)$ act by zero on
$\IH(B)$. If $B$ has loops, we delete them before forming $\IH(B)$ and
let their labels act by zero as well. In Lemma~\ref{rigid}, we compare
matroids on subsets of $R$ after adjoining any missing labels of $R$ as
loops. We say that a linear map \emph{commutes with the labels} in $R$
if it commutes with $y_p$ for all $p\in R$.

A \emph{pure summand} is a shifted module $\IH(B)\langle u\rangle$ with
grading $(\IH(B)\langle u\rangle)^b=\IH(B)^{b-u}$ and unit in degree
$u$. Two homogeneous elements of $\IH(B)\langle u\rangle$ can pair
nontrivially only when their degrees sum to $r(B)+2u$, which we call the
\emph{center} of the pure summand.

\begin{lemma}\label{rigid}
Let $T\colon U\to U'$ be a nonzero map of degree zero between pure
summands. If $T$ commutes with the labels in $R$, then the center of
$U'$ is at most that of $U$. In case of equality, the shifts coincide,
the two matroids coincide on $R$ once missing labels are adjoined as
loops, and $T$ is a scalar multiple of the identity.
\end{lemma}

\begin{proof}
Write $U=\IH(B)\langle u\rangle$ and $U'=\IH(B')\langle u'\rangle$, and
let $c$ and $c'$ be their centers. Since $T\ne0$, we may choose a subset
$J\subseteq R$ that is maximal under inclusion with $y^JT\ne0$, where
$y^J=\prod_{p\in J}y_p$. From $y^JT=Ty^J$ we see that $y^J$ is nonzero
on both $U$ and $U'$, which means that $J$ is independent in both $B$
and $B'$. For all $p\in R$ we have $y_py^JT=0$, by the maximality of $J$
if $p\notin J$ and from $y_p^2=0$ if $p\in J$. Hence $T$ maps $y^JU$
into $\Soc(y^JU')$ and is zero on $\sum_{p\in R}y_py^JU$, inducing a
nonzero graded linear map
\[
                 \st(y^J U)\longrightarrow\Soc(y^J U').
\]
On $y^JU$, all labels in $\cl_B J$ or outside $E(B)$ act by zero, and in
the grading inherited from $U$ we can identify $\st(y^JU)$ with the
stalk of $\IH(B/\cl_B J)$ shifted by $u+|J|$. Similarly, we can identify
$\Soc(y^JU')$ with the socle of $\IH(B'/\cl_{B'}J)$ shifted by $u'+|J|$.
If $b$ is a degree in which our induced map is nonzero, we see from
\eqref{ih} and \eqref{soc} that
\[
                  \frac{c'+|J|}{2}\le b\le\frac{c+|J|}{2},
\]
where the first inequality is strict when $r(B'/\cl_{B'}J)>0$ and the
second is strict when $r(B/\cl_B J)>0$.

We conclude that $c'\le c$. Assume now that $c'=c$. Both contractions
then have rank zero, which implies that $J$ is a basis of $B$ and of
$B'$ and that $u=u'$. Write $T(1_U)=\alpha 1_{U'}$. Since $T$ is nonzero
on the one-dimensional space $y^JU=\QQ y^J1_U$, we have $\alpha\ne0$.
Whenever $K\subseteq R$ has size $|K|=|J|$, the vector $y^K1_U$ lies in
$y^JU$ and satisfies $T(y^K1_U)=\alpha y^K1_{U'}$, giving
\[
 y^K1_U=0\quad\Longleftrightarrow\quad
 T(y^K1_U)=0\quad\Longleftrightarrow\quad y^K1_{U'}=0.
\]
Thus $B$ and $B'$ have the same bases in $R$, and once we adjoin any
missing labels of $R$ as loops they coincide as labeled matroids. Under
this identification of $U$ with $U'$, the difference
$T-\alpha\,\mathrm{id}$ commutes with all labels in $R$ and sends the
unit to zero. By the first part of the proof applied to
$T-\alpha\,\mathrm{id}$, we have $T=\alpha\,\mathrm{id}$.
\end{proof}

\subsection{Extension of maps and decomposition}

For $R\subseteq E(M)$, the closure map $F\mapsto\cl_M F$ from $\LL(M|R)$
to $\LL(M)$ preserves ranks and joins, making $\IH(M)$ into a module
over the graded M\"obius algebra of $M|R$ in which $y_F$ acts by
$y_{\cl_M F}$. Propositions~\ref{extend} and~\ref{decompose} specialize
theorems of Braden, Huh, Matherne, Proudfoot, and Wang for parity
modules over $\QQ$~\cite[Proposition~8.6]{Parity}, \cite[Theorems~D,
1.4, and~1.15]{Parity}. We include direct proofs here in order to follow
the induced maps on fibers explicitly.

\begin{proposition}\label{extend}
Consider the restriction of $\IH(M)$ to $R$ and the modules $\IH(M|F)$
for flats $F$ of $M|R$, with the labels in $R\setminus F$ acting by zero
on $\IH(M|F)$. Let $U$ and $U'$ be graded modules obtained from these
modules by taking shifts, finite direct sums, and direct summands.
Suppose that on an upper set of $\LL(M|R)$ we are given linear maps
$U_G\to U'_G$ of degree zero commuting with restrictions and inclusions.
Then the maps extend to a family with the same properties on all of
$\LL(M|R)$. In particular, the map at $\oo$ commutes with the labels in
$R$.
\end{proposition}

\begin{proof}
To extend our family of maps step by step downward across a flat
$F\in\LL(M|R)$, we first establish two properties of the fibers of $U$.
\begin{enumerate}
\item[(i)] Whenever we are given vectors $v_G\in U_G^d$ for $G>F$ such
that $\rho_H^Gv_G=v_H$ for all $H\ge G>F$, we can find a vector $v\in
U_F^d$ satisfying $\rho_G^Fv=v_G$ for all $G>F$.
\item[(ii)] The linear map
\[
 \Sigma_F\colon\bigoplus_{G>F}U_G\longrightarrow U_F,\qquad
 (w_G)_{G>F}\longmapsto\sum_{G>F}\iota_G^F w_G ,
\]
has kernel spanned by the tuples with entry $\iota_{G\vee H}^G w$ at
$G$, entry $-\iota_{G\vee H}^H w$ at $H$, and $0$ in all other
components, where $G$ and $H$ run over distinct flats strictly greater
than $F$ and $w$ runs over $U_{G\vee H}$.
\end{enumerate}
We verify (i) and (ii) first when $U$ is the restriction of $\IH(M)$ to
$R$. Fix a flat $L\in\LL(M)$ with $L\ge\cl_M F$ and write $K=L\cap R$.
In \eqref{coords}, the space $S(M/L)$ is a summand of $U_G$ for a flat
$G\ge F$ of $M|R$ if and only if $G\le K$. When $K>F$, we have
$\rho_K^Gv_G=v_K$ whenever $F<G\le K$, and hence all such vectors $v_G$
have the same coordinate in $S(M/L)$ as $v_K$. We define $v\in U_F^d$ by
taking its coordinate in $S(M/L)$ to be that common coordinate of $v_K$
when $K>F$ and $0$ when $K=F$. Then $\rho_G^Fv=v_G$ for all $G>F$, which
proves (i).

For (ii), we pass to dual coordinates in \eqref{coords} via the
symmetric pairings on the fibers, under which $\iota_G^F$ is the
transpose of $\rho_G^F$. The map $\Sigma_F$ sums the coordinates in
$S(M/L)^*$ at flats $G$ with $F<G\le K$ into the coordinate in
$S(M/L)^*$ at $F$. The kernel of $\Sigma_F$ on those coordinates is
spanned by tuples that place an element of $S(M/L)^*$ at a flat $G$ with
$F<G<K$ and its negative at $K$, and every such tuple has the form
stated in (ii) with $H=K$. Conversely, since the inclusions $\iota$
compose transitively along flags, all tuples of the form in (ii) belong
to $\ker\Sigma_F$. When we replace $\IH(M)$ by $\IH(M|X)$ for a flat
$X\in\LL(M|R)$, all fibers outside $[\oo,X]$ are zero and the same
argument proves (i) and (ii). Both properties pass directly to shifts,
finite direct sums, and direct summands.

We now define $\varphi_F\colon U_F\to U'_F$ by downward induction on
$F\in\LL(M|R)$, assuming that $\varphi_G$ has already been defined for
all $G>F$. On $\sum_{G>F}\iota_G^F U_G$ we are required to set
$\varphi_F(\iota_G^F w)=\iota_G^F\varphi_G(w)$ for $G>F$ and $w\in U_G$.
Since $\varphi_G$ and $\varphi_H$ commute with the inclusions from
$G\vee H$, this rule sends the spanning tuples of the kernel in (ii) to
zero in $U'_F$, and we obtain a well-defined linear map $\varphi_F$ on
$\sum_{G>F}\iota_G^F U_G$ that commutes with $\rho_G^F$ by
\eqref{commute}. We now pick a graded complement $W$ to
$\sum_{G>F}\iota_G^F U_G$ in $U_F$. On a homogeneous basis of $W$, we
apply (i) in $U'$ to the family $(\varphi_G\rho_G^Fv)_{G>F}$ to find an
element $\varphi_Fv\in(U'_F)^{\deg v}$ satisfying
$\rho_G^F(\varphi_Fv)=\varphi_G\rho_G^Fv$ for all $G>F$. At $F=\oo$ we
have $y_p=\iota_{\cl_{M|R}\{p\}}\rho_{\cl_{M|R}\{p\}}$ for all $p\in R$,
and thus $\varphi_\oo$ commutes with the operators $y_p$ for $p\in R$.
\end{proof}

\begin{proposition}\label{decompose}
Let $R\subseteq E(M)$. On restriction to $R$ the module $\IH(M)$ is a
direct sum of nonnegative shifts of $\IH(M|F)$ for flats $F$ of $M|R$.
\end{proposition}

\begin{proof}
Suppose that $U$ is a nonzero direct summand of the restriction of
$\IH(M)$ to $R$, and let $F\in\LL(M|R)$ be a maximal flat for which
$U_F\ne0$. Choose a homogeneous one-dimensional subspace $L\subseteq
U_F$ of degree $u$ and identify $L$ with the fiber of $\IH(M|F)\langle
u\rangle$ at $F$. Over the upper set $[F,R]$ in $\LL(M|R)$, we take the
inclusion $L\hookrightarrow U_F$ together with a graded projection
$U_F\to\IH(M|F)\langle u\rangle_F$ at $F$, and we take the zero maps at
all flats $G>F$. Both modules have zero fibers at all flats $G>F$, and
hence these two families commute with restrictions and inclusions on
$[F,R]$. By Proposition~\ref{extend} we can extend them to graded
homomorphisms between $\IH(M|F)\langle u\rangle$ and $U$ commuting with
the labels in $R$. Their composite on $\IH(M|F)\langle u\rangle$ is the
identity on the fiber at $F$, and by Lemma~\ref{rigid} it is the
identity on the whole module $\IH(M|F)\langle u\rangle$. Thus
$\IH(M|F)\langle u\rangle$ is a direct summand of $U$. Since its unit
embeds into $\IH(M)^u$, we have $u\ge0$, and we finish by induction on
$\dim U$.
\end{proof}

In our identification of $\IH(M)_F$ with $\IH(M/F)$, we normalize the
isomorphism so that $y_F1$ maps to $1$. By Lemma~\ref{rigid} there is a
unique graded module isomorphism taking $y_F1$ to $1$, and hence these
identifications agree along flags and preserve the normalized symmetric
pairings. Indeed, any two graded perfect pairings on $\IH(M/F)$ for
which the operators $y_p$ are self-adjoint differ by a graded module
automorphism of degree zero. By Lemma~\ref{rigid} that automorphism is
multiplication by a scalar, which must equal $1$ since
$(1,y_{E(M/F)}1)=1$.

We can also identify $\IH(M)$ with the intersection cohomology module of
the simplification of $M$. Let $R\subseteq E(M)$ contain one element
from each parallel class of $M$. Since $R$ spans $M$, the restriction of
$\IH(M)$ to $R$ has a one-dimensional fiber in degree zero at the top
flat $R$, and by Proposition~\ref{decompose} the module $\IH(M|R)$ is a
direct summand of the restriction of $\IH(M)$ to $R$. From
$\LL(M|R)\simeq\LL(M)$ and \eqref{ih} we see that $\IH(M|R)$ and
$\IH(M)$ have the same Hilbert series and the same dimension, which
means that they are isomorphic. The unique graded isomorphism sending
$1$ to $1$ commutes with all maps between fibers. Under the action
transported from $\IH(M)$ through this isomorphism, any element outside
$R$ acts on $\IH(M|R)$ in the same way as the chosen element of its
parallel class.

\subsection{The product inequality for the Kazhdan--Lusztig polynomial}

Let $F$ be a flat of $M$. We now apply Proposition~\ref{extend} first
with $R=E(M)$ and then with $R=F$ to obtain the first inequality of
Theorem~\ref{product}.

\begin{theorem}\label{surjection}
For every flat $F$ of a loopless matroid $M$ there is a surjection of
graded vector spaces
\[
 \st\IH(M)\twoheadrightarrow\st\IH(M|F)\otimes\st\IH(M/F).
\]
In particular, $P_M(t)\succeq P_{M|F}(t)P_{M/F}(t)$.
\end{theorem}

\begin{proof}
Write $E=E(M)$, $L=M|F$, and $C=M/F$. We turn $B=\IH(L)\otimes\st\IH(C)$
into a module over the graded M\"obius algebra of $M$ by letting
elements of $F$ act on $\IH(L)$ and elements outside $F$ act by zero.
Then $B$ is a direct sum of nonnegative shifts of $\IH(L)$, and we
identify its fiber $B_F$ with $\st\IH(C)$ by sending $y_F1\otimes w$ to
$w$.

Over the upper set $[F,E]$ of $\LL(M)$, we take the quotient map
\[
             \IH(M)_F=\IH(C)\longrightarrow \st\IH(C)=B_F
\]
at $F$ and the zero map at all flats $G>F$. Since $B_G=0$ for $G>F$,
these maps commute with restrictions. They also commute with inclusions,
since for $G>F$ the image of $\iota_G^F$ in $\IH(C)$ lies in
$\sum_{p\notin F}y_p\IH(C)$ and maps to zero in $\st\IH(C)$. By
Proposition~\ref{extend} with $R=E$ we can extend this family to a
graded homomorphism $T\colon\IH(M)\to B$ over the graded M\"obius
algebra of $M$.

To find a right inverse to $T$, we pick a graded linear section of
$\IH(C)\to\st\IH(C)$ on the fiber at $F$. Since $\{F\}$ is an upper set
in $\LL(L)$, we can apply Proposition~\ref{extend} with $R=F$ to extend
this section to a graded homomorphism $s\colon B\to\IH(M)$ over the
graded M\"obius algebra of $L$. Group the pure summands $\IH(L)\langle
u\rangle$ of $B$ by their shifts $u$ in nondecreasing order. By
Lemma~\ref{rigid}, the composite $Ts$ is block upper triangular, and for
each shift $u$ its diagonal block is a matrix of scalars tensored with
the identity on $\IH(L)\langle u\rangle$. Each of those scalar matrices
is the identity matrix since $Ts$ acts as the identity on the fiber
$B_F$, and hence $Ts$ is invertible on $B$. We replace $s$ by
$s(Ts)^{-1}$ so that $Ts=\mathrm{id}_B$ while $s$ still commutes with
all labels in $F$.

Since $T$ commutes with $y_p$ for all $p\in E$, we obtain a graded map
$\st\IH(M)\to\st B$. On $B$ the elements $y_p$ with $p\notin F$ act by
zero while $s$ commutes with $y_p$ for all $p\in F$, and hence $s$
induces a right inverse $\st B\to\st\IH(M)$. Thus $\st\IH(M)$ maps onto
$\st B=\st\IH(L)\otimes\st\IH(C)$, and \eqref{ih} gives $P_M(t)\succeq
P_{M|F}(t)P_{M/F}(t)$.
\end{proof}

\subsection{Deletion of a single element}

In Proposition~\ref{decompose}, the pure summands that arise when we
restrict $\IH(M)$ to an arbitrary subset $R$ need not share a single
center. However, when we delete one element that is not a coloop, all
pure summands have center $r(M)$.

\begin{lemma}\label{lem:deletion-center}
Let $p$ be an element of a loopless matroid $M$ of rank $n$. If $p$ is
not a coloop, every pure summand of $\IH(M)$ on restriction to $E(M)-p$
has center $n$.
\end{lemma}

\begin{proof}
Let $\IH(M|F)\langle u\rangle$ be a pure summand indexed by a flat $F$
of $M\del p$, and write $f=r(F)$ and $G=\cl_M F$. Since a basis of $F$
is a basis of $G$, the fiber of the restricted module at $F$ is
identified with $\IH(M)_G\simeq\IH(M/G)$. The fiber of the chosen
summand at $F$ is a line in $\IH(M/G)^u$. Let $w$ be a nonzero vector in
this subspace, so that all labels outside $G$ other than possibly $p$
act by zero on $w$. If $w\in S(M/G)$, then $2u\ge n-f$ by \eqref{soc}.

Suppose instead that $p\notin G$ and $y_pw\ne0$. Since $p$ is not a
coloop of $M$, the elements outside $G+p$ span $M/G$. Note that we
cannot have $n-f=1$, since otherwise all labels outside $G+p$ would be
parallel to $p$ in $M/G$ and would act on $\IH(M/G)$ as $y_p$, whereas
they annihilate $w$ and $y_pw\ne0$. Hence $n-f\ge2$. In the fiber of
$\IH(M/G)$ at the point of $M/G$ containing $p$, the image of $w$ is
nonzero and is annihilated by all remaining generators, since they
commute with $y_p$. By \eqref{soc} applied to this contraction of rank
$n-f-1>0$, we have $2u>n-f-1$.

In either case, the center $c=f+2u$ satisfies $c\ge n$. When we dualize
the decomposition of the restriction of $\IH(M)$ to $E(M)-p$ via the
perfect symmetric pairings, degrees are reversed around $n/2$ and the
dual summand has center $2n-c$. From the same lower bound on that dual
summand, we obtain $2n-c\ge n$, and hence $c=n$.
\end{proof}

\section{Parallel connections and the common support}\label{flags}

Let $M$ be a loopless matroid of rank $r$ on $E$ and let $F$ be a flat
of $M$. We order $E$ so that all elements of $F$ precede those of
$E\setminus F$ and expand $Q_M(t)$ over flags of flats. The flags
containing $F$ sum to $Q_{M|F}(t)Q_{M/F}(t)$, and we use parallel
connections with projective geometries to show that all remaining flags
contribute polynomials with nonnegative coefficients.

\subsection{Polynomials with a distinguished element}

We write $*$ for convolution in the incidence algebra of $\LL(M)$ over
$\mathbb Z[t,t^{-1}]$. A $\mathbb Z[t]$-valued matroid invariant $A$
satisfying $A_{U_{0,0}}(t)=1$ determines an element $\mathbf
A(F,H)=A_{(M|H)/F}(t)$ of this incidence algebra. Since $\mathbf
A(F,F)=1$ for all $F\in\LL(M)$, its convolution inverse $\mathbf A^{-1}$
also takes values in $\mathbb Z[t]$. Set
\[
 \zeta_x(F,H)=x^{r(H)-r(F)},\qquad
 \widehat f(F,H)=(-1)^{r(H)-r(F)}f(F,H)
\]
for an element $f$ of the incidence algebra and a scalar $x$.

We follow the sign convention of Gao, Ruan, and Xie~\cite[\S1]{GRX} in
defining the inverse $Z$-polynomial $Y_M(t)$. Their polynomial differs
by $(-1)^{r+1}$ from that of Ferroni, Matherne, Stevens, and
Vecchi~\cite[footnote~9]{FMSV}. Under these conventions we have
\[
 \mathbf Z=\zeta_t*\mathbf P,\qquad
 \mathbf P^{-1}=\widehat{\mathbf Q},\qquad
 \mathbf Z^{-1}=\widehat{\mathbf Y},\qquad
 \mathbf Q=\mathbf Y*\zeta_{-t}.
\]
To check the last two formulas we write $\mu$ for the M\"obius function
of $\LL(M)$. Since $\zeta_{-t}^{-1}(F,H)=\mu(F,H)(-t)^{r(H)-r(F)}$, the
polynomial $Y_M(t)$ is defined by $\mathbf Y=\mathbf Q*\zeta_{-t}^{-1}$.
The first two identities imply $\mathbf Z^{-1}=\widehat{\mathbf
Q}*\zeta_t^{-1}$. Since the involution $f\mapsto\widehat f$ is an
algebra automorphism sending $\zeta_t$ to $\zeta_{-t}$, it follows that
$\widehat{\mathbf Z^{-1}}=\mathbf Q*\zeta_{-t}^{-1}=\mathbf Y$.

When $M$ decomposes as a direct sum of two matroids, its lattice of
flats is a product poset on which $\mathbf
P$~\cite[Proposition~2.7]{EPW} and $\zeta_t$ both factor across
intervals. Since convolution, inversion, and $f\mapsto\widehat f$ all
preserve factorization on a product poset, we see that $Z_M(t)$,
$Q_M(t)$, and $Y_M(t)$ are multiplicative on direct sums. We call a
polynomial $f(t)$ \emph{palindromic} of formal degree $d$ if
$f(t)=t^df(t^{-1})$. From \eqref{ih} and Poincar\'e duality on $\IH(M)$
we know that $Z_M(t)$ is palindromic of formal degree $r$, and $Y_M(t)$
has the same symmetry since $\overline
f(F,H;t)=t^{r(H)-r(F)}f(F,H;t^{-1})$ leaves $\mathbf Z$ fixed while
commuting with convolution and with $f\mapsto\widehat f$.

Fix a distinguished element $e\in E$. To organize the terms of $Q_M(t)$
by the flats that contain $e$, we set
\[
 D_e(M;t)=\sum_{X\ni e}Q_{M|X}(t)\mathbf Q^{-1}(X,E)
         =\sum_{X\ni e}(-1)^{r-r(X)} Q_{M|X}(t)P_{M/X}(t),
\]
summing over all flats $X\in\LL(M)$ with $e\in X$, and write
$d_i(M,e)=[t^i]D_e(M;t)$.

\begin{proposition}\label{pointformula}
For a loopless matroid $M$ with a distinguished element $e$ we have
\begin{equation}\label{pointed}
       Q_M(t)=\sum_{X\ni e} D_e(M|X;t)Q_{M/X}(t).
\end{equation}
Moreover, $d_i(M,e)=0$ for $2i\ge r$ and $d_i(M,e)=\tau(M)$ if $r=2i+1$.
\end{proposition}

\begin{proof}
We substitute the definition of $D_e(M|X;t)$ into the right-hand side of
\eqref{pointed} and group terms by the inner flat $G\ni e$. The
coefficient of $Q_{M|G}(t)$ is
\[
 \sum_{G\le X\le E}\mathbf Q^{-1}(G,X)\mathbf Q(X,E)
 =(\mathbf Q^{-1}*\mathbf Q)(G,E)=\one_{G=E},
\]
where $\one_{\mathcal P}$ denotes $1$ when $\mathcal P$ holds and $0$
otherwise. All terms with $G<E$ cancel and leave $Q_M(t)$.

The term for $X=E$ in the sum defining $D_e(M;t)$ is $Q_M(t)$ and has
degree strictly less than $r/2$ when $r>0$. If $X$ is a proper flat
containing $e$, then both $M|X$ and $M/X$ have positive rank, and hence
$Q_{M|X}(t)P_{M/X}(t)$ has degree at most
$(r(X)-1)/2+(r-r(X)-1)/2=(r-2)/2$. Hence $d_i(M,e)=0$ whenever $2i\ge
r$. When $r=2i+1$, only the flat $X=E$ can contribute in degree $i$,
which shows that $d_i(M,e)=q_i(M)=\tau(M)$.
\end{proof}

To analyze the signs of the coefficients $d_i(M,e)$, we introduce a
second polynomial expressed in terms of $Y$. Write $F^+=\cl_M(F+e)$ for
$F\in\LL(M)$ and set
\[
 h_e(M;t)=\sum_{F\not\ni e}Y_{M|F}(t)\mathbf Y^{-1}(F^+,E).
\]
We claim that
\begin{equation}\label{strings}
 h_e(M;t)=\sum_{0\le 2i<r}d_i(M,e)t^i s_{r-1-2i}(t),
 \qquad s_j(t)=1+t+\cdots+t^j\quad(j\ge0).
\end{equation}
Substitute $\mathbf Q=\mathbf Y*\zeta_{-t}$ into the definition of
$D_e(M;t)$. Using the relation $\zeta_{-t}*\mathbf Q^{-1}=\mathbf
Y^{-1}$, we find that for a given flat $F\in\LL(M)$ the polynomial
$Y_{M|F}(t)$ appears in $D_e(M;t)$ with coefficient
\[
 \sum_{X\ge F^+}(-t)^{r(X)-r(F)}\mathbf Q^{-1}(X,E)
      =(-t)^{r(F^+)-r(F)}\mathbf Y^{-1}(F^+,E).
\]
Note that $F^+=F$ when $e\in F$, whereas $r(F^+)=r(F)+1$ when $e\notin
F$. Hence we have
\[
 D_e(M;t)=\sum_{F\ni e}Y_{M|F}(t)\mathbf Y^{-1}(F,E)
                            -t\,h_e(M;t).
\]
In the sum over $F\ni e$, all terms are palindromic of formal degree
$r$, while in $h_e(M;t)$ all terms are palindromic of formal degree
$r-1$. When we subtract $t^r D_e(M;t^{-1})$ from $D_e(M;t)$, the first
sum cancels and we are left with
\[
 D_e(M;t)-t^r D_e(M;t^{-1})=(1-t)h_e(M;t).
\]
We have $d_i(M,e)=0$ for $2i\ge r$ by Proposition~\ref{pointformula}.
Since $(t^i-t^{r-i})/(1-t)=t^i s_{r-1-2i}(t)$ whenever $2i<r$, we divide
both sides by $1-t$ and obtain \eqref{strings}.

\subsection{Parallel connections with projective geometries}

Proposition~\ref{pointformula} identifies $d_i(M,e)$ with $\tau(M)$ in
odd rank $2i+1$. We can also compute the constant term $d_0(M,e)$ in
arbitrary rank. Since $P_M(0)=1$ for any loopless
matroid~\cite[Proposition~2.11]{EPW}, at $t=0$ we have $\mathbf
P=\zeta_1$ and $\mathbf P^{-1}=\mu$, and hence
$Q_M(0)=(-1)^r\mu(\oo,E)$. The characteristic polynomial of $M$ is
$\chi_M(z)=\sum_{A\subseteq E}(-1)^{|A|}z^{r-r(A)}$. Grouping subsets
$A\subseteq E-e$ with $A+e$ and differentiating at $z=1$, we obtain
\[
  \chi'_M(1)=\sum_{A\subseteq E-e}(-1)^{|A|}
  \bigl(r(A+e)-r(A)\bigr)=\sum_{F\not\ni e}\mu(\oo,F),
\]
where the second equality follows from M\"obius inversion since
$r(A+e)-r(A)=1$ if and only if $e\notin\cl_M(A)$ and
$\sum_{\cl_M(A)=F}(-1)^{|A|}=\mu(\oo,F)$. We have $\sum_F\mu(\oo,F)=0$
for $r>0$, and hence
\begin{equation}\label{beta}
 d_0(M,e)=(-1)^r\sum_{F\ni e}\mu(\oo,F)
         =(-1)^{r-1}\chi'_M(1)=\beta(M),
\end{equation}
where $\beta(M)$ denotes Crapo's beta invariant. When $|E|\ge2$, a
theorem of Crapo~\cite[Theorem~II]{Crapo} states that $\beta(M)>0$ if
and only if $M$ is connected, and this equivalence remains true when
$|E|=1$ since $\beta(U_{1,1})=1$. To determine the signs of the higher
coefficients $d_i(M,e)$, we check that $h_e(M;t)$ is multiplicative
under parallel connections at $e$.

\begin{proposition}\label{parallel}
Let $L$ and $R$ be loopless matroids with $E(L)\cap E(R)=\{e\}$. For
their parallel connection $K=\Par_e(L,R)$ we have
\[
                h_e(K;t)=h_e(L;t)h_e(R;t).
\]
\end{proposition}

\begin{proof}
The flats $F$ of $K=\Par_e(L,R)$ are in bijection with pairs
$(F_L,F_R)\in\LL(L)\times\LL(R)$ such that $e$ belongs either to both
$F_L$ and $F_R$ or to neither~\cite[Proposition~11.4.13 and
p.~443]{Oxley}. In particular, the flats $F$ of $K$ that do not contain
$e$ correspond to pairs $(F_L,F_R)$ of flats omitting $e$ in $L$ and
$R$, while $F^+$ corresponds to $(F_L^+,F_R^+)$. Such a flat $F$
satisfies
\[
       K|F=(L|F_L)\oplus(R|F_R),\qquad
       K/F^+=(L/F_L^+)\oplus(R/F_R^+).
\]
Since $\mathbf Y$ and $\mathbf Y^{-1}$ are multiplicative under direct
sums, the sum defining $h_e(K;t)$ splits as the product
$h_e(L;t)h_e(R;t)$.
\end{proof}

\begin{theorem}\label{pointpositive}
For every loopless matroid $M$ with a distinguished element $e$, we have
$D_e(M;t)\succeq0$. Its constant term is $\beta(M)$, and in odd rank
$2i+1$ its coefficient of $t^i$ is $\tau(M)$.
\end{theorem}

\begin{proof}
In view of Proposition~\ref{pointformula} and \eqref{beta} we need only
show that $d_i(M,e)\ge0$ for $0\le 2i<r$. Given $i$ in this range, let
$k=r-2i$ and $m=r-i-1$, and let $R=\PG(k-1,2)$ be a binary projective
geometry with $E(R)\cap E=\{e\}$. Since $\LL(R)$ is modular, we have
$\mathbf P(F,H)=1$ on all intervals of
$\LL(R)$~\cite[Proposition~2.14]{EPW}, which implies that $\mathbf
Q(F,H)$ has degree zero in $t$ on all intervals of $\LL(R)$. Hence
$D_e(R;t)=\beta(R)$, and from \eqref{strings} we see that
$h_e(R;t)=\beta(R)s_{k-1}(t)$.

The parallel connection $K=\Par_e(M,R)$ has odd rank $r+k-1=2m+1$. From
Propositions~\ref{pointformula} and~\ref{parallel} together with
\eqref{strings} we compute
\[
 \begin{aligned}
  \tau(K)&=[t^m](1-t)h_e(K;t)
  =\beta(R)[t^m](1-t^k)h_e(M;t)\\
  &=\beta(R)[t^i](1-t)h_e(M;t)=\beta(R)d_i(M,e),
 \end{aligned}
\]
where in the second line we used $m-k=i-1$ and the symmetry
$[t^m]h_e(M;t)=[t^i]h_e(M;t)$ of $h_e(M;t)$ around $(r-1)/2$. Since $R$
is connected we have $\beta(R)>0$, and from the nonnegativity of
$P_K(t)$ we have $\tau(K)\ge0$, which gives $d_i(M,e)\ge0$.
\end{proof}

\subsection{Flag expansions and product inequalities}

When we apply \eqref{pointed} repeatedly to contractions of $M$, we may
select any remaining element at a given step. If we fix a total order on
$E$ and always pick the smallest element not yet contracted, we obtain a
flag expansion of $Q_M(t)$ in which every term has nonnegative
coefficients.

\begin{theorem}\label{flagexp}
Fix a total order on $E$. For a flag of flats $\mathcal
F\colon\oo=F_0<\cdots<F_m=E$, let $K_i=(M|F_i)/F_{i-1}$ and
$e_i=\min(E\setminus F_{i-1})$ for $1\le i\le m$. Then
\[
 Q_M(t)=\sum_{\mathcal F}\prod_{i=1}^m D_{e_i}(K_i;t),
\]
where we sum over the flags with $e_i\in F_i$ for $1\le i\le m$. Each
product has nonnegative coefficients.
\end{theorem}

\begin{proof}
At $r=0$ we have the empty product, which is $1$. When $r>0$, we apply
\eqref{pointed} by induction on the contractions $M/F_{i-1}$ with the
induced order on $E\setminus F_{i-1}$. In $M/F_{i-1}$ the smallest
element is $e_i$, and the flats of $M/F_{i-1}$ that contain $e_i$ are
the sets $F_i\setminus F_{i-1}$ for flats $F_i$ of $M$ containing
$F_{i-1}+e_i$. From Theorem~\ref{pointpositive} we know that the factors
$D_{e_i}(K_i;t)$ all have nonnegative coefficients.
\end{proof}

Now let $F$ be a flat of $M$. If we order $E$ by placing the elements of
$F$ before the elements of $E\setminus F$, we separate the flags that
pass through $F$ from the remaining terms in Theorem~\ref{flagexp}, and
we have a corresponding expansion for $Y_M(t)$.

\begin{corollary}\label{inverseproducts}
Let $F$ be a flat of a loopless matroid $M$ of rank $r$. Then
$Q_M(t)\succeq Q_{M|F}(t)Q_{M/F}(t)$, and the coefficients of
$Y_M(t)-Y_{M|F}(t)Y_{M/F}(t)$ in degrees $0$ through $r$ are
nonnegative, symmetric, and unimodal. For each of $Q$ and $Y$, equality
with the product holds if and only if $F$ is a union of connected
components of $M$. Otherwise all $r+1$ coefficients of
$Y_M(t)-Y_{M|F}(t)Y_{M/F}(t)$ are positive.
\end{corollary}

\begin{proof}
When we place $F$ before $E\setminus F$ in our order on $E$, a flag
containing $F$ appears in Theorem~\ref{flagexp} for $M$ if and only if
its segments in $[\oo,F]$ and $[F,E]$ appear in Theorem~\ref{flagexp}
for $M|F$ and $M/F$. Hence the flags containing $F$ sum to
$Q_{M|F}(t)Q_{M/F}(t)$, while every other flag contributes a polynomial
with nonnegative coefficients. Together with Theorem~\ref{surjection},
this inequality completes the proof of Theorem~\ref{product}.

When we replace $\mathbf Q$ by $\mathbf Y$ in the proof of
\eqref{pointed}, we obtain the analogous flag expansion for $Y_M(t)$. As
we saw in verifying \eqref{strings}, the factor for $(M,e)$ is
\[
 \sum_{X\ni e}Y_{M|X}(t)\mathbf Y^{-1}(X,E)
      =D_e(M;t)+t\,h_e(M;t)=\sum_{0\le 2i<r} d_i(M,e)t^i s_{r-2i}(t).
\]
For any flag omitting $F$, we multiply these factors using
\begin{equation}\label{prodstrings}
 s_a(t)s_b(t)=\sum_{i=0}^{\min(a,b)}t^i s_{a+b-2i}(t).
\end{equation}
Since the ranks of the successive minors along any flag sum to $r$, the
difference $Y_M(t)-Y_{M|F}(t)Y_{M/F}(t)$ is a nonnegative linear
combination of the polynomials $t^i s_{r-2i}(t)$ for $0\le 2i\le r$, all
of which have unimodal coefficients symmetric around $r/2$.

If $F$ is a union of connected components of $M$, multiplicativity under
direct sums gives equality for both $Q_M(t)$ and $Y_M(t)$. Suppose
conversely that $F$ is not a union of connected components. We order the
connected components of $M$ by their smallest elements and adjoin one
component at a time. Every flat in the resulting flag of
Theorem~\ref{flagexp} is a union of components, and hence $F$ does not
occur in this flag. By \eqref{beta}, the product of factors along this
flag in the flag expansions of both $Q_M(t)$ and $Y_M(t)$ has constant
term $\prod_{C\in\pi_0(M)}\beta(C)>0$, which implies
$Q_M(0)>Q_{M|F}(0)Q_{M/F}(0)$. Among the polynomials $t^i s_{r-2i}(t)$
in \eqref{prodstrings}, only $s_r(t)$ has a nonzero constant term, and
hence $Y_M(t)-Y_{M|F}(t)Y_{M/F}(t)$ has positive coefficients in all
degrees from $0$ through $r$.
\end{proof}

Gao, Ruan, and Xie~\cite[Conjecture~1.4]{GRX} conjectured that the
coefficients of $Y_M(t)$ are unimodal for any loopless matroid $M$. We
obtain a binomial lower bound on the successive differences up to degree
$\lfloor r/2\rfloor$ from a single maximal flag in our expansion.
Starting from $\oo$, we adjoin the least remaining element at each step
and take the closure. Each successive minor in this flag has rank one
and contributes $1+t$, and their product is $(1+t)^r$. The remaining
flags sum to a polynomial whose coefficients are unimodal and symmetric
around $r/2$ by \eqref{prodstrings}, and hence
\[
 [t^j](1-t)Y_M(t)\ge\binom rj-\binom r{j-1}>0
\]
for $1\le j\le\lfloor r/2\rfloor$.

\subsection{The common support}\label{common}

To illustrate the cancellation that can occur in \eqref{inversion},
consider the linear term for $M=U_{4,5}$. The flag $\oo<E$ of length one
contributes $-p_1(U_{4,5})$, whereas among longer flags only the five
flags of length two passing through a singleton have a nonzero term in
degree one. From the formula for $p_1(M)$~\cite[Proposition~2.12]{EPW}
we obtain
\[
 q_1(U_{4,5})=-p_1(U_{4,5})+5p_1(U_{3,4})=-5+5\cdot2=5.
\]
Nevertheless, we deduce from Theorem~\ref{product} that no nonzero
coefficient of $P_M(t)$ can cancel completely in \eqref{inversion}.

\begin{proposition}\label{equal}
For every loopless matroid $M$ we have $\supp P_M(t)=\supp Q_M(t)$.
\end{proposition}

\begin{proof}
Suppose that $p_j(M)=0$. By Theorem~\ref{product} and the nonnegativity
of the coefficients of $P$, we have $[t^j]\prod_i P_{K_i}(t)=0$ for any
flag with successive minors $K_i$, and then \eqref{inversion} implies
that $q_j(M)=0$. Since both Theorem~\ref{product} and \eqref{inversion}
hold with $P$ and $Q$ interchanged, the converse follows in the same
way.
\end{proof}

In order to construct admissible flags by induction and show that the
support has no gaps, we establish two upper bounds on $q_j(M)$ in terms
of the sum
\[
   \Sigma_j(M)=\sum_{b\ge0}\sum_{r(F)=2b+1}\tau(M|F)\,q_{j-b}(M/F)
\]
over flats of odd rank for $r>0$. Note that $\Sigma_j(M)$ is equal to
$[t^j]S_1(M,t)$ in the notation of Cao, Hu, and
Mao~\cite[Definition~4.1]{CHM}.

\begin{lemma}\label{adjacent}
For $0\le 2j<r$ we have $q_j(M)\le \Sigma_j(M)$, and $q_j(M)\le
\Sigma_{j-1}(M)$ for $j>0$.
\end{lemma}

\begin{proof}
Let $C^\bullet=\overline{\mathrm C}^\bullet(M)$ be the minimal Rouquier
complex constructed by Braden, Huh, Matherne, Proudfoot, and
Wang~\cite[\S8]{SH}. Condition~A holds for $\IH(M)$ on all nontrivial
intervals~\cite[Theorem~3.21]{SH}. Under our grading convention, the
shift $[-u]$ in $C^\bullet$ corresponds to $\langle u\rangle$ and places
the unit in degree $u$, and the decomposition of the terms of
$C^\bullet$~\cite[Theorem~8.6, Propositions~8.10 and~8.22, and
Lemma~8.23]{SH} takes the form
\[
 C^i\simeq\bigoplus_{u\ge0,\,r(F)+2u=r-i}
           \IH(M|F)\langle u\rangle^{\oplus q_u(M/F)},
\]
with $y_p$ acting by zero on $\IH(M|F)$ for $p\notin F$. The flat $\oo$
is proper since $r>0$. Thus the stalk complex $\st C^\bullet$ at $\oo$
is exact~\cite[Lemma~8.15(1)]{SH} and the cohomology $H^i(\Soc
C^\bullet)$ of the costalk complex is concentrated in internal degree
$r-i$~\cite[Proposition~8.17]{SH}. Both properties are inherited by the
minimal complex since $\st$ and $\Soc$ preserve chain homotopies.

Let $m=r-2j$. When $r(F)>0$ and $r(F)+2u=r-i$, we see from \eqref{ih}
and \eqref{soc} that $\st(\IH(M|F)\langle u\rangle)$ is concentrated in
degrees strictly smaller than $u+r(F)/2=(r-i)/2$, while
$\Soc(\IH(M|F)\langle u\rangle)$ is concentrated in degrees strictly
larger than $(r-i)/2$. This bound equals $j$ when $i=m$, and hence only
the $q_j(M)$ summands $\QQ\langle j\rangle$ with $F=\oo$ contribute in
degree $j$ to $\st C^m$ or $\Soc C^m$.

In the neighboring cohomological degrees $i=m\mp1$ we have
$r(F)+2u=2j\pm1$, so $r(F)=2b+1$ is odd. From those bounds at
$j\pm\tfrac12$ we see that $(\Soc C^{m-1})^j=0$ and $(\st C^{m+1})^j=0$.
For $i=m-1$ the shift is $u=j-b$ and degree $j$ comes from
$(\st\IH(M|F))^b$, whereas for $i=m+1$ the shift is $u=j-b-1$ and degree
$j$ comes from $S(M|F)^{b+1}$. Both of these spaces have dimension
$\tau(M|F)$ by \eqref{ih} and \eqref{soc}. Counting the summands with
their multiplicities $q_u(M/F)$, we obtain the following dimensions in
internal degree $j$.
\begin{center}
\begin{tabular}{c|ccc}
  $i$ & $m-1$ & $m$ & $m+1$\\ \hline
  $\dim(\st C^i)^j$ & $\Sigma_j(M)$ & $q_j(M)$ & $0$\\
  $\dim(\Soc C^i)^j$ & $0$ & $q_j(M)$ & $\Sigma_{j-1}(M)$
\end{tabular}
\end{center}
At $j=0$, we have $m+1=r+1$ while $r(F)+2u\ge0$, and hence both entries
in column $m+1$ are zero. Since $\st C^\bullet$ is exact, the
differential from $(\st C^{m-1})^j$ to $(\st C^m)^j$ is surjective and
we have $q_j(M)\le\Sigma_j(M)$. On the other hand, $H^m(\Soc C^\bullet)$
is concentrated in internal degree $r-m=2j$. When $j>0$, we have
$H^m(\Soc C^\bullet)^j=0$, which means that the differential from $(\Soc
C^m)^j$ to $(\Soc C^{m+1})^j$ is injective and
$q_j(M)\le\Sigma_{j-1}(M)$.
\end{proof}

The two indices $j-b$ and $j-1-b$ in Lemma~\ref{adjacent} also appear
when we filter Coron's bar complex by minima of lattice
paths~\cite[Definition~5.10 and proof of Theorem~5.8]{Cor}. When we read
a path of total Lie degree $j$ in reverse from $\oo$ to $E$ and set its
starting height to zero, we have height $r(F)-2u$ at a flat $F$, where
$u$ is the Lie degree up to $F$. If the minimum over the internal
vertices occurs only at $F$, and if this minimum is $1$ or $-1$, then
$F$ has odd rank $2b+1$ with $u=b$ in the first case and $u=b+1$ in the
second. The remaining Lie degree from $F$ to $E$ is $j-b$ or $j-1-b$,
which is the index of the coefficient of $Q_{M/F}(t)$ in $\Sigma_j(M)$
or $\Sigma_{j-1}(M)$. At $r=2j+1$, the term $F=E$ gives the first bound
by itself.

\begin{proof}[Proof of Theorems~\ref{support} and~\ref{flagchar}]
By Proposition~\ref{equal} it suffices to prove both statements for
$Q_M(t)$ by induction on $r$. At $r=0$ we have $Q_M(t)=1$ and the empty
flag of length zero. Suppose now that $r>0$ and $q_j(M)>0$, so that
$0\le 2j<r$. By the first inequality of Lemma~\ref{adjacent} there
exists a flat $F$ of odd rank $2b+1$ with $\tau(M|F)q_{j-b}(M/F)>0$.
Since $j-b\ge0$ and $r(M/F)<r$, by the induction hypothesis $M/F$ has an
admissible flag of length $r(M/F)-2(j-b)=r-2j-1$. We view this flag as a
chain from $F$ to $E$ in $M$ and adjoin $\oo$ at the start to obtain an
admissible flag of $M$ of length $r-2j$ since $\tau(M|F)>0$. Conversely,
if $M$ has an admissible flag of length $r-2j$, then $q_j(M)>0$ by
\eqref{weights}.

Suppose further that $j>0$. The second inequality of
Lemma~\ref{adjacent} shows from $q_j(M)>0$ that $\Sigma_{j-1}(M)>0$, and
hence there is a flat $F$ of odd rank $2b+1$ with
$\tau(M|F)q_{j-1-b}(M/F)>0$. From Theorem~\ref{product} we obtain
\[
 q_{j-1}(M)\ge q_b(M|F)q_{j-1-b}(M/F)
        =\tau(M|F)q_{j-1-b}(M/F)>0.
\]
Since any maximal chain of flats has length $r$ and is admissible, we
have $q_0(M)>0$ as well. Hence $\supp Q_M(t)=\{0,\ldots,d(M)\}$ with
$d(M)=(r-\lambda(M))/2$.
\end{proof}

We can group the admissible flags in Theorem~\ref{flagchar} by their
first nonempty flat to obtain inductive formulas for $\lambda(M)$ and
$d(M)$. In even rank, these formulas characterize non-degeneracy in
terms of a single flat of odd rank.

\begin{corollary}\label{firststep}
Let $M$ be a loopless matroid of rank $r>0$, and let $\mathcal A$ be the
set of nonempty flats $F$ of $M$ for which $\tau(M|F)>0$. Then
\[
 \lambda(M)=1+\min_{F\in\mathcal A}\lambda(M/F),\qquad
 d(M)=\max_{F\in\mathcal A}
     \left\{\frac{r(F)-1}{2}+d(M/F)\right\}.
\]
If $r=2a\ge2$, then $M$ is non-degenerate if and only if there is a
nonempty proper flat $F$ such that $M|F$ and $M/F$ are both
non-degenerate and of odd rank.
\end{corollary}

\begin{proof}
Note that $\mathcal A$ is nonempty, since all flats of rank one belong
to $\mathcal A$. A flag of positive length is admissible if and only if
its first nonempty flat $F$ lies in $\mathcal A$ and the remaining flats
form an admissible flag of $M/F$. Taking the minimum length over
$F\in\mathcal A$ and using the relation $\lambda=r-2d$ from
Theorem~\ref{flagchar}, we obtain both formulas. When $r=2a\ge2$,
non-degeneracy is equivalent to $d(M)=a-1$, and hence to $\lambda(M)=2$.
\end{proof}

\section{The coefficients of the inverse Kazhdan--Lusztig polynomial}\label{scalar}

Let $M$ be a loopless matroid of rank $r>0$ and let $j$ be an integer
with $0\le 2j<r$. In this section we build a vector space $B_j(M)$ of
dimension $q_j(M)$ without using any representation of $M$. We take its
generators from the Orlik--Solomon algebras of contractions of $M$,
define its relations recursively by means of Orlik--Solomon residues,
and establish the formula $\dim B_j(M)=q_j(M)$ using intersection
cohomology.

When $M$ has odd rank $r=2d+1$, non-degeneracy amounts to the
nonvanishing of the socle in degree $d+1$, since $\dim
S(M)^{d+1}=p_d(M)=q_d(M)=\dim B_d(M)$ by \eqref{soc}, \eqref{inversion},
and \eqref{eq:dual-kernel}. The spaces $B_j(M)$ have the advantage that whenever
$M$ is represented over a field of characteristic zero, we can produce
classes in $B_j(M)$ by evaluating linear maps at a chosen vector in the
column span. This evaluation applies in all degrees $j$ with $2j<r$, so
we can argue by induction on the rank in Section~\ref{nondeg}.

\subsection{The boundary and residues}\label{os}

Throughout Sections~\ref{scalar}--\ref{jointsec}, for flats $F\le X$ of
$M$ we often write $F$ for $M|F$ and $X/F$ for $(M|X)/F$, and we allow a
loopless matroid such as $M$ to stand for its ground set as an argument,
in subscripts, in intervals, and in relations such as $F<M$ and
$H\lessdot M$. We write $r_X=r(X)$ when the ambient matroid is clear
from context, and we first review the boundary and residue maps on the
Orlik--Solomon algebra over $\QQ$~\cite{OS,OT}.

Let $M$ be a loopless matroid. Its Orlik--Solomon algebra $\OS(M)$ is
the quotient of the exterior algebra on the elements of $M$ by the ideal
generated by all dependent monomials and their boundaries. Here a tuple
$I=(i_1,\ldots,i_k)$ determines the exterior monomial
$e_I=e_{i_1}\wedge\cdots\wedge e_{i_k}$, with $e_{()}=1$, and the
boundary map $\partial$ is given by
\[
 \partial e_I=\sum_{j=1}^k(-1)^{j-1}e_{I_j},
\]
where $I_j$ is obtained from $I$ by deleting its $j$th entry. Two
parallel elements $p$ and $q$ form a circuit of size two, and hence
$e_p=e_q$ in $\OS(M)$. We write $O_M=\OS^{r(M)}(M)$ for the top graded
piece. Once dependent monomials are set to zero in the quotient, every
remaining independent monomial $e_{I_j}$ in the boundary of a dependent
monomial $e_I$ satisfies $\cl_M I_j=\cl_M I$ since $r(I_j)=r(I)$. Thus
the graded pieces of $\OS(M)$ decompose over flats as
\[
                  \OS^i(M)=\bigoplus_{r_F=i}O_F .
\]
For a covering relation $H\lessdot X$ in $\LL(M)$, we write
$\partial_{X,H}\colon O_X\to O_H$ for the $(X,H)$-component of
$\partial$. Left exterior multiplication by a generator furnishes a
contracting homotopy for $(\OS(M),\partial)$ whenever $r(M)>0$. Thus
$\partial$ is injective on $O_M$ when $r(M)>0$, and $\sum_{G\le
F}(-1)^{r_G}\dim O_G=0$ for any nonempty flat $F$. We have $\dim
O_F=(-1)^{r_F}\mu(\oo,F)$ by M\"obius inversion on $\LL(M)$.

Now suppose that $F'\le F\le Y$ are flats of $M$, and consider the
graded algebra homomorphism
\[
 \Delta_F\colon\OS(Y/F')\longrightarrow
               \OS(F/F')\otimes\OS(Y/F)
\]
that sends generators in $F-F'$ to the first tensor factor and
generators in $Y-F$ to the second~\cite[Example~2.2]{Cor}. To see that
$\Delta_F$ is well defined on the quotient, let $S$ be a subset that is
dependent in $Y/F'$. Either $S\cap(F-F')$ is dependent in $F/F'$ or
$S\cap(Y-F)$ is dependent in $Y/F$, and hence the monomial of $S$ maps
to zero. The boundary of a dependent monomial also maps to zero since
the map on the exterior algebra commutes with $\partial$. Under the
usual Koszul sign convention on tensor products of exterior algebras,
where linear functionals are evaluated componentwise, the transpose
$\mu_F=\Delta_F^*$ satisfies
\begin{equation}\label{merge}
 \partial^*\mu_F(\psi,\phi)=
 \mu_F(\partial^*\psi,\phi)+(-1)^k\mu_F(\psi,\partial^*\phi)
\end{equation}
for any homogeneous functional $\psi$ of degree $k$ on $\OS(F/F')$ and
any linear functional $\phi$ on $\OS(Y/F)$. The dual pairings $\mu_F$
are associative since the maps $\Delta_F$ are coassociative along flags.

At $F'=\oo$, the top-degree component $\Delta_F^Y\colon O_Y\to
O_F\otimes O_{Y/F}$ is called the \emph{residue} along $F$. On a basis
monomial $e_I$ of $O_Y$, the map $\Delta_F^Y$ moves the entries of $I$
in $F$ to the front with the sign of the permutation and takes the
exterior product of the remaining entries in $Y/F$. The image is zero
unless the entries of $I$ in $F$ span $F$. When $F$ is a point $p$ of
$M$, we identify $O_p$ with $\QQ$ by sending $e_p$ to $1$ and write
$\Delta_p$ in all degrees for the component of $\Delta_F$ that has
degree one in the first factor. We obtain
$\Delta_p\partial=-\partial\Delta_p$ since $p$ is moved to the front
before it is removed.

For a simple matroid $M$ and a point $p\in E(M)$, the residue at $p$
fits into the short exact sequence
\begin{equation}\label{osdel}
 0\longrightarrow\OS^i(M\del p)\longrightarrow\OS^i(M)
       \xrightarrow{\ \Delta_p\ }\OS^{i-1}(M/p)\longrightarrow0,
\end{equation}
where $M\del p$ is the deletion of $p$. We shall need the associated
bases of $\OS(M)$ again later, and we recall how they give exactness of
\eqref{osdel}. Order the points of $M$ so that $p$ comes last, and
recall that a broken circuit is formed from a circuit by deleting its
smallest element. The monomials $e_I$ indexed by increasing tuples $I$
containing no broken circuit span $\OS(M)$, since the boundary relation
of a circuit rewrites any other monomial in terms of lexicographically
smaller tuples. An increasing independent tuple $I$ contains no broken
circuit if and only if the initial entry of any nonempty suffix of $I$
is the smallest point in the closure of that suffix. The closures of the
nonempty final segments of such a tuple $I$ form a strictly ascending
chain of flats ending at $\cl I$. The class $e_I\in O_{\cl I}$ maps to
$\pm1$ under successive residues along this chain. If $J$ is another
increasing tuple without broken circuits whose image under the same
sequence of residues is nonzero, then $J$ contributes one point to each
step of the chain and meets each flat of the chain in a basis without
broken circuits. Thus $J$ contains the smallest point of each flat in
the chain, which means that $J=I$.

Since we placed $p$ last in the ordering, the monomials in this basis
that omit $p$ form the corresponding basis of $\OS^i(M\del p)$. Each
monomial of degree $i$ in this basis that involves $p$ has the form
$e_I\wedge e_p$ for an increasing tuple $(I,p)$ of length $i$. Given a
nonempty suffix $J$ of $I$, we have $\cl_{M/p}J=\cl_M(J+p)-p$, and since
$p$ comes last the smallest point of $\cl_M(J+p)$ coincides with the
smallest point of $\cl_{M/p}J$. Thus $(I,p)$ is free of broken circuits
in $M$ if and only if $I$ is free of broken circuits in $M/p$, once we
label parallel classes in $M/p$ by their smallest elements. Since
$\Delta_p(e_I\wedge e_p)=(-1)^{i-1}e_I$ for $|I|=i-1$, we see that
$\Delta_p$ carries these monomials bijectively up to the sign
$(-1)^{i-1}$ onto the basis of $\OS^{i-1}(M/p)$, and hence \eqref{osdel}
is exact. When we delete one point at a time, we find that any
restriction of a simple matroid induces an injection on Orlik--Solomon
algebras. That injectivity persists when parallel elements are present,
since parallel elements define the same generator in $\OS(M)$, and in
particular any spanning restriction induces an injection in top degree.

\subsection{Two maps on the lattice of flats}\label{sec:maps-on-flats}

We motivate the general construction with the degree-one space $B_1(M)$
when $r(M)\ge3$. Here each point $p$ of $M$ contributes a summand
$O_{M/p}$ to the generator space, whereas each hyperplane $K$
contributes a summand $O_K$ to the space of relations. If $p\not\le K$,
then $K$ is a spanning restriction of $M/p$, which gives an inclusion
$\pi_{K,p}\colon O_K\hookrightarrow O_{M/p}$ in top degree. After
proving Theorem~\ref{thm:adjoint-maps}, we verify that $B_1(M)$ is the cokernel of
the linear map
\begin{equation}\label{linearrel}
 \mathscr R_M\colon\bigoplus_{K\lessdot M}O_K
           \longrightarrow\bigoplus_p O_{M/p},\qquad
       (\mathscr R_M b)_p=\sum_{p\not\le K}\pi_{K,p}b_K ,
\end{equation}
in which a relation on a hyperplane $K$ has components at all points
outside $K$. In higher degrees, points are replaced by arbitrary proper
flats, and for a given index $f$ the multiplicity at a flat $F$ is
$[t^{r_F-f}]Q_{M|F}(t)$.

For any flat $X$ of $M$ and any integer $f$ we construct vector spaces
$A_{f,X}$ and $E_f(X)$ related by
\begin{equation}\label{eq:flat-decomposition}
 E_f(X)=\bigoplus_{F\le X}A_{f,F}\otimes O_{X/F}^*,
       \qquad \dim A_{f,F}=q_{r_F-f}(F).
\end{equation}
Here $A_{r_F,F}=O_F$ and $A_{0,\oo}=\QQ$, while all spaces with indices
out of range are zero. The other nonzero spaces $A_{f,F}$ arise only in
the range $0<r_F-f<f$ since $\deg Q_F(t)<r_F/2$ for $r_F>0$. We write
$\BE_f(X)$ for the sum over proper flats $F<X$ in \eqref{eq:flat-decomposition} and call
$X$ and $F$ the upper and lower flats of $A_{f,F}\otimes O_{X/F}^*$.
Whenever two restrictions $M|F$ have identical labeled ground sets and
rank functions, we choose the same space $A_{f,F}$. For example,
$E_0(X)=O_X^*$ and $E_1(X)=\bigoplus_{p\le X}O_{X/p}^*$ over points
$p\le X$ when $O_p$ is identified with $\QQ$. The dual space $E_j(M)^*$
provides the generators of $B_j(M)$ and the spaces $E_{j-1}(H)^*$ for
hyperplanes $H\lessdot M$ provide the relations.

We construct the dual spaces $E_f(X)$ first, since along any cover
$H\lessdot X$ the transpose of the Orlik--Solomon boundary defines a map
$\dhat_{H,X}\colon E_f(H)\to E_f(X)$ right away. Using $\dhat$, we
define by induction a map $v_{X,H}\colon E_f(X)\to E_{f-1}(H)$ in the
reverse direction. In part~(ii) of Theorem~\ref{thm:adjoint-maps} we determine the
dimension of the cokernel of $v^*$. We tensor $(E_\bullet,\dhat,v)$ in
part~(iii) with the fibers of intersection cohomology modules so that
classes in that cokernel can be represented by cycles on proper flats.

\begin{theorem}\label{thm:adjoint-maps}
There are spaces as in \eqref{eq:flat-decomposition} and maps for each cover $H\lessdot
X$,
\[
 \dhat_{H,X}\colon E_f(H)\longrightarrow E_f(X),\qquad
 v_{X,H}\colon E_f(X)\longrightarrow E_{f-1}(H),
\]
with the following properties.
\begin{enumerate}
\item[(i)] The sums over covers satisfy $\dhat^2=v^2=0$, and
$\dhat v-v\dhat$ preserves the upper flat. On $E_\bullet(X)$ there is a
perfect symmetric pairing in complementary degrees summing to $r_X$,
with
\begin{equation}\label{eq:adjointness}
       \langle\dhat_{H,X}x,y\rangle_X=\langle x,v_{X,H}y\rangle_H.
\end{equation}
\item[(ii)] For $0\le i\le r_Y$ the sequence
\begin{equation}\label{eq:exact-sequence-v}
 E_{r_Y-i}(Y)\xrightarrow{v}
   \bigoplus_{H\lessdot Y}E_{r_Y-i-1}(H)\xrightarrow{v}
   \cdots\xrightarrow{v}\bigoplus_{\substack{X\le Y\\r_X=i}}E_0(X)
   \longrightarrow0
\end{equation}
is exact except possibly at the first term, where the kernel is
identified with $A_{i,Y}^*$.
\item[(iii)] Let $k\ge0$ and let $U$ be a direct sum of nonnegative shifts
of $\IH(B)$ for flats $B$ of $M$, with each label outside $B$ acting by
zero on the corresponding summand. Set
\[
 \CC_k^{i,f}(U)=\bigoplus_{r_X=i+f} E_f(X)\otimes U_X^{k-f}.
\]
The maps $d=\dhat\otimes\rho$ and $v_\iota=v\otimes\iota$, summed over
matching covers, define a complex $\CC_k(U)$ in degree $t=i-f$ with
differential $D=d+(-1)^iv_\iota$. For any flat $B$ of $M$ and any
integer $u\ge0$,
\begin{equation}\label{eq:shifted-ih-cohomology}
 H^t\CC_k(\IH(B)\langle u\rangle)=
 \begin{cases}
 \QQ,&B=\oo,\ k=u,\ t=0,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
\end{enumerate}
\end{theorem}

Given an integer $j$ with $0\le2j<r(M)$, we define $B_j(M)$ via its dual
space
\begin{equation}\label{eq:dual-kernel}
 B_j(M)^*=\ker\left(E_j(M)\xrightarrow{v}
                  \bigoplus_{H\lessdot M} E_{j-1}(H)\right),
             \qquad \dim B_j(M)=q_j(M),
\end{equation}
where the dimension formula follows from Theorem~\ref{thm:adjoint-maps}(ii)
applied to $Y=M$ and $i=r(M)-j$. Thus we can view $B_j(M)$ as the
cokernel of $v^*$. At $j=0$ we have $E_0(M)=O_M^*$ and $B_0(M)=O_M$.

\begin{proof}[Proof of Theorem~\ref{thm:adjoint-maps}]
We argue by induction on $r=r(M)$, taking $E_0(\oo)=\QQ$ with
multiplication in rank zero. When $r>0$, assume that we have already
constructed spaces, maps, and pairings satisfying (i)--(iii) on all
proper flats of $M$, which gives all summands of $E_f(M)$ except
$A_{f,M}$. For part~(ii) to hold at $Y=M$, we want the map $v$ on
$E_f(M)$ to have image equal to the kernel of $v$ on the hyperplanes and
to be injective whenever $2f\ge r$. We define $v$ first on $\BE_f(M)$,
check that $v$ is injective on $\BE_f(M)$ when $2f\ge r$, and then take
$A_{f,M}$ to be a linear complement to $v\BE_f(M)$ inside the kernel on
the hyperplanes.

For a cover $H\lessdot X$, we let $\dhat_{H,X}$ act on summands sharing
a lower flat $F\le H$ as $(-1)^\delta\partial_{X/F,H/F}^*$ on the second
tensor factor, where $\delta=r_F-f$. On summands with lower flat $F$,
the operator $v$ will be determined by its action on the diagonal
summand $X=F$, which is a linear map
\begin{equation}\label{eq:diagonal-map}
 u_F\colon A_{f,F}\longrightarrow
       \bigoplus_{J\lessdot F}E_{f-1}(J),\qquad vu_F=0,
\end{equation}
normalized so that $u_\oo=0$ and $u_F=\partial$ on $A_{r_F,F}=O_F$. For
an element $a\in A_{f,F}$, we can write $u_F(a)=\sum a'\otimes\psi$ over
flags $F'\le J\lessdot F$, with $a'\in A_{f-1,F'}$ and $\psi\in
O_{J/F'}^*$. We regard $O_{X/F}^*$ as the direct summand of
$(\OS^{r_X-r_F}(M/F))^*$ that is zero on all other flats of rank
$r_X-r_F$ in $M/F$, view $\psi$ in the same way on $F/F'$, and extend
$v$ to $A_{f,F}\otimes O_{X/F}^*$ by setting
\begin{equation}\label{extendv}
                v(a\otimes\phi)=\sum a'\otimes\mu_F(\psi,\phi).
\end{equation}
Note that $\mu_F(\psi,\phi)$ is a linear functional of degree
$r_X-1-r_{F'}$ on $\OS(X/F')$, and hence its components lie in the dual
spaces $O_{H/F'}^*$ indexed by covers $H\lessdot X$ that contain $F'$.

We check which covers $H\lessdot X$ can have a nonzero component in
\eqref{extendv}. If $\mu_F(\psi,\phi)$ is nonzero on a basis monomial
$e_I$ of $O_{H/F'}$, then by the definition of $\Delta_F$ the entries of
$I$ lying in $F$ must span $J/F'$, while the remaining entries project
to a basis of $X/F$ and we must have
\begin{equation}\label{covers}
                H\vee F=X,\qquad H\cap F=J\lessdot F.
\end{equation}
When \eqref{covers} holds, $H/J$ is a spanning restriction of $X/F$.
Indeed, if we pick $p\in F-J$, then $F=J\vee p$ and $p\notin H$, and we
have $r(F\cup I)=r(J\cup I)+1$ for any subset $I\subseteq H-J$. On
$O_{H/F'}$, we obtain the $H$-component of $\mu_F(\psi,\phi)$ by taking
the residue along $J/F'$, applying $\psi$ to the first factor, and
evaluating $\phi$ via $O_{H/J}\hookrightarrow O_{X/F}$ on the second
factor.

Since the pairings $\mu$ satisfy
$\mu_{F'}(\eta,\mu_F(\psi,\phi))=\mu_F(\mu_{F'}(\eta,\psi),\phi)$, we
obtain $v^2(a\otimes\phi)$ from $vu_F(a)=0$ by the same extension with
$\phi$. Hence $v^2=0$, while $\dhat^2=0$ follows from $\partial^2=0$.
Let $\delta'=r_{F'}-(f-1)$, so that $\deg\psi=\delta-\delta'$. In
$(\dhat v-v\dhat)(a\otimes\phi)$, the two terms with $\partial^*\phi$
cancel by \eqref{merge}, and we find
\[
 (\dhat v-v\dhat)(a\otimes\phi)
       =\sum(-1)^{\delta'}a'\otimes\mu_F(\partial^*\psi,\phi).
\]
Here $\partial^*\psi$ has top degree $r_F-r_{F'}$ on $F/F'$. If
$\mu_F(\partial^*\psi,\phi)$ is nonzero on a monomial, the entries of
that monomial in $F$ span $F/F'$ and the remaining entries span $X$ over
$F$, which means that the whole monomial spans $X/F'$. We see that
$\dhat v-v\dhat$ preserves the upper flat, and in particular we have
\begin{equation}\label{eq:cover-relations}
 (\dhat v)_{X',X}=(v\dhat)_{X',X}\quad(X'\ne X),\qquad
 v_{X,H}\dhat_{H,X}=0\quad(H\lessdot X),
\end{equation}
where the second identity holds since every summand appearing in the
image of $\dhat_{H,X}$ has lower flat $F\le H$, which cannot satisfy
$H\vee F=X$ in \eqref{covers}.

First, we examine the action of $v$ from the hyperplanes onward. Write
$r=j+s$ with $0\le s\le j$ and consider the sequence
\begin{equation}\label{propercolumn}
 \BE_j(M)\xrightarrow{v}
 \bigoplus_{H\lessdot M}E_{j-1}(H)\xrightarrow{v}
 \bigoplus_{r_X=r-2}E_{j-2}(X)\xrightarrow{v}\cdots .
\end{equation}
Let $K_j$ be the kernel of $v$ on $\bigoplus_{H\lessdot M}E_{j-1}(H)$.
From the hyperplanes onward, all terms of \eqref{propercolumn} are
indexed by proper flats, and we use the pairings \eqref{eq:adjointness} on proper
flats to identify this tail with the corresponding part of the dual of
the $\dhat$-complex of index $s$ ending at $\BE_s(M)$. For a proper flat
$F<M$, the summands with lower flat $F$ in that $\dhat$-complex are
$A_{s,F}$ tensored with the dual augmented Orlik--Solomon complex of
$M/F$, which is exact since $r(M/F)>0$. When we pass to duals, we find
\[
                    K_j\simeq\BE_s(M)^*
\]
and see that \eqref{propercolumn} is exact at all terms past the
hyperplanes. Notice that we already have $\dim K_j=\dim\BE_s(M)$ before
we define a pairing at $M$. We show next that $v\colon\BE_j(M)\to K_j$
is injective.

Take $U=\IH(M)$, write $S_Z=S(M/Z)$ for $Z\in\LL(M)$, and form the
double complex $\BC_j$ of part~(iii) at $k=j$ with $\BE_f(M)$ in place
of $E_f(M)$. To see that $D=d+(-1)^iv_\iota$ satisfies $D^2=0$, we check
that $dv_\iota=v_\iota d$. Between two distinct flats of the same rank
we have at most two paths of length two, one through their join and one
through their meet. If both paths exist, we see from \eqref{commute}
that the maps on fibers agree and from \eqref{eq:cover-relations} that the maps on
the spaces $E_f$ agree. Whenever one of the two paths is absent, we know
from \eqref{eq:cover-relations} that the map on the spaces $E_f$ along the other path
is zero. In the same way, a two-step path from a flat $H$ back to itself
is zero through a lower cover $G\lessdot H$ since $\rho_H^G\iota_H^G=0$,
and is zero through an upper cover by \eqref{eq:cover-relations}.

We compute $H^{s-j}\BC_j$ via the two spectral sequences of the finite
double complex $\BC_j$ in bidegrees $(i,-f)$~\cite[Chapter~5]{Wei}.
First we fix $f$ and take the cohomology of $d$ in the coordinates
\eqref{coords}, where $\rho$ projects onto direct summands. Given a
proper flat $F<M$ and a flat $Z\ge F$, the summands for $(F,Z)$ form
$A_{f,F}\otimes S_Z^{j-f}$ tensored with the dual augmented
Orlik--Solomon complex on $[F,Z]$. Since this Orlik--Solomon complex is
exact for $Z>F$, we are left only with the diagonal summands $F=Z<M$,
which are
\[
           A_{f,F}\otimes S_F^{j-f}
                        \quad\text{in degree }t=r_F-2f.
\]
Here $r-r_F>0$ since $F<M$. From \eqref{soc} we see that any nonzero
summand has $2(j-f)>r-r_F$ and hence $r_F-2f>r-2j=s-j$. All nonzero
terms on the first page have total degree $t>s-j$, and thus we have
$H^{s-j}\BC_j=0$.

Next we fix $i$ and take the cohomology of $v_\iota$ in the coordinates
dual to \eqref{coords}, where $\iota$ identifies matching dual socle
summands. Here $r_X=i+f$, and the summand of $U_X^{j-f}$ at $Z\ge X$ is
$(S_Z^{s-i})^*$. If $(S_Z^{s-i})^*\ne0$, we must have $s-i\le r-r_Z$, or
$r_Z-i\le j$. Thus, whenever $Z<M$ is a proper flat with $r_Z\ge i$ and
$S_Z^{s-i}\ne0$, we obtain the entire sequence \eqref{eq:exact-sequence-v} on
$[\oo,Z]$ in column $i$, and by part~(ii) on $Z$ we can bound its
cohomology by
\[
                       A_{i,Z}^*\otimes(S_Z^{s-i})^* .
\]
We have $A_{i,Z}^*=0$ unless $2i\ge r_Z$, while for $Z<M$ we have
$(S_Z^{s-i})^*=0$ unless $2(s-i)>r-r_Z$. Since $2s\le r$, we cannot have
both inequalities at once, and hence no proper flat $Z<M$ appears on the
first page. At $Z=M$ we have $S(\oo)^{s-i}=0$ whenever $i\ne s$. Thus
only column $i=s$ can be nonzero on the first page, all higher
differentials are zero, and in the $Z=M$ summand of column $s$ before
taking cohomology we recover \eqref{propercolumn} up to the sign
$(-1)^s$. The term of column $s$ in total degree $s-j$ is $\BE_j(M)$,
and hence we find
\[
          \ker(v\colon\BE_j(M)\longrightarrow K_j)
                    \simeq H^{s-j}\BC_j=0.
\]

To determine the codimension of $v\BE_j(M)$ in $K_j$, we apply the
relation $\mathbf Y=\mathbf Q*\zeta_{-t}^{-1}$ from Section~\ref{flags}.
Since $\zeta_{-t}^{-1}(F,E(M))=|\mu(F,E(M))|t^{r-r_F}$, we find from the
induction hypothesis on proper flats $F<M$ that
\begin{align*}
 \sum_f\dim\BE_f(M)\,t^{r-f}
 &=\sum_{F<M}|\mu(F,E(M))|\,t^{r-r_F}Q_F(t)\\
 &=Y_M(t)-Q_M(t).
\end{align*}
The polynomial $Y_M(t)$ is palindromic of formal degree $r$ and
$q_j(M)=0$ for $2j\ge r$, and hence when we compare the coefficients of
$t^j$ and $t^s$ we find
\[
 \dim K_j-\dim\BE_j(M)
 =\dim\BE_s(M)-\dim\BE_j(M)
 =([t^j]-[t^s])\bigl(Y_M(t)-Q_M(t)\bigr)=q_s(M).
\]
Pick a linear complement $A_{j,M}$ to $v\BE_j(M)$ in $K_j$ and let $u_M$
be its inclusion into $K_j$. When $s=0$, we have $\BE_r(M)=0$ and
$\partial$ maps $O_M$ isomorphically onto $K_r$, in agreement with
\eqref{eq:diagonal-map}. If $j=s$, we have $A_{j,M}=0$, and for $2f<r$ we take
$A_{f,M}=0$.

We now have $E_s(M)=\BE_s(M)$, and $v$ maps $E_j(M)$ isomorphically onto
$K_j\simeq E_s(M)^*$. Since $\im\dhat$ spans $E_s(M)$, we can define a
perfect pairing between $E_j(M)$ and $E_s(M)$ by
\begin{equation}\label{eq:perfect-pairing}
       \langle x,\dhat a\rangle_M=\langle vx,a\rangle
                 \qquad(x\in E_j(M))
\end{equation}
for $a\in\bigoplus_{H\lessdot M}E_s(H)$, summing the pairings over the
hyperplanes on the right-hand side. To verify adjunction in both orders,
take $b$ and $a$ supported on single hyperplanes in degrees $j$ and $s$.
If those two hyperplanes are distinct, we see from \eqref{eq:cover-relations} and
adjunction on proper flats that
\[
 \langle v\dhat b,a\rangle
        =\langle vb,va\rangle=\langle b,v\dhat a\rangle ,
\]
where the middle expression sums over common lower covers and is zero
when none exist. When the two hyperplanes coincide, both outer
expressions are zero by \eqref{eq:cover-relations}. Thus we obtain $\langle\dhat
b,\dhat a\rangle_M=\langle b,v\dhat a\rangle$ from \eqref{eq:perfect-pairing} in
both cases. Since the vectors $\dhat a$ span $E_s(M)$, our pairing is
symmetric when $j=s$. When $j>s$, we define the pairing in the opposite
order by transposition, and from the same identity on the spanning set
$\im\dhat$ we obtain \eqref{eq:adjointness} with the two degrees interchanged. At
$Y=M$ we can now identify \eqref{eq:exact-sequence-v} with the dual of the
$\dhat$-complex of index $i$, in which all summands with $F<M$ are exact
and the summand with $F=M$ has kernel $A_{i,M}^*$. We have thus
established part~(ii) at $Y=M$.

Finally, we include the top summands $A_{f,M}$ to form the full complex
$\CC_k(\IH(M))$ of part~(iii). When $0\le k\le r$, we run the two
spectral sequence calculations for $\BC_j$ again with $(k,r-k)$ in place
of $(j,s)$ and find the summands on the first page in the following
table.
\begin{center}
\begin{tabular}{c|c|c}
 first differential & summand & $t$\\ \hline
 $d$ & $A_{f,F}\otimes S_F^{k-f}$ & $r_F-2f\le0$\\
 $(-1)^iv_\iota$ & $A_{i,Z}^*\otimes (S_Z^{r-i-k})^*$ & $2i-r_Z\ge0$
\end{tabular}
\end{center}
From the first filtration we have $t\le0$ and from the second we have
$t\ge0$, which shows that $H^t\CC_k(\IH(M))=0$ whenever $t\ne0$. At
$t=0$ we can only have $F=\oo$ and $Z=\oo$, and from \eqref{soc} we see
that $\dim H^0\CC_k(\IH(M))\le\min\{\dim S_\oo^k,\dim S_\oo^{r-k}\}=0$.
For $k>r$ we have $\CC_k(\IH(M))=0$. On a shifted summand $\IH(B)\langle
u\rangle$, we obtain the complex on $[\oo,B]$ with $k-u$ in place of
$k$, which is zero when $k<u$. At $B=\oo$ the complex is zero except
when $k=u$, where it reduces to $\QQ$ in degree $t=0$, and \eqref{eq:shifted-ih-cohomology}
follows.
\end{proof}

We now check that $B_1(M)$ agrees with the cokernel in \eqref{linearrel}
when $r(M)\ge3$. On $A_{1,p}=O_p$, the map $u_p$ takes $e_p$ to $1$.
From \eqref{covers} and \eqref{extendv} we see that the block of $v$
from a point $p$ to a hyperplane $K$ is zero when $p\le K$ and equals
$\pi_{K,p}^*$ when $p\not\le K$, and hence $v^*=\mathscr R_M$. We will
use this presentation again in Section~\ref{nondeg} when we compare
$B_1(M)$ with $B_1(M/x)$ in rank four.

\subsection{Normal maps}\label{normal}

For the rest of this section, and whenever a matroid is represented over
a field $\kk$ of characteristic zero in later sections, we extend
scalars from $\QQ$ to $\kk$. We write $V_X$ for the span of the columns
in a subset $X\subseteq E(M)$, with $V_M=V_{E(M)}$, and let each element
of $E(M)$ denote its column vector as well. Parallel elements represent
the same generator in $\OS(M)$, yet we keep all labels of $E(M)$ when we
sum over independent sets.

The space $B_0(M)$ is $O_M$, and we begin with linear maps $V_M\to O_M$
whose residues along proper flats have the same boundary property. When
$r(M)>0$, we say that a linear map $\gamma\colon V_M\to O_M$ is
\emph{normal} if
\[
        \partial_{M,H}\gamma(V_H)=0
                          \qquad\text{for all } H\lessdot M,
\]
and we write $\Nm(M)$ for the space of normal maps. Given a subspace
$U\subseteq V_M$, we define
\[
 C(M,U)=\bigcap_{\substack{H\lessdot M\\U\subseteq V_H}}
                   \ker\partial_{M,H},\qquad
 C(M,z)=C(M,\kk z).
\]
The field $\kk$ is infinite, and hence we can pick a vector $u\in U$
outside the finitely many proper subspaces $U\cap V_H$ for hyperplanes
$H$ with $U\not\subseteq V_H$. Every such general vector $u$ satisfies
$C(M,U)=C(M,u)$. For $r(M)>0$ we have $C(M,0)=0$ since $\partial$ is
injective on $O_M$, while in rank zero we set $C(\oo,0)=O_\oo=\kk$.

Suppose that $J$ is a proper flat of $M$ and $\gamma\in\Nm(M)$. We claim
that the residue of $\gamma$ along $J$ satisfies
\begin{equation}\label{eq:normal-residue}
            \Delta_J^M\gamma\in O_J\otimes\Nm(M/J).
\end{equation}
For any hyperplane $H\lessdot M$ containing $J$, we have
\[
 (1\otimes\partial_{M/J,H/J})\Delta_J^M\gamma
             =(-1)^{r(J)}\Delta_J^H\partial_{M,H}\gamma ,
\]
which is zero on $V_H$ since $\gamma$ is normal. Since the top boundary
on $M/J$ is injective, we see from these hyperplane components that
$\Delta_J^M\gamma$ is zero on $V_J$ and that the map it induces on
$V_M/V_J$ lies in $O_J\otimes\Nm(M/J)$. Similarly, any spanning
restriction of $M$ induces an inclusion on spaces of normal maps.
Indeed, each hyperplane of the restriction has the same column span as
its closure in $M$, while all other hyperplane components of $\partial$
are zero on the top Orlik--Solomon space of the restriction.

\begin{lemma}\label{lem:normal-maps}
Let $M$ be a loopless matroid of positive rank represented over $\kk$.
Then $\dim\Nm(M)=\beta(M)$ and every nonzero normal map is injective. In
particular, $\dim C(M,z)\ge\beta(M)$ for $0\ne z\in V_M$.
\end{lemma}

\begin{proof}
Let $n=r(M)$. Inside $\OS(M)\otimes V_M^*$ we consider the subcomplex
$\mathscr J_\bullet(M)$ with graded components
\[
                  \mathscr J_i=\bigoplus_{r_F=i}O_F\otimes(V_M/V_F)^*,
\]
where we apply $\partial$ on the first factor and the inclusion of
annihilators on the second. Since $(\OS(M),\partial)\otimes V_M^*$ is
exact when $n>0$, any cycle in $\mathscr J_{n-1}$ has the form
$\partial\gamma$ for a unique linear map $\gamma\colon V_M\to O_M$, and
$\partial\gamma$ belongs to $\mathscr J_{n-1}$ if and only if $\gamma$
is normal. Moreover, we have $\mathscr J_n=0$, and hence we obtain an
isomorphism $\Nm(M)\simeq H_{n-1}(\mathscr J_\bullet(M))$.

We claim next that $H_i(\mathscr J_\bullet(M))=0$ for all $i<n-1$. In
checking this claim we can pass to the simplification of $M$ without
changing $\mathscr J_\bullet(M)$. At $n=1$ no nonnegative degree is
smaller than $n-1$. If $n>1$ and the columns of the simplification form
a basis of $V_M$, we can expand $V_M^*$ in the dual basis to split
$\mathscr J_\bullet(M)$ into $n$ direct summands. The summand for each
column is isomorphic to the augmented simplicial chain complex of the
$(n-2)$-simplex on the other $n-1$ columns, and hence is exact.

Assume now that the simplified matroid is not free, so that we can pick
a point $p$ that is not a coloop. In the broken circuit basis of
$\OS(M)$ from the proof of \eqref{osdel}, a basis monomial $e_I$ appears
in $\mathscr J_\bullet(M)$ with coefficient space $(V_M/V_I)^*$, and
when $p\in I$ we can identify $(V_M/V_I)^*$ with the dual of
$(V_M/V_p)/(V_I/V_p)$. Thus \eqref{osdel} restricts to a short exact
sequence of chain complexes
\[
 0\longrightarrow \mathscr J_\bullet(M\del p)\longrightarrow \mathscr J_\bullet(M)
   \xrightarrow{\ \Delta_p\ }\mathscr J_{\bullet-1}(M/p)\longrightarrow0,
\]
where the differential on the quotient carries the opposite sign since
$\Delta_p\partial=-\partial\Delta_p$. By induction on the number of
points, $\mathscr J_\bullet(M\del p)$ has homology only in degree $n-1$
and $\mathscr J_\bullet(M/p)$ has homology only in degree $n-2$. From
the long exact homology sequence we see that the homology of $\mathscr
J_\bullet(M)$ is concentrated in degree $n-1$ and fits into the short
exact sequence
\begin{equation}\label{normaldel}
 0\longrightarrow\Nm(M\del p)\longrightarrow\Nm(M)
          \xrightarrow{\ \Delta_p\ }\Nm(M/p)\longrightarrow0 ,
\end{equation}
in which the map on cycles corresponds to $-\Delta_p$ since
$\Delta_p\partial\gamma=-\partial\Delta_p\gamma$. When we take the Euler
characteristic of $\mathscr J_\bullet(M)$, we obtain
\[
 \dim\Nm(M)=(-1)^{n-1}\sum_F\mu(\oo,F)(n-r_F)
           =(-1)^{n-1}\chi_M'(1)=\beta(M).
\]

To show that any nonzero normal map is injective, fix a nonzero vector
$z\in V_M$. We first verify by induction on $n\ge1$ that if an element
$b\in O_M$ has $\partial b$ supported on hyperplanes $H\lessdot M$ with
$z\in V_H$, then $b=0$. At $n=1$, no hyperplane contains $z$ in its span
and $\partial e_p=1$. Assume $n\ge2$ and take any flat $J$ of rank $n-2$
with $z\notin V_J$. At most one hyperplane $H\ge J$ can satisfy $z\in
V_H$, namely the flat with span $V_J+\kk z$ when such a flat exists, and
at $J$ the identity $\partial^2b=0$ reduces to
$\partial_{H,J}(\partial_{M,H}b)=0$ on this unique hyperplane $H$.
Hence, for any hyperplane $H$ with $z\in V_H$, the boundary of
$\partial_{M,H}b\in O_H$ is supported on hyperplanes of $H$ whose spans
contain $z$. By the induction hypothesis on $H$, we obtain
$\partial_{M,H}b=0$ for all such hyperplanes $H$, and hence $\partial
b=0$ and $b=0$.

Suppose now that $\gamma\in\Nm(M)$ satisfies $\gamma(z)=0$. Whenever $H$
is a hyperplane with $z\notin V_H$, the linear map
$\partial_{M,H}\gamma$ is zero on $V_H$ and at $z$, and hence is zero on
$V_M=V_H\oplus\kk z$. For any vector $v\in V_M$, the boundary of
$\gamma(v)$ is thus supported on hyperplanes whose spans contain $z$, so
$\gamma(v)=0$ by the first part of the proof. It follows that
$\gamma=0$. Since $\gamma(z)\in C(M,z)$ for all $\gamma\in\Nm(M)$ and
$\gamma\mapsto\gamma(z)$ is injective, we have $\dim
C(M,z)\ge\dim\Nm(M)=\beta(M)$.
\end{proof}

\subsection{Residues of normal maps}

The subspace $C(M,z)$ can strictly contain the space of values
$\{\gamma(z):\gamma\in\Nm(M)\}$. For example, when $M=U_{2,h}$ with
$h\ge3$ and $z\in V_M$ is a nonzero vector lying outside the $h$ column
lines, we have $C(M,z)=O_M$ of dimension $h-1$, whereas the values of
$\Nm(M)$ at $z$ form a subspace of dimension $\beta(M)=h-2$. By
contrast, we now show that the residues of $\Nm(M)$ along a proper flat
$X$ span the full tensor product $C(X,u)\otimes\Nm(M/X)$ for a general
vector $u\in V_X\cap V_{E(M)-X}$.

\begin{lemma}\label{lem:residue-image}
Let $X$ be a proper flat of a matroid $M$ represented over $\kk$, and
let $U=V_X\cap V_{E(M)-X}$. Then
\begin{equation}\label{eq:residue-image}
 \im\bigl(\Delta_X^M\colon\Nm(M)\longrightarrow
           O_X\otimes\Nm(M/X)\bigr)=C(X,U)\otimes\Nm(M/X).
\end{equation}
\end{lemma}

\begin{proof}
When $X=\oo$, the assertion holds immediately. Along a cover $H\lessdot
X$, we compute residues across the chain $H\le X\le M$ in two ways and
obtain
\[
  (\partial_{X,H}\otimes1)\Delta_X^M
       =(-1)^{r(H)}(1\otimes\Delta_{X/H}^{M/H})\Delta_H^M.
\]
Suppose that $U\subseteq V_H$. Then the subspaces $V_X/V_H$ and
$(V_{E(M)-X}+V_H)/V_H$ intersect trivially in $V_M/V_H$, which implies
that $X/H$ splits off as a rank-one direct summand of $M/H$, while the
complementary columns have positive rank since $X<M$. By Crapo's
criterion and Lemma~\ref{lem:normal-maps}, we have $\Nm(M/H)=0$. Using
\eqref{eq:normal-residue} at $H$ and at $X$, we deduce that $\im\Delta_X^M$ is
contained in $C(X,U)\otimes\Nm(M/X)$.

To prove the reverse inclusion, we pass to the simplification of $M$ and
argue by induction on the number of points. Let $p$ be a point of $X$.
When $p$ is a coloop of $M$, we have $U\subseteq V_{X-p}$ and
$\partial_{X,X-p}\colon O_X\to O_{X-p}$ is injective, so the right-hand
side of \eqref{eq:residue-image} is zero.

Suppose now that $p$ is not a coloop of $M$, and let $\theta\in
C(X,U)\otimes\Nm(M/X)$. Let $\bar U$ denote the image of $U$ in
$V_M/V_p$. Since the boundary conditions on $X/p$ come from hyperplanes
of $X$ containing $p$ and $V_p\subseteq V_X$ implies $\bar
U=(V_X/V_p)\cap((V_{E(M)-X}+V_p)/V_p)$, we see that
$(\Delta_p\otimes1)\theta$ belongs to $C(X/p,\bar U)\otimes\Nm(M/X)$. By
the induction hypothesis on $M/p$, we can write
$(\Delta_p\otimes1)\theta=\Delta_{X/p}^{M/p}\bar\gamma$ for some map
$\bar\gamma\in\Nm(M/p)$, and by \eqref{normaldel} we may lift
$\bar\gamma$ to $\Nm(M)$. When we subtract the residue of this lift
along $X$ from $\theta$, we obtain an element $\xi\in
C(X,U)\otimes\Nm(M/X)$ in the kernel of $\Delta_p\otimes1$.

If $p$ is a coloop of $X$, then $\Delta_p$ is injective on $O_X$ and
hence $\xi=0$. Otherwise, it follows from \eqref{osdel} that $\xi$ lies
in $O_{X-p}\otimes\Nm(M/X)$. In $M\del p$, the flat $X-p$ still spans
$V_X$, so $V_{X-p}\cap V_{E(M\del p)-(X-p)}=U$ and $(M\del
p)/(X-p)=M/X$. Moreover, each hyperplane of $X-p$ has the same span as
its closure in $X$, and hence $\xi$ belongs to
$C(X-p,U)\otimes\Nm((M\del p)/(X-p))$. By the induction hypothesis on
$M\del p$, we have $\xi=\Delta_{X-p}^{M\del p}\gamma_0$ for some map
$\gamma_0\in\Nm(M\del p)$, which embeds into $\Nm(M)$ via the spanning
restriction $M\del p$. Since all bases of $M\del p$ meet $X$ inside
$X-p$, this inclusion commutes with $\Delta_X^M$.
\end{proof}

\subsection{Evaluation of normal maps}

Let $d$ be an integer with $0\le2d<r(M)$, and let $z\in V_M$. Since
$A_{d,M}=0$ in this range, we see from \eqref{eq:dual-kernel} that $B_d(M)$ is a
quotient of
\[
            E_d(M)^*=\bigoplus_{F<M} A_{d,F}^*\otimes O_{M/F}.
\]
Let $z_F$ denote the image of $z$ in $V_M/V_F$, and set
\[
 W_F(M,z)=\{\gamma(z_F):\gamma\in\Nm(M/F)\},\qquad
 C_F(M,z)=C(M/F,z_F),
\]
both of which are zero when $z\in V_F$. To measure how many classes in
$B_d(M)$ come from evaluating normal maps at the projections of $z$, we
define $\varepsilon_d(M,z)$ as the rank of the composite map
\begin{equation}\label{evaluation}
 \bigoplus_{F<M} A_{d,F}^*\otimes W_F(M,z)
       \lhook\joinrel\longrightarrow E_d(M)^*
       \longrightarrow B_d(M),
\end{equation}
and define $\widetilde\sigma_d(M,z)$ in the same way with $C_F(M,z)$ in
place of $W_F(M,z)$. By duality, we may view these two integers as the
ranks obtained when we restrict all functionals in $B_d(M)^*$ in
\eqref{eq:dual-kernel} simultaneously to the respective subspaces of $E_d(M)^*$,
and in particular we have
\[
        \varepsilon_d(M,z)\le\widetilde\sigma_d(M,z)\le q_d(M).
\]
We show in Lemma~\ref{lem:complement-independence} that neither $\varepsilon_d(M,z)$ nor
$\widetilde\sigma_d(M,z)$ depends on the choice of complements $A_{f,F}$
in Theorem~\ref{thm:adjoint-maps}. Theorem~\ref{charzero} will follow once we
prove that $\varepsilon_d(M,z)$ is positive in all allowed degrees.

\begin{theorem}\label{direction}
Let $M$ be a connected loopless matroid represented over a field of
characteristic zero. If $0\le2d<r(M)$, then $\varepsilon_d(M,z)>0$ for
every nonzero vector $z\in V_M$.
\end{theorem}

At $d=0$ we already have $\varepsilon_0(M,z)=\beta(M)>0$ by
Lemma~\ref{lem:normal-maps}. When $d>0$, we prove in Section~\ref{nondeg} by
induction on $r(M)$ that the subspace on the left-hand side of
\eqref{evaluation} does not lie in $\im v^*$. In one case of our
induction we compare the linear sections of a quotient map associated
with the bases of a contraction, and we prepare this linear algebra
next.

\subsection{Interpolation on bases}\label{interpolate}

Let $N$ be a connected matroid of rank $\nu>0$ represented over $\kk$ by
columns $b_e$ spanning $V_N$, and suppose we have a vector $a_e$ in a
vector space $W$ for each element $e$ of $N$. Each basis $I$ of $N$
determines a unique linear map $\ell_I\colon V_N\to W$ with
$\ell_I(b_e)=a_e$ for all $e\in I$. Given a nonzero vector $w\in V_N$,
we can test how $\ell_I(w)$ changes across the bases $I$ by pairing
these maps with cycles of bases.

Fix a total order on the elements of $N$. We identify oriented
independent sets of size $i$ with basis vectors in the $i$th exterior
power of the label space, equipped with the augmented simplicial
boundary satisfying $\partial p=1$ on all elements $p$, and write
$Z_{\rm ind}(N)$ for the space of cycles in top degree $\nu$. For any
matroid, this augmented complex of independent sets has homology only in
degree $\nu$. Indeed, after we discard loops we can argue by induction
on the number of elements starting from rank zero. If $N$ has a coloop,
its independence complex is a cone and has zero augmented homology.
Otherwise we choose an element $p$ for which $N\del p$ still has rank
$\nu$. The quotient of the complex of $N$ by that of $N\del p$ is the
shifted complex of $N/p$ with negated boundary, and from the long exact
homology sequence we see that the complex of $N$ is exact in degrees
less than $\nu$.

Now let $w\in V_N$ be a nonzero vector. For a cycle $\eta=\sum_I\eta_I
I\in Z_{\rm ind}(N)$ and a functional $\phi\in O_N^*$, we define
\begin{equation}\label{eq:cycle-pairing}
           U(\eta,\phi)=\sum_I\eta_I\phi(e_I)\ell_I(w),
\end{equation}
summing over the bases $I$ of $N$ written in increasing order. Since
$\partial\eta=0$ and $\partial$ is injective on $O_N$, we have
$\sum_I\eta_Ie_I=0$ in $O_N$, which shows that we may add a single
linear map $V_N\to W$ to all of the maps $\ell_I$ without changing
\eqref{eq:cycle-pairing}.

\begin{lemma}\label{triangular}
Suppose that no linear map $V_N\to W$ takes $b_e$ to $a_e$ for all
labels $e$. Let $c=\beta(N)$. There are cycles $\eta_1,\ldots,\eta_c$
and functionals $\phi_1,\ldots,\phi_c$ such that
\[
 U(\eta_i,\phi_h)=0\quad(i<h),\qquad
 U(\eta_i,\phi_i)\ne0\quad(1\le i\le c).
\]
\end{lemma}

\begin{proof}
We proceed by induction on the number of elements of $N$. When $\nu=1$,
all singletons are bases and the maps $\ell_{\{e\}}$ cannot all
coincide, since otherwise their common value $L$ would satisfy
$L(b_e)=a_e$ for all elements $e$. Hence we can choose elements $p$ and
$q$ for which $\ell_{\{p\}}\ne\ell_{\{q\}}$, and these two maps on the
line $V_N$ must disagree at $w\ne0$. Since $c=1$, we can take the cycle
$p-q$ together with the functional sending $e_p=e_q$ to $1$.

Suppose now that $\nu\ge2$. We first show that we can keep one
representative from each parallel class of $N$ so that the system
$L(b_e)=a_e$ still has no linear solution $L\colon V_N\to W$. Indeed, if
every choice of representatives had a solution, then two choices
differing on a single parallel class would have solutions agreeing on
all other parallel classes. Since $N$ is connected and has rank at least
two, those other parallel classes span $V_N$ and the two solutions would
be equal. By changing one representative at a time we would obtain a
single linear map $L\colon V_N\to W$ with $L(b_e)=a_e$ for all elements
$e$. When we pass to a simplification, $O_N$ and $\beta(N)$ are
unchanged and cycles on the chosen representatives embed into $Z_{\rm
ind}(N)$, so we may assume henceforth that $N$ is simple.

We show next that there exists a point $p$ with $b_p\notin\kk w$ such
that either $N\del p$ is disconnected or the system restricted to $N\del
p$ has no linear solution. If there were no such point, we could use the
fact that a simple connected matroid of rank $\nu\ge2$ has at least
three points to pick two distinct points $p$ and $q$ with
$b_p,b_q\notin\kk w$. Then $N\del p$ would be connected and of rank
$\nu\ge2$, which means that $q$ is not a coloop of $N\del p$ and the
points outside $\{p,q\}$ span $V_N$. If we had linear solutions on
$N\del p$ and on $N\del q$, those two maps would agree on the spanning
set $E(N)\setminus\{p,q\}$ and hence on all of $V_N$, and would define a
solution on $N$.

Choose such a point $p$ with $b_p\notin\kk w$ so that we have no
solution on $N\del p$ whenever $N\del p$ is connected. Pick a linear map
$L\colon V_N\to W$ with $L(b_p)=a_p$ and replace $a_e$ by $a_e-L(b_e)$
for all elements $e$. Under this change neither our hypothesis nor the
sums \eqref{eq:cycle-pairing} are altered, and we now have $a_p=0$. If we had a
linear solution on $N/p$, we could pull it back to $V_N$ to get a
solution on $N$, while the image of $w$ in $V_N/\kk b_p$ is nonzero
since $b_p\notin\kk w$. Thus we may apply the induction hypothesis to
$N\del p$ when $N\del p$ is connected and to $N/p$ when $N/p$ is
connected, taking no pairs from a minor that is disconnected. By
\eqref{normaldel} and Lemma~\ref{lem:normal-maps}, the number of pairs we obtain
from the two minors together is $\beta(N\del p)+\beta(N/p)=c$.

We list the pairs from $N\del p$ before the pairs from $N/p$. Since
$r(N\del p)=\nu$, the cycles we took on $N\del p$ already lie in $Z_{\rm
ind}(N)$, and we extend their functionals along $O_{N\del
p}\hookrightarrow O_N$. For a pair $(\eta,\psi)$ from $N/p$, we regard
$\eta$ as a cycle of degree $\nu-1$ on the independent sets of $N\del
p$. Since the complex on $N\del p$ is exact in degree $\nu-1$, we can
pick a chain $\xi$ on $N\del p$ with $\partial\xi=\eta$ and take the
pair
\[
                    (p\wedge\eta-\xi,\,\psi\Delta_p).
\]
We have $\partial(p\wedge\eta-\xi)=\eta-\eta=0$, and $\psi\Delta_p$ is
zero on $O_{N\del p}$, and hence we get zero in the upper right block of
the matrix of values \eqref{eq:cycle-pairing}. In the lower right block we only have
terms from bases $I$ containing $p$. When we move $p$ to the front in
$p\wedge\eta$ and in $\Delta_p$, the two signs cancel, and since $a_p=0$
we can factor $\ell_I$ through $V_N/\kk b_p$. Hence the two diagonal
blocks are the triangular matrices we obtained on $N\del p$ and $N/p$.
\end{proof}

\begin{corollary}\label{spaninterpolation}
Suppose the columns $(a_e,b_e)$ span $W\oplus V_N$. For each functional
$\phi\in O_N^*$ the image $U(Z_{\rm ind}(N),\phi)$ is either zero or all
of $W$.
\end{corollary}

\begin{proof}
Assume $W\ne0$ and take a nonzero functional $\lambda\in W^*$. Since the
vectors $(\lambda(a_e),b_e)$ span $\kk\oplus V_N$, no linear functional
on $V_N$ sends $b_e$ to $\lambda(a_e)$ for all elements $e$. For a cycle
$\eta\in Z_{\rm ind}(N)$, define a linear map
$\Gamma_{\eta,\lambda}\colon V_N\to O_N$ by
\[
       \Gamma_{\eta,\lambda}(y)=
             \sum_I\eta_I\,\lambda(\ell_I(y))e_I .
\]
To verify that $\Gamma_{\eta,\lambda}\in\Nm(N)$, take a hyperplane
$H\lessdot N$, a vector $y\in V_H$, and a basis $J$ of $H$. All bases
$I$ of $N$ extending $J$ have the same value $\ell_I(y)$ at $y$. Since
$\partial\eta=0$, the coefficient of $e_J$ in the boundary of the sum
defining $\Gamma_{\eta,\lambda}(y)$ is already zero in the exterior
algebra before we pass to $\OS(N)$. As $J$ runs over the bases of $H$,
we obtain $\partial_{N,H}\Gamma_{\eta,\lambda}(y)=0$ in $\OS(N)$, and
hence $\Gamma_{\eta,\lambda}\in\Nm(N)$. When we apply
Lemma~\ref{triangular} to the scalars $\lambda(a_e)$, we obtain cycles
$\eta_i$ and functionals $\phi_h$ for which the matrix
$\phi_h(\Gamma_{\eta_i,\lambda}(w))$ is triangular with nonzero diagonal
entries. By Lemma~\ref{lem:normal-maps} the vectors $\Gamma_{\eta,\lambda}(w)$
span a subspace of dimension at least $\beta(N)=\dim\Nm(N)$, which means
that $\eta\mapsto\Gamma_{\eta,\lambda}$ maps $Z_{\rm ind}(N)$ onto
$\Nm(N)$.

From $\lambda(U(\eta,\phi))=\phi(\Gamma_{\eta,\lambda}(w))$ we see that
$\lambda$ is zero on $U(Z_{\rm ind}(N),\phi)$ if and only if $\phi$ is
zero on $\{\gamma(w):\gamma\in\Nm(N)\}$. Since this condition on $\phi$
does not depend on $\lambda\in W^*\setminus\{0\}$, either $U(Z_{\rm
ind}(N),\phi)=0$ or no nonzero functional in $W^*$ is zero on $U(Z_{\rm
ind}(N),\phi)$, in which case $U(Z_{\rm ind}(N),\phi)=W$.
\end{proof}

\section{Truncation and products over a flat}\label{products}

When $M$ decomposes as $(M|X)\oplus(M/X)$ across a flat $X$, we can
combine classes on $M|X$ and $M/X$ directly by taking tensor products.
However, for the induction in Section~\ref{nondeg}, we need a product
operation when such a direct-sum decomposition holds only on certain
intervals of $\LL(M)$. In \eqref{eq:dual-kernel} all generators are defined at
the top flat of $M$. Using a connecting homomorphism, we identify
$B_d(M)$ with a homology group of cycles supported on proper flats so
that we can restrict which flats appear.

\subsection{A truncated complex}\label{truncation}

We first dualize the complex of Theorem~\ref{thm:adjoint-maps}(iii) and impose an
upper bound on the ranks of the flats in the support, expressed through
annihilators of products of the degree-one operators $y_x$. In
Section~\ref{sec:higher-homotopies} we will apply this bound on the rank to families of
contractions.

Let $L$ be a finite ground set and let $U$ be a direct sum of
nonnegative shifts of modules $\IH(B)$ for flats $B$ of a fixed matroid
on $L$. For any summand $\IH(B)$, we let elements of $L\setminus B$ act
by zero, and if a matroid has loops we delete them before forming flats
and let their labels act by zero as well. Write $y^J=\prod_{x\in J}y_x$
for $J\subseteq L$, and for an integer $m\ge0$ set
\[
       \operatorname{Ann}_m(L,U)=
       \bigcap_{\substack{J\subseteq L\\ |J|=m+1}}\ker y^J.
\]
Given integers $a>0$ and $b\ge0$, we form a chain complex $K(U;a,b)$
whose group in degree $p-f$ is the direct sum over $0\le f\le b$ of
\begin{equation}\label{eq:truncated-complex}
 K_{p,f}(U;a,b)=
  \bigoplus_{r(Y)=p+f} E_f(Y)^*\otimes
     \bigl(y_YU\cap\operatorname{Ann}_{b-f}(L,U)\bigr)^{a+f}
                 \qquad(0\le f\le b),
\end{equation}
where $Y$ runs over all flats and $y_Y$ is the product of the generators
over a basis of $Y$. We call $p-f$ the horizontal degree when a second
grading is present.

The differential on $K(U;a,b)$ is $D_K=d_{\downarrow}+(-1)^p
d_{\uparrow}$, where $d_{\downarrow}=\dhat^*\otimes\iota$ decreases $p$
by $1$ and $d_{\uparrow}=v^*\otimes\rho$ increases $f$ by $1$. On
fibers, $d_{\downarrow}$ acts toward a lower cover of $Y$ by the
inclusion of coefficient spaces. The map to an upper cover $Y'\gtrdot Y$
is multiplication by $y_x$ for any element $x\in Y'-Y$, which does not
depend on the choice of $x$ since $y_xy_Y=y_{Y'}$. Since $y_x^2=0$, we
have
$y_x\operatorname{Ann}_{b-f}(L,U)\subseteq\operatorname{Ann}_{b-f-1}(L,U)$
when $f<b$, while for $f=b$ the operator $y_x$ is zero on the
coefficient space. Just as in the proof of Theorem~\ref{thm:adjoint-maps}, we see
from \eqref{commute} and \eqref{eq:cover-relations} that $D_K^2=0$. Let
$K^{<}(U;a,b)$ denote the subcomplex spanned by the columns with $p<a$.

Consider now a single shifted module $U=\IH(B)\langle u\rangle$ of rank
$t=r(B)$ and center $c=t+2u$. Only flats $Y\le B$ contribute to
\eqref{eq:truncated-complex}, and in the coordinates \eqref{coords} the coefficient
space at $Y$ in \eqref{eq:truncated-complex} is the subspace of $\IH(B/Y)^{a-p-u}$
given by
\begin{equation}\label{eq:support-coordinates}
           \bigoplus_{\substack{Y\le Z\le B\\ r(Z)\le p+b}}
                          S(B/Z)^{a-p-u}.
\end{equation}
Indeed, an element with a nonzero component at a flat $Z$ with
$r(Z)-r(Y)>b-f$ is not annihilated when we multiply by $b-f+1$
independent elements of $Z/Y$. On the other hand, any product of $b-f+1$
elements is zero on all summands in \eqref{eq:support-coordinates}. We call $Z$ the
support of a coordinate in $S(B/Z)^{a-p-u}$. Along a cover $Y\lessdot
Y'$, the fiber factor $\rho_{Y'}^Y$ of $d_{\uparrow}$ projects onto the
summands whose supports contain $Y'$. For the component of
$d_{\downarrow}$ from $Y$ to a lower cover $J\lessdot Y$, take a vector
$w$ supported at $Z$ and examine the coordinate of its image at $Z'\ge
J$. If $Y\le Z'$ we have $\rho_{Z'}^J\iota_Y^J=0$ by \eqref{commute}.
When $Y\not\le Z'$, the composite $\rho_{Z'}^J\iota_Y^J$ factors through
$\rho_{Z'\vee Y}^Y$, which is zero on $w$ unless $Z'\vee Y\le Z$. Hence
we can obtain a nonzero coordinate at $Z'$ only when $Z'\le Z$ and
$Y\not\le Z'$, and every nonzero component of $d_{\downarrow}$ strictly
decreases the rank of the support.

\begin{lemma}\label{lem:truncation-vanishing}
For $U=\IH(B)\langle u\rangle$ with $u\ge0$, both $K(U;a,b)$ and
$K^{<}(U;a,b)$ have zero homology in degrees
\begin{equation}\label{eq:vanishing-range}
                         l\ge2a-c,\qquad l>0.
\end{equation}
\end{lemma}

\begin{proof}
Fix a column index $p$ and take homology in column $p$ with respect to
$d_{\uparrow}$. For any support $Z$ in \eqref{eq:support-coordinates} we have $r(Z)\le
p+b$, and hence column $p$ decomposes over $Z$ as the direct sum of the
dual of \eqref{eq:exact-sequence-v} on $[\oo,Z]$ at $i=p$, tensored with
$S(B/Z)^{a-p-u}$. Since \eqref{eq:exact-sequence-v} is exact away from its first term,
column $p$ has nonzero homology only at $Y=Z$ with $r(Z)=p+f$. If $Z<B$
and $S(B/Z)^{a-p-u}\ne0$, we see from \eqref{soc} that
$2(a-p-u)>t-r(Z)=t-p-f$, which gives $p-f<2a-c$ outside \eqref{eq:vanishing-range}.
For $Z=B$, column homology can be nonzero only if $a-p-u=0$ and $p+f=t$,
where we have
\[
          p=a-u,\qquad f=f_0=t-a+u,\qquad p-f=2a-c.
\]

Assume now that $2a-c>0$ and that the summand for $Z=B$ occurs in the
complex. Every cycle $z_0$ of degree $2a-c$ in $K(U;a,b)$ is also a
cycle in the larger complex $\widetilde K$ formed when we drop both the
annihilator condition and the cutoff $f\le b$. On $\IH(B/Y)$, the degree
complementary to $a-p-u$ is $(t-p-f)-(a-p-u)=f_0-f$. Under the
Poincar\'e pairings on fibers, we can identify $\widetilde K$ with the
dual of $\CC_{f_0}(\IH(B))$, which is zero for $f>f_0$. From $p-f>0$ and
$p+f=t$ we have $t>0$, and hence $\CC_{f_0}(\IH(B))$ is exact by
\eqref{eq:shifted-ih-cohomology}. No term of $d_{\downarrow}$ has target $Y=B$, and hence
the $B$-component of $z_0$ is a $d_{\uparrow}$-boundary in $\widetilde
K$. Since $f_0\le b$, the whole column for $Z=B$ already lies inside
$K(U;a,b)$, and thus this component is a $d_{\uparrow}$-boundary in
$K(U;a,b)$ as well. At $u=0$, summands with $Z=B$ can occur only in
column $p=a$, which the truncation removes. For $u>0$, every nonzero
term satisfies $p\le a-u<a$ by \eqref{eq:support-coordinates}, so
$K^{<}(U;a,b)=K(U;a,b)$.

Now let $x$ be a nonzero cycle of degree $l$ in the range \eqref{eq:vanishing-range},
and let $p$ be the largest column index for which $x_p\ne0$. We have
$d_{\uparrow}x_p=0$, and by exactness for $Z<B$ and the preceding
argument for $Z=B$ we obtain a chain $y$ in column $p$ with
$x_p=d_{\uparrow}y$. When we subtract $(-1)^p D_K y$ from $x$, we obtain
a homologous cycle supported in columns less than $p$, and by induction
on $p$ we see that $x$ is a boundary.
\end{proof}

\subsection{Homology supported on proper flats}

We now apply the truncated complex to $U=\IH(M)$ to represent $B_d(M)$
by cycles supported on proper flats. Let $M$ be a matroid of rank
$n=2d+s$ with $s\ge1$, set $a=d+s$, and write $K(M)=K(\IH(M);a,d)$ with
$L=E(M)$. Whenever a socle summand in \eqref{eq:support-coordinates} is nonzero, we have
$a-p\le n-r(Z)$, and hence $r(Z)\le p+d$ holds automatically. Thus no
summands are omitted by the bound on $r(Z)$, and $K(M)$ is the full dual
of $\CC_d(\IH(M))$, which is exact by Theorem~\ref{thm:adjoint-maps}(iii).

We obtain the subcomplex $K^{<}(M)$ from $K(M)$ by dropping column
$p=a$. Indeed, all nonzero summands in \eqref{eq:support-coordinates} have $p\le a$, and
since $S(\oo)=\QQ$ while $S(M/Z)^0=0$ for $Z<M$, column $p=a$ consists
solely of the summands with $Z=M$. Up to the sign $(-1)^a$, we can
identify $K(M)/K^{<}(M)$ with the dual of \eqref{eq:exact-sequence-v} at $Y=M$ and
$i=a$, whose homology is $B_d(M)$ in degree $a-d=s$ and zero in every
other degree. From the connecting homomorphism in the long exact
homology sequence we obtain an isomorphism
\begin{equation}\label{eq:connecting-isomorphism}
 \begin{aligned}
 B_d(M)&=\operatorname{coker}\left[
   \bigoplus_{Y\lessdot M}E_{d-1}(Y)^*
                  \xrightarrow{v^*}E_d(M)^*\right],\\
 B_d(M)&\xrightarrow{\ \sim\ } H_{s-1}(K^{<}(M)),\qquad
                     [\theta]\longmapsto[d_{\downarrow}\theta].
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:lower-ideal-injection}
Let $\mathcal A$ be a lower ideal of proper flats of $M$, and fix an
integer $b'$ with $0\le b'\le d$. The inclusion in $K^{<}(M)$ of the
subcomplex on supports $Z\in\mathcal A$ with $r(Z)\le p+b'$ induces an
injection on homology in degree $s-1$.
\end{lemma}

\begin{proof}
Neither $d_{\uparrow}$ nor $d_{\downarrow}$ moves a support outside
$\mathcal A$ or violates $r(Z)\le p+b'$, and hence the summands with
$Z\in\mathcal A$ and $r(Z)\le p+b'$ form a subcomplex of $K^{<}(M)$.
Given a pair $(p,Z)$ with $Z<M$, the $d_{\uparrow}$-column indexed by
$(p,Z)$ either lies wholly inside this subcomplex or maps isomorphically
onto the corresponding column of the quotient complex. Since all
supports occurring in $K^{<}(M)$ are proper flats $Z<M$, we know from
the proof of Lemma~\ref{lem:truncation-vanishing} that any homology class in such a column
has degree $p-f<2a-n=s$. Thus the quotient complex has zero homology in
degree $s$, and from the long exact homology sequence we conclude that
the induced map in degree $s-1$ is injective.
\end{proof}

\subsection{Contractions indexed by independent sets}\label{centers}

When we contract external elements of $M$ and restrict the module
structure to internal elements, the range in \eqref{eq:vanishing-range} is determined
by the centers of the resulting pure summands. To control those centers,
we form an alternating cochain complex of contractions by independent
external sets and show that after we split off contractible pairs of
summands, every summand left in degree $i$ has center at least $r(M)-i$.

Let $M$ have rank $n$, and partition $E(M)=L\sqcup O$ into a set $L$ of
internal labels and a linearly ordered set $O$ of external labels. Form
the cochain complex
\begin{equation}\label{eq:contraction-complex}
 C^i=\bigoplus_{\substack{I\subseteq O,\ |I|=i\\ I\text{ independent}}}
                                      \IH(M/I).
\end{equation}
Given an independent subset $I\subseteq O$, we identify
$\IH(M/I)=\IH(M/\cl_M I)$ with the fiber of $\IH(M)$ at $\cl_M I$, and
let the differential insert one element of $O$ with the simplicial sign
and restrict between fibers. Two independent subsets of $O$ with the
same closure in $M$ still index distinct summands in \eqref{eq:contraction-complex}, on
which we use the same socle projections \eqref{coords}. This
differential has internal degree zero and commutes with $y_x$ for all
$x\in L$, while labels in $L\cap\cl_M I$ act by zero on $\IH(M/I)$.

By Proposition~\ref{decompose}, on restriction to $L$ each group $C^i$
is a direct sum of pure summands. From Lemma~\ref{rigid} we see that no
block of the differential raises the center, and any block between two
summands of equal center is a scalar multiple of the identity on
identical shifted modules. If there is a nonzero block between two
summands of the same center, we can use it to split off a contractible
direct summand of $C^\bullet$. Since no two-step path through those two
summands can increase the center, removing that pair changes a block
between summands of center $c'$ only when the pair itself has center
$c'$. Thus, for any center $c$, the number of summands of center $c$
left in $C^i$ is the dimension of the $i$th cohomology group of the
scalar complex at center $c$. Anticipating Section~\ref{sec:higher-homotopies}, we refer
to $C^i$ as row $i$.

\begin{lemma}\label{lem:center-bound}
Every summand of center $c$ remaining in row $i$ satisfies
\begin{equation}\label{eq:center-bound}
                             c+i\ge n .
\end{equation}
\end{lemma}

\begin{proof}
Given a subset $J\subseteq L$ of cardinality $l$, consider the additive
functor
\[
        \mathcal Q_J(U)=y^J U\cap\bigcap_{x\in L}\ker y_x .
\]
Since $\mathcal Q_J$ respects chain homotopies, we may compute
$H^\bullet(\mathcal Q_J(C^\bullet))$ before we split off contractible
pairs. For a summand $\IH(M/I)$ in \eqref{eq:contraction-complex}, we have $\mathcal
Q_J(\IH(M/I))=0$ when $I\cup J$ is dependent in $M$, whereas when $I\cup
J$ is independent in $M$ the space $\mathcal Q_J(\IH(M/I))$ lies in the
fiber at $\cl_M(I\cup J)$. In internal degree $b_0$, the coordinates
\eqref{coords} decompose $\mathcal Q_J(\IH(M/I))^{b_0}$ as the direct
sum of
\[
 S(M/G)^{b_0-l},\qquad G\supseteq I\cup J,\quad
                  G\cap L\subseteq\cl_M(I\cup J),
\]
since an element of $(G\cap L)\setminus\cl_M(I\cup J)$ would map a
nonzero coordinate at $G$ nontrivially under restriction. Whenever
$I'=I+e\subseteq O$ satisfies $r(I'\cup J)=|I'|+l$, with each index of
$\rho$ or $\iota$ standing for its closure in $M$ we have
\[
 \rho_{I'}^I\iota_{I\cup J}^I
     =\iota_{I'\cup J}^{I'}\rho_{I'\cup J}^{I\cup J}
\]
by \eqref{commute}, whereas $\mathcal Q_J(\IH(M/I'))=0$ if $I'$ is
independent and $I'\cup J$ is dependent. Thus, on the copies of
$S(M/G)^{b_0-l}$ attached to a given flat $G$, the differential of
$\mathcal Q_J(C^\bullet)$ acts by signed identity maps.

Now let $G$ be a flat containing $J$, with $J$ independent in $M$, since
otherwise no summand at $G$ appears. The scalar cochain complex tensored
with $S(M/G)^{b_0-l}$ has a basis indexed by the subsets $I\subseteq
O\cap G$ that are independent in $(M|G)/J$ and span all internal labels
of $(M|G)/J$, where elements of $\cl_M J-J$ are retained as loops of
$(M|G)/J$. We check by induction on $|(O\cap G)\setminus\cl_M J|$ that
the cohomology of this scalar complex is concentrated in degree
$r(G)-l$. At $|(O\cap G)\setminus\cl_M J|=0$, the empty subset spans the
internal elements if and only if $r(G)=l$. After discarding external
elements that are loops of $(M|G)/J$, suppose first that one of the
remaining external elements is a coloop of $(M|G)/J$. We can adjoin the
coloop to any independent set omitting it without losing independence.
The enlarged set spans the internal elements if and only if the original
set does, so the cochain complex is contractible. Otherwise, we pick a
remaining external element that is not a coloop. The basis subsets
containing that element span the shifted complex for its contraction,
whereas the quotient complex is the complex for its deletion, and from
the long exact cohomology sequence we complete the induction. We
conclude that $\mathcal Q_J(C^\bullet)^{b_0}$ can have nonzero
cohomology in degree $i$ only if there exists a flat $G$ with
\begin{equation}\label{eq:socle-rank-bound}
 r(G)=i+l,\qquad S(M/G)^{b_0-l}\ne0,\qquad
                       2b_0\ge n-i+l,
\end{equation}
where the inequality on $b_0$ follows from \eqref{soc}.

After all contractible pairs of summands of equal center have been split
off, every nonzero block of the differential strictly decreases the
center. Among the remaining summands $\IH(B)\langle u\rangle$ for which
$c+i$ is minimal, we select one lying in the highest possible row $i$.
No nonzero component of the differential can leave this summand. Indeed,
an outgoing component would have target center at most $c-1$ in row
$i+1$. A strictly smaller sum of center and row index would contradict
the minimality of $c+i$, while equality would contradict the choice of
the highest row $i$. Now let $l=r(B)$ and choose a basis $J$ of $B$, so
the top-degree component of $\IH(B)\langle u\rangle$ defines a nonzero
element of $\mathcal Q_J$ in internal degree $b_0=l+u$. Suppose that a
summand in row $i-1$ has a nonzero component into our chosen summand.
Then its center $c'$ satisfies $c'>c$. On that summand in row $i-1$,
either $J$ is dependent and $\mathcal Q_J$ is zero, or $J$ is
independent and we see from \eqref{soc} modulo $J$ that $\mathcal Q_J$
is concentrated in internal degrees at least $(c'+l)/2>b_0$. Thus our
element in degree $b_0$ is a cocycle in $\mathcal Q_J(C^\bullet)^{b_0}$
of degree $i$ that cannot be a coboundary. Taking $b_0=l+u$ in
\eqref{eq:socle-rank-bound}, we obtain $c+i=l+2u+i\ge n$.
\end{proof}

\subsection{Products over a flat}\label{splitproducts}

We now combine evaluation classes on a flat $X$ with evaluation classes
on $M/X$ whenever the flats of $M/X$ avoiding the projected vector split
as direct sums over $X$. Let $X$ be a nonempty proper flat of a matroid
$M$ represented over $\kk$, set $N=M/X$, and let $z\in V_M\setminus V_X$
have image $\bar z$ in $V_N$. For any subset $G\subseteq E(N)$, write
$V_G^N=(V_G+V_X)/V_X$ for its span in $V_N$. Given a flat $G$ of $N$, we
write $Z_G=X\cup G$ and say that $G$ \emph{splits} if
\[
                     M|Z_G=(M|X)\oplus(N|G)
\]
as labeled matroids. Every flat of $N$ contained in a split flat $G$ is
a flat of $M$ and splits as well. In Section~\ref{nondeg} we will choose
$X$ to be maximal among connected flats whose spans do not contain $z$,
so that the hypothesis of the next theorem holds automatically.

\begin{theorem}\label{thm:split-product}
Suppose that every flat of $N$ whose span omits $\bar z$ splits. Let
$U=V_X\cap V_{E(M)-X}\ne0$ and let $u$ be a general vector of $U$. For
$j,\ell\ge0$ with $2j<r(X)$ and $2\ell<r(N)$ we have
\begin{equation}\label{eq:split-product-bound}
   \varepsilon_{j+\ell}(M,z)
        \ge\widetilde\sigma_j(X,u)\,\varepsilon_\ell(N,\bar z).
\end{equation}
\end{theorem}

To prove Theorem~\ref{thm:split-product}, we will construct a bilinear map
$B_j(X)^*\times B_\ell(N)^*\to B_{j+\ell}(M)^*$. Over split flats $G$ of
$N$, we define this map by a signed tensor product, while over flats of
$N$ that do not split we add terms needed to satisfy the boundary
relations on $\LL(N)$. Under the hypothesis of Theorem~\ref{thm:split-product}, the
span of any flat of $N$ that does not split contains $\bar z$, and we
will see that the corresponding terms evaluate to zero on values of
normal maps at $z$.

We first define the extension of an element from a flat of $M$. Given a
flat $Z\le M$ together with $\theta\in E_f(Z)$ and $\phi\in O_{M/Z}^*$,
we define an element $\operatorname{Ext}_Z^M(\theta,\phi)\in E_f(M)$ by
setting
\begin{equation}\label{eq:extension-by-residues}
 \bigl(\operatorname{Ext}_Z^M(\theta,\phi)\bigr)_F
     =(\theta_F\otimes\phi)\Delta_{Z/F}^{M/F}\qquad(F\le Z)
\end{equation}
coordinatewise on $A_{f,F}$, while taking all components at flats
$F\not\le Z$ to be zero.

\begin{lemma}\label{lem:extension-over-covers}
Let $L\lessdot M$. The $L$-component of
$v\operatorname{Ext}_Z^M(\theta,\phi)$ is zero unless $Y=Z\cap L\lessdot
Z$, in which case it is
\begin{equation}\label{eq:extension-component}
             \operatorname{Ext}_Y^L\bigl((v\theta)_Y,\phi|_{L/Y}\bigr).
\end{equation}
Here we restrict $\phi$ along $O_{L/Y}\hookrightarrow O_{M/Z}$.
\end{lemma}

\begin{proof}
Consider a component from a lower flat $F\le Z$ to a flat $F'\le L$. By
\eqref{covers}, this component is zero unless $F'\le J=F\cap L\lessdot
F$. To evaluate it on a basis monomial of $L/F'$, note that in
\eqref{extendv} the first $r(J)-r(F')$ elements taken by the residue
must belong to $J$, and in \eqref{eq:extension-by-residues} the next $r(Z)-r(F)$ elements
must project to a basis of $Z/F$, which means that they lie in $Z$ as
well. Taken together, these elements all belong to $Y=Z\cap L$ and have
rank $r(Z)-1-r(F')$ over $F'$. Since $F\not\le L$, we have $Y<Z$, and
hence $Y\lessdot Z$ and these elements form a basis of $Y/F'$. If we
first move all elements of $Y$ to the front of the monomial and then
separate out those in $J$, we obtain the same ordering and the same
permutation sign. Thus we evaluate $(v\theta)_Y$ on the elements in $Y$
and $\phi|_{L/Y}$ on the remaining elements, which agrees with
\eqref{eq:extension-component}.
\end{proof}

Next we choose the complements to be compatible with direct sums. For a
split flat $G$, we write $F_1\oplus F_2$ for the union of flats $F_1\le
X$ and $F_2\le G$. Indicating the ambient matroid by a superscript, we
choose the complements in Theorem~\ref{thm:adjoint-maps} so that
\begin{equation}\label{eq:split-complements}
 A_{f,F_1\oplus F_2}^M
       =\bigoplus_{f_1+f_2=f} A_{f_1,F_1}^{X}\otimes A_{f_2,F_2}^{N}.
\end{equation}
We order exterior generators by placing elements of $X$ before elements
of $G$. On the summands of $E_{f_1}(X)$ and $E_{f_2}(G)$ indexed by
$F_1$ and $F_2$, let $\delta_i=r(F_i)-f_i$ and $b_1=r(X)-r(F_1)$, and
define $x\boxtimes y\in E_f(Z_G)$ via \eqref{eq:split-complements} and the tensor
product decomposition of Orlik--Solomon spaces, multiplied by the sign
\begin{equation}\label{eq:product-sign}
                             (-1)^{b_1\delta_2}.
\end{equation}
More generally, on any flat $Y_1\oplus Y_2\le Z_G$, we define
$x\boxtimes y$ using the same sign \eqref{eq:product-sign} with
$b_1=r(Y_1)-r(F_1)$.

\begin{lemma}\label{lem:product-rule}
The choices \eqref{eq:split-complements} can be made so that
\begin{equation}\label{eq:product-rule}
        v(x\boxtimes y)=(vx)\boxtimes y+(-1)^{f_1}x\boxtimes(vy).
\end{equation}
\end{lemma}

\begin{proof}
When both Orlik--Solomon factors in \eqref{eq:flat-decomposition} have degree zero, we
use the right-hand side of \eqref{eq:product-rule} to define $u_{F_1\oplus F_2}$
in \eqref{eq:diagonal-map}. In that sum, a component of residue length
$k=\delta_1-\delta'_1$ in the first factor carries the sign
$(-1)^{k\delta_2}$ from \eqref{eq:product-sign}, while a component in the second
factor carries $(-1)^{f_1}$. When we extend $v$ by \eqref{extendv}, a
component of length $k$ in the first factor increases $b_1$ to $b_1+k$
and changes \eqref{eq:product-sign} by $(-1)^{k\delta_2}$. On the other hand, in a
component of length $k=\delta_2-\delta'_2$ in the second factor, we move
$k$ elements past $b_1$ elements of the first factor, which produces a
sign $(-1)^{kb_1}$ matching the change in \eqref{eq:product-sign}. Hence
\eqref{eq:product-rule} holds on all summands, reduces to the usual boundary on
$O_F$, and satisfies $v^2=0$.

We still need to check by induction on $r(Y)$ that for any flat
$Y=Y_1\oplus Y_2$ the spaces in \eqref{eq:split-complements} are valid complements in
the proof of Theorem~\ref{thm:adjoint-maps}. For $i=r(Y)-f$ we see from
\eqref{eq:product-rule} that the sequence \eqref{eq:exact-sequence-v} on $Y$ decomposes as the
direct sum over $i_1+i_2=i$ of the tensor products of the corresponding
sequences on $Y_1$ and $Y_2$. This direct sum is exact away from its
initial term by the K\"unneth formula over $\kk$. If $r(Y)>0$ and $2f\ge
r(Y)$, then the initial term also has zero homology. Otherwise we would
have $2f_k<r(Y_k)$ on each factor of positive rank with
$f_k=r(Y_k)-i_k$, contradicting $2f\ge r(Y)$. Hence $v$ maps $E_f(Y)$
isomorphically onto the kernel of $v$ on the hyperplanes of $Y$, and
\eqref{eq:split-complements} maps isomorphically onto a complement of $v\BE_f(Y)$. When
one of the two factors is $\oo$, we obtain the chosen complements on the
other factor. Since we can determine $(F_1,F_2)$ from $F_1\oplus F_2$ by
intersecting with $X$ and with $E(M)-X$, these choices agree on
overlapping intervals $[\oo,Z_G]$ for split flats $G$.
\end{proof}

We now lift classes from the contraction $N$. Fix an element
$\lambda^X\in B_j(X)^*$. For flats $G\le N$ and degrees $0\le k\le\ell$,
we want to define linear maps $L_G\colon A_{k,G}^{N}\to E_{j+k}(Z_G)$
and extend them to $\mathcal L_B\colon E_k(B)\to E_{j+k}(Z_B)$ for all
flats $B\le N$ by
\begin{equation}\label{eq:lift-extension}
 \mathcal L_B(a\otimes\phi)
    =\operatorname{Ext}_{Z_G}^{Z_B}(L_Ga,\phi),
                  \qquad G\le B,\quad\phi\in O_{B/G}^*,
\end{equation}
where we identify $Z_B/Z_G$ with $B/G$, so that on any cover $H\lessdot
Z_B$ we have
\begin{equation}\label{eq:lift-compatibility}
 (v\mathcal L_Bx)_H=
 \begin{cases}
  \mathcal L_{B'}((vx)_{B'}),&H=Z_{B'},\ B'\lessdot B,\\
  0,&X\not\le H .
 \end{cases}
\end{equation}

\begin{lemma}\label{lem:contraction-lift}
Maps satisfying \eqref{eq:lift-compatibility} exist. They can be chosen linearly in
$\lambda^X$ and on each split flat $G$ we may take
\begin{equation}\label{eq:split-lift}
                  L_Ga=(-1)^{jk}\lambda^X\boxtimes a.
\end{equation}
\end{lemma}

\begin{proof}
We set $L_\oo(1)=\lambda^X$. For $k\ge1$, assume that the maps $L_{G'}$
have been defined in all degrees below $k$. Given $a\in
A_{k,G}^N$, consider the element of $\bigoplus_{H\lessdot
Z_G}E_{j+k-1}(H)$ given by the right-hand side of \eqref{eq:lift-compatibility} for
$B=G$ and $x=a$. When we apply $v$ to this element, its components
outside $[X,Z_G]$ are zero by the induction hypothesis and its
components in $[X,Z_G]$ are the images of $v^2a=0$. Thus it belongs to
$\ker v$. The sequence \eqref{eq:exact-sequence-v} at $Y=Z_G$ and $i=r(Z_G)-j-k$ is
exact at the hyperplanes of $Z_G$ by Theorem~\ref{thm:adjoint-maps}(ii). Using a
fixed linear section of $v$, we obtain an element $L_Ga\in E_{j+k}(Z_G)$
bilinear in $\lambda^X$ and $a$ whose image $vL_Ga$ equals the given
element. If $G$ splits, then so does every proper flat of $G$. By
induction, \eqref{eq:split-lift} holds on these flats in degree $k-1$.
In \eqref{eq:lift-extension} the second factor is extended by $\phi$ with
the same sign \eqref{eq:product-sign}. Since $v\lambda^X=0$ and the second term in
\eqref{eq:product-rule} has the sign $(-1)^{jk+j}=(-1)^{j(k-1)}$, the element in
\eqref{eq:split-lift} satisfies \eqref{eq:lift-compatibility} for $B=G$.

It remains to check \eqref{eq:lift-compatibility} on an element $a\otimes\phi\in E_k(B)$
by applying Lemma~\ref{lem:extension-over-covers} to \eqref{eq:lift-extension}. If $X\not\le H$, then
$X\not\le Z_G\cap H$ as well, and hence $vL_Ga$ has zero component
there. Suppose instead that $H=Z_{B'}$ for a cover $B'\lessdot B$. Then
$Z_G\cap H=Z_{G\cap B'}$, which means that a nonzero term can arise only
if $G\cap B'\lessdot G$. When $G\cap B'\lessdot G$, the extension to $H$
of the boundary at $Z_{G\cap B'}$ agrees with the image under $\mathcal
L_{B'}$ of the $B'$-component of $v(a\otimes\phi)$, since in both
expressions we compose the same flag residues and restrict $\phi$ along
$B'/(G\cap B')\hookrightarrow B/G$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:split-product}]
At $B=N$, we obtain from \eqref{eq:lift-compatibility} a bilinear map $B_j(X)^*\times
B_\ell(N)^*\to B_{j+\ell}(M)^*$ given by
\begin{equation}\label{eq:bilinear-product}
   (\lambda^X,\mu)\longmapsto
         \lambda=\mathcal L_N\mu\in B_{j+\ell}(M)^* .
\end{equation}
Since $2j<r(X)$ and $2\ell<r(N)$, only proper flats $F<X$ and $G_0<N$
appear in $E_j(X)$ and $E_\ell(N)$. Choose such flats $F$ and $G_0$,
linear functionals $\alpha\in(A_{j,F}^X)^*$ and
$\eta\in(A_{\ell,G_0}^N)^*$, a class $a\in C_F(X,u)$, and a vector
$b=\gamma_0(\bar z\bmod V_{G_0}^N)$ with $\gamma_0\in\Nm(N/G_0)$. Our
aim is to express the product of the two pairings
\begin{equation}\label{eq:factor-pairings}
    (\alpha\otimes a)\lambda_F^X,\qquad
    (\eta\otimes b)\mu_{G_0}
\end{equation}
up to a fixed sign as a single evaluation of $\lambda$.

If $a=0$ or $b=0$, then the product of the two pairings in
\eqref{eq:factor-pairings} is zero. Assume from now on that $a\ne0$ and $b\ne0$,
which implies that $\bar z\notin V_{G_0}^N$ and hence that $G_0$ splits.
Set
\[
        R=F\oplus G_0,\qquad M'=M/R,\qquad Y=Z_{G_0}\setminus R ,
\]
so that $M'|Y=X/F$ and $M'/Y=N/G_0$. Inside $M$, the subspace $V_{G_0}$
lies in $V_{E(M)-X}$ and meets $V_X$ in zero, so in $M'$ the spans of
$Y$ and $E(M')-Y$ intersect in the image of $U$ modulo $V_F$. Since
$a\in C_F(X,u)$ for a general vector $u\in U$, we can apply
Lemma~\ref{lem:residue-image} to the flat $Y$ of $M'$ to find a normal map
$\gamma\in\Nm(M')$ with $\Delta_Y^{M'}\gamma=a\otimes\gamma_0$. If we
set $z'=z\bmod V_R$ and $c=\gamma(z')\in W_R(M,z)$, we have
$\Delta_Y^{M'}c=a\otimes b$.

We evaluate $\lambda=\mathcal L_N\mu$ on $(\alpha\otimes\eta)\otimes c$
at the lower flat $R$ using the $(j,\ell)$-summand in \eqref{eq:split-complements}. By
\eqref{eq:split-lift}, a split flat $G$ has nonzero terms only at lower flats of
the form $F'\oplus G$, and hence $G_0$ is the only split flat that can
appear at $R$. On the other hand, if a flat $G<N$ in $E_\ell(N)$ does
not split and satisfies $R\le Z_G$, then $\bar z\in V_G^N$ and $z'$ lies
in the span of the proper flat $Z_G/R$ of $M'$. From \eqref{eq:normal-residue} we
know that $\Delta_{Z_G/R}^{M'}\gamma$ is zero on the span of $Z_G/R$,
and hence $\Delta_{Z_G/R}^{M'}c=0$ and the term for $G$ in \eqref{eq:lift-extension}
is zero. Only $G_0$ can contribute at $R$, and we obtain the product of
the two numbers in \eqref{eq:factor-pairings} up to the sign
$(-1)^{j\ell+(r(X)-r(F))(r(G_0)-\ell)}$.

We now choose linear complements in $B_j(X)^*$ and $B_\ell(N)^*$ to the
common kernels of the respective families in \eqref{eq:factor-pairings}. As
$(F,\alpha,a)$ and $(G_0,\eta,b)$ vary, the linear functionals in
\eqref{eq:factor-pairings} span the duals of these two complements, and their
products span the dual of the tensor product. Up to sign, all of these
products occur as evaluations of $\mathcal L_N\mu$ on
$A_{j+\ell,R}^*\otimes W_R(M,z)$, which means that we embed the tensor
product of the two complements into a space of dimension
$\varepsilon_{j+\ell}(M,z)$ via \eqref{eq:bilinear-product}. Thus we have
\eqref{eq:split-product-bound} when the complements are chosen as in \eqref{eq:split-complements}.
\end{proof}

\begin{lemma}\label{lem:complement-independence}
The ranks $\varepsilon_d(M,z)$ and $\widetilde\sigma_d(M,z)$ are
independent of the choices of complements in Theorem~\ref{thm:adjoint-maps}.
\end{lemma}

\begin{proof}
Given a second set of complements denoted by primes, we construct linear
maps $A_{f,F}\to E'_f(F)$ by induction on $f$ starting from the identity
at $f=0$. We extend them by residues as in \eqref{eq:lift-extension} to linear maps
$\Psi_B\colon E_f(B)\to E'_f(B)$. For $f>0$ we first compose $v$ on
$A_{f,B}$ with the maps already defined on the lower covers of $B$. The
resulting map takes values in $\ker v'$, and hence by \eqref{eq:exact-sequence-v} we
can lift it linearly to $E'_f(B)$. By the argument of Lemma~\ref{lem:contraction-lift}
with $X=\oo$ we have $v'\Psi_B=\Psi_{B'}v$ along all lower covers
$B'\lessdot B$.

Notice that $\Psi_B$ carries the summand at a flat $F$ into the sum of
the summands at flats $F'\le F$, so $\Psi_B$ is block triangular with
respect to the lower flat. We check by induction on $r(B)$ that $\Psi_B$
is an isomorphism. All diagonal blocks at proper flats of $B$ are
invertible by the induction hypothesis, and hence $\Psi_B$ maps
$\BE_f(B)$ isomorphically onto $\BE'_f(B)$. If $r(B)>0$ and
$A_{f,B}\ne0$, then $2f>r(B)$, and we see from \eqref{eq:exact-sequence-v} that $v$
and $v'$ map $E_f(B)$ and $E'_f(B)$ isomorphically onto the hyperplane
kernels, which $\Psi$ already identifies across proper flats. Thus
$\Psi_B$ is an isomorphism, and its diagonal block $A_{f,B}\to A'_{f,B}$
is invertible as well.

We verify next that the maps $\Psi$ commute with $\dhat$. In coordinates
on the multiplicity spaces, any block from $F$ to a flat $F'\le F$ takes
$\phi\in O_{B/F}^*$ to $\mu_F(\phi_0,\phi)$ for a functional $\phi_0\in
O_{F/F'}^*$. Since $\phi_0$ lies in the top degree of $O_{F/F'}^*$, we
have $\partial^*\phi_0=0$, and from \eqref{merge} we find that
\[
 (-1)^{r(F')-f}\partial^*\mu_F(\phi_0,\phi)
     =(-1)^{r(F)-f}\mu_F(\phi_0,\partial^*\phi).
\]
On any nonempty flat, the images of $\dhat$ span the lower degree in any
complementary pair. By induction on the rank using \eqref{eq:perfect-pairing}, we
see that $\Psi$ preserves the symmetric pairings and induces
isomorphisms on the complexes \eqref{eq:shifted-ih-cohomology} and on their truncated duals
\eqref{eq:truncated-complex}.

On the transpose $\Psi_M^*$, any block of $\Psi_M$ from a lower flat $F$
to $R\le F$ becomes a block of $\Psi_M^*$ from $R$ to $F$. We compute
this block by applying the residue $\Delta_{F/R}^{M/R}$ and pairing its
first tensor factor with the corresponding functional. From
\eqref{eq:normal-residue} we know that $\Delta_{F/R}^{M/R}$ sends $W_R(M,z)$ into
$O_{F/R}\otimes W_F(M,z)$, and when we compare the hyperplanes
containing $F$ whose spans contain $z$ we see that it sends $C_R(M,z)$
into $O_{F/R}\otimes C_F(M,z)$ as well. Hence $\Psi_M$ maps the kernel
of simultaneous restriction for the first set of complements into that
for the second. Since $\Psi_M$ is invertible, the rank computed with the
first set of complements is at least the rank computed with the second,
and we obtain equality by interchanging the two sets of complements.
\end{proof}

By Lemma~\ref{lem:complement-independence} we may impose \eqref{eq:split-complements} at any flat $X$ in
our induction by choosing complements first on $X$ and $N$, next on the
intervals $[\oo,Z_G]$ for split flats $G$ of $N$, and last on the
remaining intervals in nondecreasing order of rank.

\section{Projections and higher homotopies}\label{sec:higher-homotopies}

Let $M$ be a matroid represented over $\kk$, and write $E(M)=H\sqcup O$,
where $H$ is a set of internal elements and $O$ is a linearly ordered
set of external elements. For integers $a>0$ and $d_0\ge0$, we place the
complex $K(\IH(M/X);a,d_0)$ on $H$ in row $i$ for each $i$-element
independent subset $X\subseteq O$. Whenever all subsets of $H$ have the
same rank in $M/X$ as in $M$, the differential of \eqref{eq:contraction-complex} makes
these rows directly into a double complex.

In general, a subset of $H$ that is independent in $M$ can become
dependent in $M/X$, and we first have to compare the complexes on $H$
before and after a linear projection. When we contract two elements of
$O$ in the two orders, the two composite maps between rows need not be
equal, though they are chain homotopic. We construct a system of higher
homotopies across larger independent subsets of $O$ and prove the
vanishing theorem that we will need in Section~\ref{nondeg}.

\subsection{Comparisons for a projection}

When we apply a linear projection to a column configuration, we obtain a
quotient matroid on the same labels, and we use this quotient to split
both the Orlik--Solomon boundary and the operator $v$ according to
whether the projected rank drops. From these two splittings we build a
chain complex of comparison maps between the spaces $E_f$ before and
after the projection.

We start with a lemma on matroid quotients that we will also use in
Section~\ref{jointsec}. A matroid $R$ on $E$, possibly with loops, is a
quotient of a loopless matroid $B$ on $E$ if $\LL(R)\subseteq\LL(B)$, or
equivalently if $r_B(I)-r_R(I)$ is nondecreasing under inclusion of
subsets $I\subseteq E$. In particular, $r_B(I)-r_R(I)$ is unchanged when
we replace $I$ by $\cl_B I$.

Given a flat $F\in\LL(B)$, set $z(F)=r_R(F)$ and
$\ell(F)=r_B(F)-r_R(F)$. Along any cover in $\LL(B)$, one of $z$ and
$\ell$ increases by $1$ while the other remains unchanged, which lets us
split the boundary on $\OS(B)$ as $\partial=\partial_0+\partial_1$,
where $\partial_i$ lowers $z$ by $i$ and $\partial_1^2=0$. The summands
with $\ell=0$ span a subcomplex $C_\bullet(B,R)$ of $(\OS(B),\partial)$
whose group in degree $i$ is
\[
     C_i(B,R)=\bigoplus_{\substack{F\in\LL(B)\\r_B(F)=r_R(F)=i}}O_F.
\]
If $I$ is an independent subset of $R$, then $I$ is also independent in
$B$ and satisfies $\ell(\cl_B I)=0$, and hence the map sending $I$ to
$e_I$ is a morphism of complexes from the augmented complex of
independent sets of $R$ into $C_\bullet(B,R)$.

\begin{lemma}\label{os-projection}
Let $R$ be a quotient of a loopless matroid $B$ and let $b=r(R)$. For
all integers $\ell\ge0$ the homology of $\partial_1$ is concentrated in
$z=b$. At $\ell=0$ we have a surjection
\[
 Z_{\rm ind}(R)\longrightarrow H_b(C_\bullet(B,R)),\qquad
                \sum_I\eta_I I\longmapsto\sum_I\eta_I e_I,
\]
and the dimension of the target is
\begin{equation}\label{quotdim}
 h(B,R)=(-1)^b\!\!\sum_{\substack{F\in\LL(B)\\ r_B(F)=r_R(F)}}\!\!
       \mu_B(\oo,F)
       =(-1)^b\!\!\sum_{\substack{I\subseteq E\\r_B(I)=r_R(I)}}\!\!
         (-1)^{|I|}.
\end{equation}
\end{lemma}

\begin{proof}
We proceed by induction on $|E|$. Elements in the same parallel class of
$B$ are either all loops of $R$ or all parallel to one another in $R$.
We may retain one representative from each parallel class of $B$ without
changing either grading on $\OS(B)$, and since cycles on the chosen
representatives remain cycles on $E$, we may assume that $B$ is simple.

When $b=0$, all flats have $z=0$ and the empty set maps onto $C_0(B,R)$.
Suppose now that $b>0$ and pick an element $p$ that is not a loop of
$R$. If $p$ is a coloop of $R$, then $p$ is also a coloop of $B$. When
we multiply on the left by $e_p$, both ranks increase by $1$ and $\ell$
is preserved on summands indexed by flats not containing $p$, whereas
summands indexed by flats containing $p$ map to zero. Comparing the
$\ell$-preserving terms in $\partial(e_p\wedge u)+e_p\wedge\partial
u=u$, we obtain $\partial_1(e_p\wedge u)+e_p\wedge\partial_1 u=u$, which
shows that $u\mapsto e_p\wedge u$ is a contracting homotopy for
$\partial_1$.

Suppose next that $p$ is not a coloop of $R$, and consider the deletions
and contractions at $p$ in $B$ and in $R$, retaining any loops that
appear in $R/p$. Note that $B/p$ is loopless since $B$ is simple. Order
the ground set so that $p$ comes last and consider the bases from
Section~\ref{os}. The inclusion in \eqref{osdel} preserves both $z$ and
$\ell$ since $r_R(I)=r_R(\cl_B I)$, whereas any nonzero image under
$\Delta_p$ lowers $z$ by $1$ and preserves $\ell$. Hence, for any fixed
integer $\ell\ge0$, the exact sequence \eqref{osdel} restricts to a
short exact sequence of $\partial_1$-complexes in which the shifted
quotient has the negated differential. Since $r(R\del p)=b$ and
$r(R/p)=b-1$, we know by the induction hypothesis that both outer
complexes have $\partial_1$-homology concentrated in degree $z=b$, and
from the long exact homology sequence we see that the same holds for
$B$.

For $\ell=0$, consider also the short exact sequence of top cycles for
the independent sets of $R\del p$, $R$, and $R/p$ from
Section~\ref{interpolate}. The morphism of complexes $I\mapsto e_I$
commutes with the inclusion for deletion and with signed removal of $p$.
Hence we have a morphism from the sequence of top cycles to the short
exact sequence in top homology for $C_\bullet$. Given a class in
$H_b(C_\bullet(B,R))$, we lift its image under contraction first to
$Z_{\rm ind}(R/p)$ by induction and then to $Z_{\rm ind}(R)$ by
exactness. The difference between the original class and the image of
the lift comes from deletion. By induction we can correct the lift by a
cycle in $Z_{\rm ind}(R\del p)$ and thus obtain a preimage of the given
class.

Since $C_\bullet(B,R)$ has homology only in degree $b$, the dimension of
its top homology group is $(-1)^b$ times its Euler characteristic. From
$\dim O_F=(-1)^{r_B(F)}\mu_B(\oo,F)$ we obtain the first sum in
\eqref{quotdim}. When we group the subsets $I\subseteq E$ by their
closures $\cl_B I$ and apply M\"obius inversion on $\LL(B)$, we obtain
the second sum in \eqref{quotdim}.
\end{proof}

Consider next a projection $\pi\colon B\to C$ of labeled column
configurations induced by a linear quotient of $V_B$. When we form the
spaces $E_f$, we discard loops, whereas when we compute $z$ and $\ell$
we keep all labels of $B$. We index flats by their nonloop labels and
choose identical complements whenever the loopless restrictions to those
flats have the same labeled ground set and rank function.

For a flat $Y\in\LL(B)$, let $\pi Y$ denote the closure in $C$ of the
image of $Y$, and set
\[
 z(Y)=r(\pi Y),\qquad \ell(Y)=r(Y)-z(Y).
\]
The projected rank $z$ drops by $0$ or $1$ along any cover in $\LL(B)$.
Thus we can decompose $v$ as $v=v_0+v_1$, where $v_0$ lowers $\ell$ by
$1$ and preserves $z$, while $v_1$ lowers $z$ by $1$ and preserves
$\ell$. Comparing bidegrees in $v^2=0$, we obtain
$v_0^2=v_1^2=v_0v_1+v_1v_0=0$. Let $d_1$ be the part of $\dhat$ that
raises $z$ by $1$, so that $d_1^2=0$ and
\[
 v_0d_1=d_1v_0,\qquad
 (v_1d_1)_{T,S}=
 \begin{cases}
 (d_1v_1)_{T,S}&\text{if }\pi S\ne\pi T,\\
 0&\text{if }\pi S=\pi T .
 \end{cases}
\]
To verify these relations, we first compare the parts of \eqref{eq:cover-relations}
that raise $z$, obtaining $v_0d_1=d_1v_0$. When $\pi S\ne\pi T$, no
two-step path between $S$ and $T$ can preserve $z$ at both steps, and
from \eqref{eq:cover-relations} we find $(v_1d_1)_{T,S}=(d_1v_1)_{T,S}$. Suppose next
that $S\ne T$ and $\pi S=\pi T$. If $Y$ is a common upper cover of $S$
and $T$, then $Y=S\vee T$, so $\pi Y=\pi S$ and $Y$ cannot be reached by
$d_1$. Finally, when $S=T$, we have $v_{Y,S}\dhat_{S,Y}=0$ for all upper
covers $Y\gtrdot S$ by \eqref{eq:cover-relations}.

Given an integer $p\ge0$, let
\[
 U_{z,\ell}=\bigoplus_{\substack{Y\le B\\z(Y)=z,\ \ell(Y)=\ell}}
                 E_{r(Y)-p}(Y),\qquad b=r(C),
\]
taking spaces whose indices lie out of range to be zero.

\begin{lemma}\label{lem:projection-homology}
The homology of $v_1$ on $U_{\bullet,\ell}$ is concentrated in $z=b$. On
$\ker(v_1|_{U_{b,\bullet}})$ the homology of $v_0$ is concentrated in
rank $r(B)$, where it is $A_{p,B}^*$. Suppose that $b>0$ and $\ell\ge0$,
with $2p\le r(B)$. If $u_1\in U_{b-1,\ell}$ and $u_0\in U_{b,\ell-1}$
satisfy $v(u_0+u_1)=0$, then there is a vector $x\in U_{b,\ell}$ with
\begin{equation}\label{eq:simultaneous-lift}
 v_1x=u_1,\qquad v_0x=u_0.
\end{equation}
\end{lemma}

\begin{proof}
Under the pairings \eqref{eq:adjointness}, we can identify $E_{r(Y)-p}(Y)$ with
$\bigoplus_{F\le Y}A_{p,F}^*\otimes O_{Y/F}$, on whose $F$-summand $v$
acts as $(-1)^{r(F)-p}\partial$. If we apply Lemma~\ref{os-projection}
to the induced projection of $B/F$ modulo $V_{\pi F}$, keeping all
labels, with the shifted gradings $z-r(\pi F)$ and $\ell-r(F)+r(\pi F)$,
we find that $v_1$ has zero homology on $U_{\bullet,\ell}$ for all $z\ne
b$. When we compute the homology of $(U,v_0+v_1)$ by taking
$v_1$-homology first, only the column $\ker(v_1|_{U_{b,\bullet}})$ can
be nonzero on the first page. Thus its $v_0$-homology coincides with the
total homology of $(U,v)$, which by \eqref{eq:exact-sequence-v} at $Y=B$ and $i=p$ is
$A_{p,B}^*$ in rank $r(B)$ and zero in all other ranks.

Assume now that the hypotheses for \eqref{eq:simultaneous-lift} are satisfied. When we
separate bidegrees in $v(u_0+u_1)=0$, we obtain $v_1u_1=0$, $v_0u_0=0$,
and $v_1u_0+v_0u_1=0$. Since $v_1$ is exact at $z=b-1$, we can pick
$x'\in U_{b,\ell}$ with $v_1x'=u_1$, and then $u_0-v_0x'$ belongs to
$\ker v_1\cap\ker v_0$. From $0<b\le r(B)$ and $2p\le r(B)$ we have
$A_{p,B}=0$, which means that $v_0$ is exact on
$\ker(v_1|_{U_{b,\bullet}})$. We can thus find
$y\in\ker(v_1|_{U_{b,\ell}})$ satisfying $u_0-v_0x'=v_0y$, and $x=x'+y$
satisfies \eqref{eq:simultaneous-lift}.
\end{proof}

Next, we define comparison maps between the spaces $E_f$ for $B$ and for
$C$. Given a flat $Z\le C$, write $B_Z=\pi^{-1}Z$, including all points
of $B$ that project to loops of $C$. A comparison of degree $\ell\ge0$
for $\pi$ is a family of linear maps
\[
 \Psi_Z\colon E_f(Z)\longrightarrow
     \bigoplus_{\substack{Y\le B_Z,\ \pi Y=Z\\r(Y)=r(Z)+\ell}}
                    E_{f+\ell}(Y),\qquad 0\le f\le r(Z),
\]
such that
\begin{equation}\label{eq:comparison-relations}
 d_1\Psi=\Psi\dhat,\qquad v_1\Psi=(-1)^\ell\Psi v
\end{equation}
along all covers $Z'\lessdot Z$ in $\LL(C)$, with $\Psi_\oo=0$ whenever
$\ell>0$. In \eqref{eq:comparison-relations} we read the first identity from $Z'$ to $Z$
and the second from $Z$ to $Z'$, setting omitted components to zero.
Write $\mathcal P_\ell(\pi)$ for the vector space of comparisons of
degree $\ell$. From $v_0d_1=d_1v_0$ and $v_0v_1=-v_1v_0$, we obtain a
differential of degree $-1$ on $\mathcal P_\bullet(\pi)$ by setting
$\partial\Psi=v_0\Psi$. In degree zero we augment $\mathcal
P_\bullet(\pi)$ by reading the scalar component at $Y=Z=\oo$, which is
zero on $\partial\mathcal P_1(\pi)$ even when $r(B_\oo)>0$ since
$\Psi_\oo=0$ in degree one. We call a comparison of degree zero
\emph{normalized} if its augmentation is $1$.

\begin{theorem}\label{thm:comparison-exactness}
The augmented complex $\mathcal P_\bullet(\pi)$ is exact.
\end{theorem}

\begin{proof}
Whether we take $\ell=0$ and $\Theta=0$ to obtain a normalized
comparison, or take $\ell\ge1$ and a cycle $\Theta\in\mathcal
P_{\ell-1}(\pi)$ with $\Theta_\oo=0$, our task is to find an element
$\Psi\in\mathcal P_\ell(\pi)$ satisfying
\begin{equation}\label{eq:comparison-lift}
 v_0\Psi=\Theta .
\end{equation}
We construct $\Psi_Z$ by induction on $b=r(Z)$, setting
$\Psi_\oo=\mathrm{id}$ for $\ell=0$ and $\Psi_\oo=0$ for $\ell\ge1$.

Assume now that $Z\le C$ has rank $b>0$ and that $\Psi_{Z'}$ has been
defined for all proper flats $Z'<Z$. For any lower cover $Z'\lessdot Z$,
we see from the first equation in \eqref{eq:comparison-relations} that
$\Psi_Z(\dhat_{Z',Z}x)=(d_1\Psi_{Z'}x)_Z$ for all $x\in E_f(Z')$. On the
summands attached to a flat $F<Z$, the maps $\dhat$ into $E_f(Z)$ agree
up to sign with the last differential in the dual augmented
Orlik--Solomon complex of $Z/F$ tensored with $A_{f,F}$. Their images
span the $F$-summand of $E_f(Z)$, and all linear relations among them
come from the preceding differential, which is zero if $r(Z/F)=1$. Since
$d_1^2=0$, all of these relations map to zero under $d_1\Psi$, and hence
there is a unique linear map $\Psi_Z$ on $\BE_f(Z)$ satisfying
$\Psi_Z\dhat=d_1\Psi$. On $\BE_f(Z)$, we obtain \eqref{eq:comparison-lift} from
$v_0d_1=d_1v_0$ together with the first equation in \eqref{eq:comparison-relations} for
$\Theta$. It remains to check the second equation in \eqref{eq:comparison-relations} on
$\dhat(E_f(Z'))$ along a cover $Z''\lessdot Z$. If $Z'=Z''$, both sides
are zero by our formulas for $v_1d_1$ and $v\dhat$. On the other hand,
when $Z'\ne Z''$, we have $Z'\vee Z''=Z$, so any two-step path going up
from $Z'$ and down to $Z''$ must go through $Z$. By the induction
hypothesis on common lower covers of $Z'$ and $Z''$, we have
\[
 v_1d_1\Psi=d_1v_1\Psi=(-1)^\ell d_1\Psi v
        =(-1)^\ell\Psi\dhat v=(-1)^\ell\Psi v\dhat .
\]

Next we extend $\Psi_Z$ to the top summand $A_{f,Z}$. We may assume that
$p=b-f$ satisfies $2p<b$, since otherwise $A_{f,Z}=0$. For $a_0\in
A_{f,Z}$, set
\[
 u_1=(-1)^\ell\Psi v a_0,\qquad u_0=\Theta a_0 .
\]
By the induction hypothesis we have $v_1u_1=0$, and $v_0u_0=0$ since
$\Theta$ is a cycle. For $\ell>0$ we have $v_0u_1=(-1)^\ell\Theta va_0$
and $v_1u_0=(-1)^{\ell-1}\Theta va_0$, whose sum is zero. When $\ell=0$
we have $u_0=0$ and $u_1\in U_{b-1,0}$, so $v_0u_1=v_1u_0=0$ in that
case as well. Thus $v(u_0+u_1)=0$ in both cases. Since $2p<b\le r(B_Z)$,
we can apply Lemma~\ref{lem:projection-homology} to the projection $B_Z\to Z$ and choose
a vector $x$ satisfying \eqref{eq:simultaneous-lift} linearly in $a_0$. Setting
$\Psi_Za_0=x$, we complete the induction.
\end{proof}

Given two composable projections $\pi$ and $\kappa$, we compose
$\Psi\in\mathcal P_\ell(\pi)$ and $\Phi\in\mathcal P_m(\kappa)$ in
reverse order by summing over intermediate flats, so that
\[
 \Psi\Phi\in\mathcal P_{\ell+m}(\kappa\pi),\qquad
 \partial(\Psi\Phi)=(\partial\Psi)\Phi+(-1)^\ell\Psi(\partial\Phi).
\]
To verify this Leibniz rule, note that if $\kappa\pi$ preserves the rank
along a cover, then $\pi$ either preserves the rank along that cover or
lowers it by $1$, and in the second case $v_1\Psi=(-1)^\ell\Psi v$
contributes the sign $(-1)^\ell$. When $\kappa\pi$ lowers the projected
rank along a cover by $1$, the projection $\pi$ must also lower it by
$1$. From the relations \eqref{eq:comparison-relations} for $\Phi$ and $\Psi$ in turn we
see that $\Psi\Phi$ satisfies \eqref{eq:comparison-relations}.

\subsection{The total differential}\label{sec:total-differential}

To any independent subset $X\subseteq O$ we attach a copy of
$K(\IH(M/X);a,d_0)$ on the internal ground set $H$, with horizontal
differential
\[
 D_K=d_{\downarrow}+(-1)^p d_{\uparrow},\qquad
 d_{\downarrow}=\dhat^*\otimes\iota,\qquad
 d_{\uparrow}=v^*\otimes\rho.
\]
For independent subsets $X\subseteq X'=X\sqcup T$ of $O$, let $\pi$ be
the projection from $(M/X)|H$ to $(M/X')|H$, where we take ranks in
$M/X$ on the source and in $M/X'$ on the target, and write $X\vee
Y=\cl_M(X\cup Y)$.

Let $Y$ be a flat of $(M/X)|H$ and let $Z=\pi Y$. We will call the fiber
inclusion $\iota$ the \emph{pushforward}. Since $r_{M/X}(Y)=p+f$, any
element $y_Yu$ of degree $a+f$ in \eqref{eq:truncated-complex} is the pushforward of an
element of degree $a-p$ in the fiber at $X\vee Y$. In $M$ we have
$X'\vee Z=X'\vee Y$, and hence we have the fiber restriction map
\begin{equation}\label{eq:fiber-restriction}
 \rho_{X'\vee Z}^{X\vee Y}\colon
 \IH(M/(X\vee Y))\longrightarrow\IH(M/(X'\vee Z))
\end{equation}
even when $r_{M/X'}(Z)<r_{M/X}(Y)$. If we write $\rho_T=\rho_{\cl_M
X'}^{\cl_M X}$ for contraction by $T$ in $M/X$, then on pushforwards
\eqref{eq:fiber-restriction} takes $y_Yu$ to $y_Z\rho_Tu$. This map does not depend on
the choice of $u$ and commutes with $y_x$ for all $x\in H$.

For a comparison $\Psi\in\mathcal P_\ell(\pi)$, write $\Psi_{Z,Y}$ for
the $Y$-component of $\Psi_Z$, and define a linear map $T_\ell(\Psi)$
from row $X$ to row $X'$ by setting its block from $Y$ to $Z$ equal to
\[
 T_\ell(\Psi)_{Y,Z}
   =(-1)^{p\ell}\Psi_{Z,Y}^*\otimes\rho_{X'\vee Z}^{X\vee Y},
 \qquad r(Y)-r(Z)=\ell.
\]
The map $T_\ell(\Psi)$ sends bidegree $(p,f+\ell)$ to bidegree $(p,f)$,
and hence increases the horizontal degree by $\ell$. Each coefficient in
bidegree $(p,f+\ell)$ of the source is annihilated by all products of
$d_0-f-\ell+1$ elements of $H$. Its image under $T_\ell(\Psi)$ is
annihilated by all products of $d_0-f+1$ elements of $H$ and hence lies
in the target space \eqref{eq:truncated-complex}.

\begin{lemma}\label{lem:row-comparisons}
For the differentials on the two rows we have
\begin{equation}\label{eq:comparison-boundary}
 D_KT_\ell(\Psi)-(-1)^\ell T_\ell(\Psi)D_K
       =(-1)^{\ell+1}T_{\ell-1}(\partial\Psi),
\end{equation}
with zero on the right for $\ell=0$. The maps for successive projections
satisfy $T_m(\Phi)T_\ell(\Psi)=T_{\ell+m}(\Psi\Phi)$.
\end{lemma}

\begin{proof}
First consider a block of $d_{\downarrow}$ from $Y$ to a lower cover
$J\lessdot Y$. Pick an element $x\in Y\del J$, so that $y_Yu=y_Jy_xu$,
and let $y'_x$ be the operator for $x$ on $M/X'$. When $\pi J\lessdot\pi
Y$, both terms on the left-hand side of \eqref{eq:comparison-boundary} carry the fiber
factor to $y_{\pi J}y'_x\rho_Tu=y_{\pi Y}\rho_Tu$. The two first factors
cancel by the transpose of the first equation in \eqref{eq:comparison-relations} since
$(-1)^{p\ell}=(-1)^\ell(-1)^{(p-1)\ell}$. If instead $\pi J=\pi Y$,
there is an extra term in which $d_{\downarrow}$ is applied before
$T_\ell(\Psi)$. That term is zero since $x$ either becomes a loop in
$M/X'$ or lies in $\pi J$, so $y_{\pi J}y'_x=0$.

Now consider the blocks involving $d_{\uparrow}$. By the transpose of
the second equation in \eqref{eq:comparison-relations}, all covers $Y\lessdot J$ with $\pi
Y\lessdot\pi J$ cancel on the left-hand side of \eqref{eq:comparison-boundary}. A cover
$Y\lessdot J$ with $\pi J=\pi Y$ appears only when $d_{\uparrow}$ is
applied before $T_\ell(\Psi)$. For such a cover we have $J\subseteq
X'\vee Y$, so the map on fibers is still \eqref{eq:fiber-restriction}, while on the
first factor we have the transpose of $v_0\Psi$ with sign
\[
 -(-1)^\ell(-1)^p(-1)^{p\ell}
       =(-1)^{\ell+1}(-1)^{p(\ell-1)}.
\]
It remains to check the boundary values $g=\ell-1$ and $g=d_0$ of the
second bidegree index $g=f+\ell$ in the source. When $g=\ell-1\ge0$, we
have $T_\ell(\Psi)=0$ on bidegree $(p,g)$, so only
$-(-1)^{\ell+p}T_\ell(\Psi)d_{\uparrow}$ can be nonzero. With the factor
$(-1)^{p\ell}$ from $T_\ell(\Psi)$ we obtain the same sign
$(-1)^{\ell+1+p(\ell-1)}$. At $g=d_0$, all operators $y_x$ with $x\in H$
are zero on the source coefficient and hence are also zero on its image
under $T_\ell(\Psi)$, which means that $d_{\uparrow}$ is zero on that
image. On the right-hand side of \eqref{eq:comparison-boundary}, any block comes from a
cover $Y\lessdot J$ with $\pi J=\pi Y$, for which \eqref{eq:fiber-restriction} factors
through $\rho_{X\vee J}^{X\vee Y}$ and is zero at $g=d_0$ for the same
reason. Thus \eqref{eq:comparison-boundary} holds in all bidegrees, including the case
$d_0=0$ and $\ell=1$. Finally, since $T_\ell(\Psi)$ and $T_m(\Phi)$ both
preserve $p$ and fiber restrictions compose transitively, we have
$T_m(\Phi)T_\ell(\Psi)=T_{\ell+m}(\Psi\Phi)$.
\end{proof}

We now take the direct sum $\operatorname{Tot}$ of these row complexes
over all independent subsets $X\subseteq O$. An element of horizontal
degree $t=p-f$ in row $X$ has external degree $|X|$ and total degree
$t-|X|$. For each pair of independent subsets $X\subsetneq X'$ of $O$
with $|X'\del X|=k$, we choose a comparison $\Psi_k(X,X')$ of degree
$k-1$ and set
\begin{equation}\label{eq:total-differential}
 D_0=D_K,\qquad D_k=(-1)^{kt}T_{k-1}(\Psi_k)\quad(k\ge1),
 \qquad D=\sum_{k\ge0}D_k.
\end{equation}
Each operator $D_k$ has total degree $-1$ and maps the subspace
$\operatorname{Tot}^{<}$ where $p<a$ into itself. If $X'=X\sqcup\{e\}$,
we write $\epsilon(X,X')=(-1)^{|\{x\in X:x<e\}|}$ for the sign of
removing $e$ from the ordered exterior product $e_{X'}$ and take
$\Psi_1(X,X')$ to be $\epsilon(X,X')$ times a normalized comparison,
which gives $D_0D_1+D_1D_0=0$ by \eqref{eq:comparison-boundary}. For $|X'\del X|=2$, the
two paths of length two between $X$ and $X'$ enter $D_1^2$ with opposite
signs, and since the two composite comparisons need not coincide, we
choose $D_2$ so that $D_0D_2+D_2D_0=-D_1^2$.

\begin{lemma}\label{lem:higher-comparisons}
The comparisons $\Psi_k$ for $k\ge2$ can be chosen so that $D^2=0$.
\end{lemma}

\begin{proof}
We construct $\Psi_k$ by induction on $k\ge2$ so that
\begin{equation}\label{eq:homotopy-recursion}
 \partial\Psi_k=
 \sum_{\substack{i+j=k\\i,j>0}}(-1)^{i+ij+1}\Psi_i\Psi_j ,
\end{equation}
where $\Psi_i\Psi_j$ sums $\Psi_i(X,Y)\Psi_j(Y,X')$ over intermediate
subsets $X\subset Y\subset X'$ with $|Y\del X|=i$. Here the order of
composition reverses under duality, since the comparisons act on the
spaces $E_f(F)$ whereas the rows of $\operatorname{Tot}$ use their duals
$E_f(F)^*$. When we apply $\partial$ to the right-hand side of
\eqref{eq:homotopy-recursion} by the Leibniz rule, a triple product $\Psi_i\Psi_j\Psi_l$
appears twice with sign exponents $j+ij+il+jl$ and $j+ij+il+jl+1$ modulo
$2$, and hence the right-hand side of \eqref{eq:homotopy-recursion} lies in
$\ker\partial$. Its augmentation is zero for $k=2$ since the two
intermediate subsets enter with opposite signs, and is zero for $k>2$
since all terms have positive degree. By Theorem~\ref{thm:comparison-exactness} we can
pick $\Psi_k$ satisfying \eqref{eq:homotopy-recursion}.

When $k\ge2$, we find from Lemma~\ref{lem:row-comparisons} that
\[
 \begin{aligned}
 D_0D_k+D_kD_0&=(-1)^{kt+k}T_{k-2}(\partial\Psi_k),\\
 D_jD_i&=(-1)^{kt+j(i-1)}T_{k-2}(\Psi_i\Psi_j)
             \qquad(i+j=k,\ i,j>0).
 \end{aligned}
\]
For $i+j=k$ we have $k+i+ij+1\not\equiv j(i-1)\pmod2$, which means that
the terms in $\sum_{i+j=k}D_jD_i$ cancel in pairs and $D^2=0$.
\end{proof}

When $\pi$ maps $[\oo,Y]$ isomorphically onto $[\oo,\pi Y]$ and
preserves the nonloop labels of every flat in $[\oo,Y]$, we have only
one normalized comparison on $[\oo,\pi Y]$, and no higher homotopies are
needed there.

\begin{lemma}\label{interval-comparison}
Suppose that $Y$ and $Z=\pi Y$ have the same labels after deletion of
loops and the same rank function on those labels. Then every normalized
comparison is the identity on $[\oo,Z]$.
\end{lemma}

\begin{proof}
For a flat $Z'\le Z$, let $Y'\le Y$ be the flat with the same nonloop
labels. If $J\le B_{Z'}$ satisfies $\pi J=Z'$ and $r(J)=r(Z')$, then
$\pi$ is injective on $V_J$, which means that no element of $J$ maps to
a loop and all labels of $J$ belong to $Z'$ and to $Y'$. From
$r(J)=r(Y')$ we have $J=Y'$, and hence $Y'$ is the only target flat over
$Z'$ in degree zero.

We check by induction on $r(Z')$ that any normalized comparison $\Psi$
agrees with the identity at $Z'$. At $Z'=\oo$ this holds by
normalization. By the first relation in \eqref{eq:comparison-relations}, the map
$\Psi_{Z'}$ agrees with the identity on all images of $\dhat$ in
$E_f(Z')$, and those images span $\BE_f(Z')$. When $r(Z')>0$ and
$A_{f,Z'}\ne0$, we have $2f>r(Z')$, and from \eqref{eq:exact-sequence-v} we see that
$\ker(v|_{E_f(Z')})=A_{r(Z')-f,Z'}^*=0$. By the second relation in
\eqref{eq:comparison-relations}, the difference $\Psi_{Z'}-\mathrm{id}$ takes values in
$\ker(v|_{E_f(Z')})$, and thus $\Psi_{Z'}$ agrees with the identity on
$A_{f,Z'}$ as well.
\end{proof}

In particular, if $X'$ is independent modulo $H$, then $V_{X'}\cap
V_H=0$, and for any subset $X\subseteq X'$ the projection preserves all
flats of $H$ and their labels. Here the $(X,X')$-block of $D_1$ for
$X'=X\sqcup\{e\}$ is simply contraction multiplied by
$(-1)^t\epsilon(X,X')$, and $D_k=0$ for all $k\ge2$ since no flat of $H$
drops in rank by $k-1$.

\subsection{Orlik--Solomon cochains on the external labels}\label{sec:external-cochains}

Suppose now that $H$ is a flat of $M$, and set $N=M/H$. The higher maps
$D_k$ with $k\ge2$ are needed only when an independent subset of $O$ in
$M$ is dependent in $N$. If we weight subsets of $O$ by a functional
$\omega\in\OS(N)^*$, then $\omega(e_I)=0$ and $\omega(\partial e_I)=0$
whenever $I$ is dependent in $N$. We show next that if we choose the
comparisons compatibly across subsets, then $D_k$ is zero on cochains
valued in $\OS(N)^*$ for all $k\ge2$.

For a flat $Y\le H$ of rank $p+f$ with $0\le f\le d_0$, consider the
space
\begin{equation}\label{ordinary-subcomplex}
 \bigoplus_{\substack{G\ge Y\\r(G\cap H)\le p+d_0}}
   E_f(Y)^*\otimes S(M/G)^{a-p}\otimes
                 \OS^i(N|(G\cap O))^* .
\end{equation}
We embed \eqref{ordinary-subcomplex} into $\operatorname{Tot}$ by a
linear map defined row by row. In each row indexed by an $i$-element
subset $I\subseteq G\cap O$ that is independent in $N$, we evaluate the
third tensor factor on $e_I$ and tensor that scalar with the contraction
along $I$ of the socle coordinate at $G$. On all other rows we set the
image to zero.

Suppose that $I\subseteq G\cap O$ is independent in $N$, so all subsets
of $H$ have the same rank in $M/I$ as in $M$. Once we fix a basis of
$Y$, at most $r(G\cap H)-p-f$ elements of $H$ independent over $Y$ can
act on the coordinate at $G$ without giving zero, and we attain $r(G\cap
H)-p-f$ when we extend the basis of $Y$ to a basis of $G\cap H$. Thus
the annihilator condition in \eqref{eq:truncated-complex} holds if and only if $r(G\cap
H)\le p+d_0$, which is the bound in \eqref{ordinary-subcomplex}. The
socle coordinates indexed by $G$ are linearly independent for each pair
$(Y,I)$. Since the elements $e_I$ for independent sets $I$ span
$\OS^i(N|(G\cap O))$, this map from \eqref{ordinary-subcomplex} into
$\operatorname{Tot}$ is injective, and we write $\mathscr U$ for the sum
of its images over all $Y$, $p$, $f$, and $i$.

Given an independent subset $X\subseteq O$, let $U_X=V_X\cap V_H$. Since
$H$ spans $V_H/U_X$ in $M/X$, the projection from $(M/X)|H$ to
$(M/X')|H$ depends only on the pair of subspaces $U_X\subseteq U_{X'}$.
We pick a single normalized comparison $\Psi^0_{U_X,U_{X'}}$ for each
pair $U_X\subseteq U_{X'}$ and set
$\Psi_1(X,X')=\epsilon(X,X')\Psi^0_{U_X,U_{X'}}$ whenever $|X'\del
X|=1$. Similarly, for $k\ge2$ and each pair $U_X\subseteq U_{X'}$ we fix
a linear section
\[
 s_{k;U_X,U_{X'}}\colon
 \im(\partial\colon\mathcal P_{k-1}\to\mathcal P_{k-2})
             \longrightarrow\mathcal P_{k-1}
\]
depending only on $U_X\subseteq U_{X'}$. In the inductive choice of
$\Psi_k$ in Lemma~\ref{lem:higher-comparisons}, we define $\Psi_k(X,X')$ by applying
$s_{k;U_X,U_{X'}}$ to the right-hand side of \eqref{eq:homotopy-recursion}. Two pairs of
subsets with the same subspaces $U_X\subseteq U_{X'}$ are lifted by the
same section.

\begin{lemma}\label{lem:ordinary-subcomplex}
Choose the normalized comparisons and lifting sections to depend only on
the pairs $U_X\subseteq U_{X'}$. Then $\mathscr U$ is a subcomplex,
called the \emph{ordinary subcomplex}. Its differential is the sum of
$D_0$ acting horizontally with restriction of the external cochains and
$D_1=(-1)^{p-f}\partial_{\mathrm{out}}^*$, where
$\partial_{\mathrm{out}}^*$ is the signed Orlik--Solomon coboundary on
the external labels. All $D_k$ with $k\ge2$ vanish on $\mathscr U$.
\end{lemma}

\begin{proof}
We first verify that $D_0$ preserves $\mathscr U$. On $\mathscr U$, the
operator $d_{\uparrow}$ restricts the sum to flats $G$ containing the
upper cover of $Y$ and leaves the external cochain unchanged. Along a
lower cover $J\lessdot Y$, the pushforward in $d_{\downarrow}$ carries a
coordinate at $G$ to summands at flats $G'$ satisfying $J\le G'<G$ and
$Y\not\le G'$. Every such flat $G'$ satisfies $G'\cap H<G\cap H$ and
hence $r(G'\cap H)\le p-1+d_0$, while the external cochain is restricted
to $N|(G'\cap O)$. Whenever a subset $I$ contributes, $I$ is independent
modulo $H$, giving $r(Y\vee I)=r(Y)+|I|$ and $r(J\vee I)=r(J)+|I|$, and
by \eqref{commute} we find
\[
 \rho_{J\vee I}^J\iota_Y^J
       =\iota_{Y\vee I}^{J\vee I}\rho_{Y\vee I}^Y.
\]
Hence pushforward commutes with contraction along $I$, and since
contractions compose transitively, $d_{\uparrow}$ commutes with
contraction along $I$ as well.

Let $w\in\IH(M/Y)$ be a class supported at $G$, and let $X'\subseteq O$
be an independent subset. For any subset $I\subseteq X'$ entering
\eqref{ordinary-subcomplex}, we have
\[
 \rho_{Y\vee X'}^{Y\vee I}\rho_{Y\vee I}^Yw
       =\rho_{Y\vee X'}^Yw ,
\]
which is zero unless $X'\subseteq G$. Suppose that $X'\subseteq G$, and
write $|X'|=m+k$ with $|I|=m$. Neither the fiber class $\rho_{Y\vee
X'}^Yw$ nor the sign $(-1)^{k(p-f)+p(k-1)}$ coming from \eqref{eq:total-differential}
and $T_{k-1}(\Psi_k)$ depends on $I$. Moreover, we have $U_I=0$ whenever
$I$ is independent in $N$, which means that the comparisons
$\Psi_k(I,X')$ all have the same domain and codomain and can be added
before we take duals. We claim that for any functional
$\omega\in\OS^m(N|(G\cap O))^*$,
\begin{equation}\label{eq:cochain-cancellation}
 \sum_{\substack{I\subset X',\ |I|=m\\I\text{ independent in }N}}
       \omega(e_I)\Psi_k(I,X')=0\qquad(k\ge2),
\end{equation}
while for $k=1$ we have
\[
 \sum_{\substack{I\subset X',\ |I|=m\\I\text{ independent in }N}}
       \omega(e_I)\Psi_1(I,X')
       =\omega(\partial e_{X'})\,\Psi^0_{0,U_{X'}}.
\]
Suppose $k=1$. Every subset $I\subset X'$ independent in $N$ satisfies
$U_I=0$, whereas subsets dependent in $N$ satisfy $e_I=0$ in
$\OS^m(N|(G\cap O))$. If $X'$ is dependent in $N$, then $\partial
e_{X'}=0$ in $\OS(N)$ and both sides are zero. When $X'$ is independent
in $N$, we have $U_{X'}=0$ and $\Psi^0_{0,0}=\mathrm{id}$ by
Lemma~\ref{interval-comparison}, which gives
$(\partial^*\omega)(e_{X'})\,\mathrm{id}$.

We prove \eqref{eq:cochain-cancellation} by induction on $k\ge2$. Multiply \eqref{eq:homotopy-recursion}
for $(I,X')$ by $\omega(e_I)$ and sum over all $m$-element subsets
$I\subset X'$ that are independent in $N$. Up to a sign depending only
on $(i,j)$, each decomposition $i+j=k$ and intermediate subset $J$ of
size $m+i$ contribute
\[
 \left(\sum_{\substack{I\subset J,\ |I|=m\\I\text{ independent in }N}}
       \omega(e_I)\Psi_i(I,J)\right)\Psi_j(J,X').
\]
The inner sum vanishes by the induction hypothesis whenever $i\ge2$. At
$i=1$, our formula for $k=1$ identifies the inner sum with
$(\partial^*\omega)(e_J)\Psi^0_{0,U_J}$, where only subsets $J$
independent in $N$ remain since $\partial e_J=0$ in $\OS(N)$ if $J$ is
dependent. Every such independent subset $J$ satisfies $U_J=0$ and
$\Psi^0_{0,0}=\mathrm{id}$. Thus the sum over $J$ is zero by the
induction hypothesis applied to $\partial^*\omega$ when $j\ge2$, and is
also zero when $j=1$ since $(\partial^*)^2=0$. It follows that the
weighted sum of the right-hand sides of \eqref{eq:homotopy-recursion} is zero. All terms
are lifted using the single common section $s_{k;0,U_{X'}}$, and hence
the sum of $\omega(e_I)\Psi_k(I,X')$ is zero as well, which proves
\eqref{eq:cochain-cancellation}. When we pass to duals and include the common fiber
restriction and sign, we see that $D_k=0$ on $\mathscr U$ for all
$k\ge2$ and that $D_1$ acts as $(-1)^{p-f}\partial_{\mathrm{out}}^*$.
\end{proof}

Finally, when $r(H)=a+d_0$ and $I$ is a basis of $N$, we check one
summand that need not lie in $\mathscr U$, namely $(Y,p,f)=(H,a,d_0)$ in
row $I$. Since $H\cup I$ spans $M$, any independent subset $X'\subseteq
O$ containing $I$ with $|X'|=|I|+k$ and $k>0$ satisfies
\begin{equation}\label{eq:internal-rank-drop}
 r_{M/I}(H)-r_{M/X'}(H)
   =(r(M)-|I|)-(r(M)-|X'|)=k .
\end{equation}
The operator $D_k$ has nonzero blocks only where the rank of the
internal flat decreases by $k-1$, and hence $D_k=0$ on this summand for
all $k\ge1$.

\subsection{Vanishing of the total homology}

Let $E(M)=H\sqcup O$ be a partition of the ground set. We combine the
bound on centers in Lemma~\ref{lem:center-bound} with Lemma~\ref{lem:truncation-vanishing} to show
that the total complex has zero homology in high total degrees.

\begin{theorem}\label{thm:total-vanishing}
Suppose $n=r(M)=2a-s$ with $s\ge1$ and let $d_0\ge0$. Then
$\operatorname{Tot}$ and $\operatorname{Tot}^{<}$ have zero homology in
total degrees at least $s$. In this range the second page of the
spectral sequence for the filtration by external degree already
vanishes.
\end{theorem}

\begin{proof}
Let $K$ be either $K(-;a,d_0)$ or $K^{<}(-;a,d_0)$. By
Lemma~\ref{lem:truncation-vanishing}, if $\IH(B)\langle u\rangle$ is a pure summand of
center $c=r(B)+2u$, then
\begin{equation}\label{eq:summand-vanishing}
 H_t(K(\IH(B)\langle u\rangle))=0\qquad(t\ge2a-c,\ t>0).
\end{equation}
We filter the total complex by the external degree $i$. When we take
homology with respect to $D_0$, each row decomposes according to the
pure summands of the restriction of $\IH(M/X)$ to $H$. The differential
on the first page of the spectral sequence is induced by $D_1$ since
$D_1^2=-D_0D_2-D_2D_0$.

In $T_0(\Psi_1)$ we only have blocks with $r(Y)=r(Z)$, which means that
any basis of $Y$ is also a basis of $Z$ and on pushforwards we have
$y_Z\rho_Tw=\rho_T(y_Yw)$. Thus a block of $D_1$ between two pure
summands is zero whenever the corresponding block of $\rho_T$ is zero.
Notice that we need this relation with pushforward only in degree zero,
since in positive degrees we already defined our maps directly on fibers
via \eqref{eq:fiber-restriction}.

Since contraction commutes with all internal operators, we know from
Lemma~\ref{rigid} that $\rho_T$ never increases the center and that a
nonzero block between two summands of equal center is a scalar multiple
of the identity on identical shifted modules. Take two such summands of
equal center and write $R$ and $R'$ for the loopless internal matroids
in their rows. Both summands have the same ground set $B$, which is a
flat of $R$ and of $R'$ with $R|B=R'|B$. Since all socle coordinates of
$\IH(B)$ are supported on $[\oo,B]$, we can have a nonzero coefficient
in the source summand only at flats $Y\le B$, and for any such flat $Y$
we find
\[
 \pi Y=\cl_{R'}Y=\cl_{R'|B}Y=\cl_{R|B}Y=Y .
\]
By Lemma~\ref{interval-comparison} our normalized comparison is the
identity on $[\oo,B]$. Thus the block of $D_1$ induced on $K$ is that
same scalar times $(-1)^t\epsilon(X,X')\,\mathrm{id}$, and since
comparisons preserve $p$, the same is true on $K^{<}$.

Fix $t$ and filter the $D_1$-complex of horizontal homology groups in
degree $t$ by the center $c$. Up to the sign $(-1)^t$ on the
differential, we can identify the associated graded complex for
$\IH(B)\langle u\rangle$ with the scalar multiplicity complex from
\eqref{eq:contraction-complex} tensored with $H_t(K(\IH(B)\langle u\rangle))$. Suppose
now that $t-i\ge s$. If $c+i<n$, only blocks that preserve the center
appear in the associated graded differential, and hence the multiplicity
complex is exact in degree $i$ by \eqref{eq:center-bound}. When $c+i\ge n$, we
have $t\ge s+i\ge 2a-c$ and $t>0$, and hence $H_t(K(\IH(B)\langle
u\rangle))=0$ by \eqref{eq:summand-vanishing}. Hence the second page of the spectral
sequence for the filtration by external degree is zero in all total
degrees at least $s$, and since both filtrations are finite, the total
homology is zero in that range as well.
\end{proof}

\section{Non-degeneracy in characteristic zero}\label{nondeg}

We prove Theorem~\ref{direction} by induction on the rank $n=2d+s$,
where $s\ge1$. For $d>0$, given a nonzero vector $z\in V_M$, we pick a
flat $X$ that is maximal among the connected flats of $M$ whose column
spans do not contain $z$, and divide the argument according to $r(X)$.
In the range $r(X)\le d$, we lift a class of degree $d-r(X)$ from $M/X$
using the isomorphism \eqref{eq:connecting-isomorphism}. At the opposite extreme $r(X)\ge
d+s$, we pair a class of degree $r(X)-d-s$ on $X$ with linear
interpolation across the bases of $M/X$.

One of those two inequalities always holds when $s=1$, where $d$ is the
largest allowed degree in odd rank $2d+1$. In the intermediate range
$d<r(X)<d+s$, we apply Theorem~\ref{thm:split-product} directly whenever $s\ge3$,
whereas for $s=2$ we use either a modified lifting construction or a
residue calculation along a line in rank four.

We conclude the section by showing that the coefficients of $D_e(M;t)$
from Section~\ref{flags} equal the ranks of our evaluation maps at a
column representing $e$. These lower bounds yield Theorem~\ref{strict},
which sharpens Theorem~\ref{product} in characteristic zero.

\subsection{Maximal connected flats avoiding a vector}\label{sec:maximal-connected-flats}

Let $M$ be a simple connected matroid of rank $n=2d+s\ge2$ represented
over $\kk$, with $s\ge1$, and set $a=d+s$. We say that a flat of $M$
\emph{avoids} a vector if its column span does not contain that vector.
Since $n\ge2$, for any nonzero vector $z\in V_M$ there is at least one
point of $M$ avoiding $z$, and hence we can choose a connected flat $X$
that is maximal among all connected flats of $M$ avoiding $z$. Write
\[
  t=r(X),\quad N=M/X,\quad m=r(N),\quad
  O=E(M)-X,\quad U=V_X\cap V_O,\quad \bar z=z\bmod V_X .
\]
Connectivity of $M$ implies that $0<t<n$ and $U\ne0$. We retain all
elements of $O$ as labels of $N$, even if some of them become parallel
in $N$, and we let $\mathcal A$ be the set of flats of $N$ that avoid
$\bar z$.

If $G\in\mathcal A$, then $M|(X\cup G)$ is the direct sum
$(M|X)\oplus(M|G)$, which we write as $X\oplus G$. Indeed, otherwise the
connected component of $M|(X\cup G)$ containing $X$ would properly
contain $X$ and would still avoid $z$, contradicting the maximality of
$X$. From this property we see that $N$ is connected. For if $N$ were
disconnected, the column spans of its connected components in $V_N$
would form a direct sum, and at least one component $G$ would avoid the
nonzero vector $\bar z$. Since $X\cup G$ decomposes as $X\oplus G$, we
would then have
\[
  r_M(G)=r_N(G),\qquad
  r_M(E(M)-G)=t+r_N(O-G),
\]
whose sum is $n$, contradicting the assumption that $M$ is connected.

The field $\kk$ is infinite, and hence we may choose a vector $u\in U$
such that for any flat $F\le X$ we have $u\in V_F$ if and only if
$U\subseteq V_F$. In particular, $u\ne0$ since $U\ne0$.

\begin{theorem}\label{thm:maximal-flat-bound}
Suppose that $j$ and $b$ are nonnegative integers with
\[
                 2j<t,\qquad j<s,\qquad d=t-j+b .
\]
Then $m>2b$ and
\begin{equation}\label{eq:maximal-flat-bound}
  \varepsilon_d(M,z)\ge
           \widetilde\sigma_j(X,u)\,\varepsilon_b(N,\bar z).
\end{equation}
\end{theorem}

When $t\le d$, we can take $j=0$ and $b=d-t$, in which case the first
factor on the right-hand side of \eqref{eq:maximal-flat-bound} is $\dim
C(X,U)\ge\beta(X)$. On the other hand, if $d<t<\min(a,2d)$, we can take
$j=t-d$ and $b=0$, in which case the second factor is $\beta(N)$. We
will use this second choice with $j=1$ when $s=2$ and $t=d+1\ge3$.

To establish \eqref{eq:maximal-flat-bound}, we test classes in $B_d(M)$ across the bases
of contractions of $X$ by forming a total complex whose last row is
indexed by those bases. We first determine which homology classes in the
last row remain nonzero in the total homology.

Let $M_0$ be a loopless column configuration of rank $n_0$ that need not
be connected, and let $T$ be a nonempty proper flat of $M_0$ of rank
$k$. Set $O=E(M_0)-T$ and $N=M_0/T$, and write $m=r(N)$. For an integer
$b\ge0$, let $A=m-b$ and assume that $\sigma=2A-n_0>0$, so that
$m=2b+\sigma+k$.

Consider the total complex of Section~\ref{sec:higher-homotopies} for $M_0$ with
parameters $A$ and $b$ in place of $a$ and $d_0$, where $O$ is the set
of internal elements and the rows are indexed by independent subsets of
$T$ ordered by size. The last row of the subcomplex
$\operatorname{Tot}^{<}$ defined by $p<A$ has external degree $k$ and is
a direct sum of one copy of $K^{<}(N)$ with parameters $A$ and $b$ for
each basis of $T$. The bound on the ranks of supports holds
automatically there since $A+b=m$. On row $k$ only the horizontal
differential can be nonzero. Hence the inclusion of row $k$ as a
subcomplex induces a map on homology
\begin{equation}\label{eq:last-row-map}
 O_T^*\otimes H_{\sigma+k-1}(K^{<}(N))
              \longrightarrow H_{\sigma-1}(\operatorname{Tot}^{<})
\end{equation}
sending $\phi\otimes w$ to the class with component $\phi(e_B)$ times a
cycle representing $w$ at each basis $B$ of $T$.

\begin{lemma}\label{lem:last-row-detection}
Set $U_T=V_T\cap V_O$. If a tensor on the left of \eqref{eq:last-row-map} has
nonzero restriction to
\[
        C(T,U_T)\otimes H_{\sigma+k-1}(K^{<}(N))^* ,
\]
then its image in total homology is nonzero.
\end{lemma}

\begin{proof}
Filter $\operatorname{Tot}^{<}$ by the rows of external degree at least
$i$, so that the first page of the spectral sequence is the horizontal
homology with differential induced by $D_1$. The second page for $p<A$
is zero in all total degrees at least $\sigma$ by Theorem~\ref{thm:total-vanishing}.
A higher differential into row $k$ in total degree $\sigma-1$ comes from
total degree $\sigma$, and no differential leaves row $k$ since it is
the last step of the filtration. Thus a homology class in row $k$ has
nonzero image in $H_{\sigma-1}(\operatorname{Tot}^{<})$ provided that it
does not lie in the image of $D_1$ on the first page.

Let $I\subseteq T$ be an independent subset of size $k-1$, and write
$L=\cl_{M_0} I\lessdot T$. In $M_0/L$, the set $T-L$ is a single
parallel class disjoint from $O$. When we replace $T-L$ by one
representative element $x$ and keep all labels in $O$, we see from
$V_T\cap(V_O+V_L)=U_T+V_L$ that
\[
 \begin{aligned}
 x\text{ is a coloop}
 &\ \Longleftrightarrow\
 (V_T/V_L)\cap\big((V_O+V_L)/V_L\big)=0\\
 &\ \Longleftrightarrow\ U_T\subseteq V_L .
 \end{aligned}
\]
If $x$ is not a coloop, then by Lemma~\ref{lem:deletion-center} all pure summands of
the restriction of $\IH(M_0/L)$ to $O$ have center $n_0-k+1$, and by
Lemma~\ref{lem:truncation-vanishing} the horizontal homology at $I$ is zero in degree
\[
                  l=\sigma+k-1=2A-(n_0-k+1)>0 .
\]
Suppose instead that $x$ is a coloop after the replacement. Then
$(M_0/L)|O=(M_0/T)|O$ as labeled matroids. For each element $e\in T-L$,
the set $I\cup\{e\}$ is a basis of $T$ with fiber restriction $\rho_T^L$
on coefficients, and by Lemma~\ref{interval-comparison} the blocks of
$D_1$ from $I$ to these bases agree up to the signs
$(-1)^l\epsilon(I,I\cup\{e\})$.

When we give $T$ the linear ordering from the total complex, we can
expand any element $c\in C(T,U_T)$ as $c=\sum_B c_B e_B$ in the basis of
$O_T$ indexed by bases of $T$ containing no broken circuit, taking
$c_B=0$ on all other bases $B$. Regard $\sum_B c_B B$ as an oriented
chain of independent sets. Since no face of any basis appearing in this
sum contains a broken circuit, distinct faces spanning $L$ give linearly
independent monomials in $O_L$. Thus, whenever $U_T\subseteq V_L$, we
have $\partial_{T,L}c=0$, and when $I$ contains no broken circuit we
take the coefficient of $e_I$ to find
\[
              \sum_{e\in T-L}
              \epsilon(I,I\cup\{e\})c_{I\cup\{e\}}=0 .
\]
If $I$ contains a broken circuit, every summand is zero. On row $k$ of
the first page, the linear map $(w_B)_B\mapsto\sum_B c_B w_B$ is zero on
$\im D_1$ and sends the class of $\phi\otimes w$ to $\phi(c)w$. When we
pair this vector with a linear functional on $H_{\sigma+k-1}(K^{<}(N))$
and extend by linearity, we obtain the lemma.
\end{proof}

\subsection{Detection on the last row}\label{sec:last-row-detection}

Under the assumptions $d=t-j+b$ and $2j<t$ of Theorem~\ref{thm:maximal-flat-bound}, we
have $m=2b+s+t-2j>2b$. We will represent classes in $B_d(M)$ by cycles
in a subcomplex of $K^{<}(M)$ and apply Lemma~\ref{lem:last-row-detection} in a quotient
complex to show that their homology classes are nonzero. Consider first
supports of the form
\[
                H_0\oplus Z,\qquad H_0\le X,\quad Z\in\mathcal A .
\]
Since $X\cup Z$ decomposes as $X\oplus Z$ for all $Z\in\mathcal A$,
these flats form a lower ideal of proper flats of $M$, on which we use
the product complements \eqref{eq:split-complements}. For a flat $Y\oplus J\le
H_0\oplus Z$, the space $E_{i+f}(Y\oplus J)^*$ is a direct sum of tensor
products of
\[
 E_i(Y)^*\quad\text{and}\quad E_f(J)^*,\qquad
 r(Y)=p_1+i,\quad r(J)=p_2+f,\quad p=p_1+p_2 .
\]
Given lower flats $F_1\le Y$ and $F_2\le J$, write $\nu_1=r(F_1)-i$ and
$\nu_2=r(F_2)-f$. Before we pass to duals, the tensor product carries
the sign $(-1)^{(p_1-\nu_1)\nu_2}$ from \eqref{eq:product-sign}, and hence we have
\begin{equation}\label{eq:split-differentials}
       v=v_1+(-1)^i v_2,\qquad
       \dhat=\dhat_1+(-1)^{p_1}\dhat_2 .
\end{equation}
Here the formula for $v$ is \eqref{eq:product-rule}. When $p_1$ increases by $1$
in $\dhat_1$, the sign \eqref{eq:product-sign} changes by $(-1)^{\nu_2}$ and
cancels the additional sign in $\dhat$. In $\dhat_2$, we move the
exterior boundary past the $p_1-\nu_1$ exterior factors of a basis
monomial of $O_{Y/F_1}$, picking up $(-1)^{p_1-\nu_1}$, which combines
with $(-1)^{\nu_1}$ to give $(-1)^{p_1}$.

Write $\mathscr V$ for the span of the summands of $K^{<}(M)$ supported
on flats $H_0\oplus Z$ with
\begin{equation}\label{eq:split-support-bounds}
                     p_1\le j,\qquad r_N(Z)\le p_2+b .
\end{equation}
The subspace $\mathscr V$ is a subcomplex of $K^{<}(M)$. On $\mathscr
V$, the operator $d_{\uparrow}=v^*\otimes\rho$ preserves $p_1$, $p_2$,
and the support. Whenever a component of $d_{\downarrow}$ is nonzero,
either $p_1$ or $p_2$ decreases by $1$. By the description of supports
after \eqref{eq:support-coordinates}, any new support lies inside $H_0\oplus Z$ and
contains the lower flat of the cover while omitting the upper flat.
Hence the rank of the support decreases by at least $1$ in the factor
where the cover takes place and cannot increase in the other factor. In
particular, if $p_2$ decreases by $1$, the rank of the second factor
decreases by at least $1$ as well, and both bounds in \eqref{eq:split-support-bounds}
continue to hold on the new support.

\begin{lemma}\label{lem:split-support-injection}
The inclusion of $\mathscr V$ into $K^{<}(M)$ induces an injection on
homology in degree $s-1$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:lower-ideal-injection}, we need only verify injectivity inside the
subcomplex supported on the lower ideal of flats $H_0\oplus Z$. We
filter the quotient of this subcomplex by $\mathscr V$ according to $p$
and take homology first with respect to $d_{\uparrow}$. When we fix a
support $H_0\oplus Z$ together with $p_1$ and $p_2$, fiber restriction
acts as the identity on $S(M/(H_0\oplus Z))^{a-p}$ along all covers in
$H_0\oplus Z$. From \eqref{eq:split-differentials} we see that the complex attached to
$(H_0\oplus Z,p_1,p_2)$ is the tensor product of the duals of two
sequences \eqref{eq:exact-sequence-v} with $S(M/(H_0\oplus Z))^{a-p}$ over
\[
           i\le r(H_0)-p_1,\qquad f\le r_N(Z)-p_2 .
\]
If $S(M/(H_0\oplus Z))^{a-p}\ne0$, then $a-p\le n-r(H_0)-r_N(Z)$, which
gives $r(H_0)+r_N(Z)\le p+d$ and hence $i+f\le d$ throughout this tensor
product. Thus, when we pass to the quotient by $\mathscr V$ defined by
\eqref{eq:split-support-bounds}, the complex for $(H_0\oplus Z,p_1,p_2)$ either maps
isomorphically onto its image in the quotient or maps to zero.

From \eqref{eq:exact-sequence-v} we see that for any triple $(H_0\oplus Z,p_1,p_2)$
remaining in the quotient, the $d_{\uparrow}$-homology is concentrated
at $Y=H_0$ and $J=Z$, where $r(H_0)+r_N(Z)=p+i+f$. Since $H_0\oplus Z$
is a proper flat of $M$, from \eqref{soc} on $M/(H_0\oplus Z)$ we have
\[
               2(a-p)>n-p-i-f,\qquad p-i-f<s .
\]
Thus the quotient modulo $\mathscr V$ has zero homology in degree $s$,
and from the long exact homology sequence we see that the map in degree
$s-1$ is injective.
\end{proof}

To pass from $\mathscr V$ to the setting of Lemma~\ref{lem:last-row-detection}, we form
the quotient of $\mathscr V$ by the subcomplex where $p_1<j$. In this
quotient we have $p_1=j$ and $r(Y)=j+i$, and we use \eqref{eq:adjointness} to
identify $E_i(Y)^*$ with $E_j(Y)$. On the first tensor factor only
$d_{\uparrow,1}$ can be nonzero, and its scalar part $\dhat$ preserves
each lower flat $F\le Y$ and acts by the identity on $A_{j,F}$.

Choose a flat $F\le X$ with $A_{j,F}\ne0$ together with a linear
functional on $A_{j,F}$, obtaining a cochain in $O_{Y/F}^*$ from each
summand with $F\le Y$. Write
\[
 \begin{gathered}
  \delta=r(F)-j,\qquad i'=i-\delta=r(Y)-r(F),\\
  M_0=M/F,\qquad T=X/F,\qquad k=t-r(F),\\
  A=a-j=m-b,\qquad \sigma=2A-r(M_0)=s-j+\delta .
 \end{gathered}
\]
When $j=0$ we have $F=\oo$ and $\delta=0$, whereas when $j>0$ we see
from \eqref{eq:flat-decomposition} that $j\le r(F)<2j<t$. Since $j<s$, we have $k>0$ and
$\sigma>0$ in either case, and at $p_1=j$ the inequalities $i\le t-j$
and $f\le b$ give $i+f\le d$.

If we multiply the differential on this quotient complex by $(-1)^j$, we
find from \eqref{eq:split-differentials} that it takes the form
\[
          d_{\downarrow,2}+(-1)^{p_2+i}d_{\uparrow,2}+(-1)^{p_2+\delta}d_T ,
\]
where $d_T$ combines the coboundary $\partial^*$ on $T$ with contraction
on coefficients. When we rescale each summand by $(-1)^{if+\delta i'}$,
the sign exponent of $d_{\downarrow,2}$ is unchanged, that of
$d_{\uparrow,2}$ shifts by $i$, and that of $d_T$ shifts by $f+\delta$.
The differential and total degree then become
\begin{equation}\label{eq:quotient-differential}
       D_{K,2}+(-1)^{p_2-f}d_T,\qquad
       p_2-f-i'=(p-i-f)-j+\delta ,
\end{equation}
where $D_{K,2}=d_{\downarrow,2}+(-1)^{p_2}d_{\uparrow,2}$ acts on $O$
with parameters $A$ and $b$ over supports satisfying \eqref{eq:split-support-bounds}.
Under this degree shift, any cycle of degree $s-1$ has degree
$\sigma-1$, matching \eqref{eq:last-row-map}.

Next we define a morphism of complexes from the quotient complex in
\eqref{eq:quotient-differential} into $\operatorname{Tot}^{<}$ for $M_0$ and $T$. For any
independent subset $I\subseteq T$ satisfying $\cl_T I=Y/F$, we evaluate
the cochain in $O_{Y/F}^*$ on $e_I$ and retain the flat $J$ together
with the socle coordinate in $S(M/(H_0\oplus Z))^{A-p_2}$. Since $T$ is
a flat of $M_0$, we have $\cl_{M_0} I=Y/F$, and row $I$ carries the
fiber of $\IH(M)$ at $Y$.

To see that this map takes values in $\operatorname{Tot}^{<}$, set
$R_Y=(M/Y)|O$. Whenever an element $o\in O$ lies in $\cl_{R_Y}J$, it
belongs to $\cl_M(X\cup J)$ and hence to $J$. Since $X\cup Z$ splits,
all subsets of $Z$ have the same rank in $R_Y$ as in $N$. Thus $J$ is a
flat of $R_Y$ with the same labels, and $\cl_M(Y\cup J)=Y\oplus J$. By
\eqref{eq:split-support-bounds}, any subset of $O$ inside $H_0\oplus Z$ that is
independent modulo $J$ in $R_Y$ has size at most $r_N(Z)-r_N(J)\le b-f$.
Thus any product of $b-f+1$ internal operators annihilates the
coefficient, while $p_2=p-j<a-j=A$.

To verify compatibility with the differentials, note that fiber
restriction to an upper cover of $J$ is zero unless that cover lies in
$Z$, whereas pushforward to a lower cover yields supports in $H_0\oplus
Z$ containing $Y$. Both operations agree with $d_{\uparrow,2}$ and
$d_{\downarrow,2}$ on the fibers of $\IH(M)$ at $Y\vee J$ and the
adjacent flats. For a one-element step in $T$ from $I$ to $I\cup\{e\}$,
write $Y'/F=\cl_T(I\cup\{e\})$. Since $Y\le Y'\le X$, subsets of $Z$
still have the same ranks in $R_{Y'}$, which means that $[\oo,J]$ is
preserved and that our normalized comparison of degree zero is the
identity on $[\oo,J]$ by Lemma~\ref{interval-comparison}. On the fibers,
restriction retains the supports containing $Y'$, and when we sum with
signs over faces we obtain $(-1)^{p_2-f}d_T$ as in \eqref{eq:quotient-differential}. Under
any larger independent extension of $I$ in $T$, the rank of $J$ remains
unchanged, and hence $D_k$ is zero on the image of our evaluation map
for all $k\ge2$.

\begin{proof}[Proof of Theorem~\ref{thm:maximal-flat-bound}]
Pick an element
\[
 \lambda\in B_j(X)^*
     =\ker\left[E_j(X)\xrightarrow{v}
                  \bigoplus_{H\lessdot X} E_{j-1}(H)\right].
\]
We have $v\lambda=0$ under the pairing $E_j(X)\simeq E_{t-j}(X)^*$ if
and only if $\lambda$ is zero on all images of $\dhat$. Since those
images span $\BE_{t-j}(X)$, we can identify this kernel with
$A_{t-j,X}^*$.

Given a proper flat $G<N$, a functional $\xi\in A_{b,G}^*$, and a normal
map $\gamma\in\Nm(N/G)$, set
\[
                \theta_G=\xi\otimes\gamma(\bar z\bmod V_G^N)
                                               \in E_b(N)^* .
\]
Omit the terms with $\theta_G=0$. For each remaining term we have
$\theta_G\ne0$, so $G$ avoids $\bar z$, which means that $G\in\mathcal
A$ and $X\cup G$ decomposes as $X\oplus G$. Using \eqref{eq:split-complements} in
degree $d=(t-j)+b$ together with the identification $M/(X\oplus G)=N/G$,
we define
\begin{equation}\label{eq:product-tensor}
 \Theta_{X\oplus G}
       =(\lambda\otimes\xi)\otimes\gamma(z\bmod V_{X\oplus G})
\end{equation}
in the $(X\oplus G)$-summand of $E_d(M)^*$, and we extend this rule
linearly to sums $\theta=\sum_G\theta_G$ to obtain $\Theta\in E_d(M)^*$.

Under \eqref{eq:connecting-isomorphism}, the class of $\Theta$ in $B_d(M)$ is sent to
$[d_{\downarrow}\Theta]\in H_{s-1}(K^{<}(M))$. From the summand $X\oplus
G$ we only get terms in $d_{\downarrow}\Theta$ at hyperplanes of $M$
containing $X\oplus G$. Since $\gamma$ is normal, we have nonzero terms
only at hyperplanes $X\oplus Z$ where $Z\lessdot N$ avoids $\bar z$. In
$M/(X\oplus Z)$ the rank is one, and we see that its top generator has a
single socle coordinate supported at $X\oplus Z$ with $Z\in\mathcal A$
and
\[
   p_1=j,\qquad p_2=A-1,\qquad i=t-j,\qquad f=b,\qquad
   r_N(Z)=m-1=p_2+b .
\]
Thus $d_{\downarrow}\Theta$ lies in $\mathscr V$ and is equal to
$(-1)^j\lambda\otimes d_{\downarrow,N}\theta$, where $d_{\downarrow,N}$
is $d_{\downarrow}$ on $N$. Indeed, at $X\oplus Z$ the first exterior
factor has degree zero and the sign \eqref{eq:product-sign} is $1$, while the
exterior boundary modulo $X\oplus G$ is that of $N/G$ and the two signs
in $\dhat^*$ differ by the factor $(-1)^{r_M(X\oplus
G)-d-(r_N(G)-b)}=(-1)^j$.

Now suppose that we have a linear combination of elements of the form
\eqref{eq:product-tensor}, with $\lambda$ and $\theta$ varying, whose image in
$B_d(M)$ is zero. By \eqref{eq:connecting-isomorphism} and Lemma~\ref{lem:split-support-injection}, the
corresponding linear combination of chains $d_{\downarrow}\Theta$ is a
boundary in $\mathscr V$. We fix a coordinate on $A_{j,F}$ as in
\eqref{eq:quotient-differential}, write $\lambda_F\in O_{X/F}^*$ for that coordinate of
$\lambda\in E_j(X)$, and pass to the quotient where $p_1=j$ followed by
the morphism into $\operatorname{Tot}^{<}$. Since we have $Y=X$ and
$i'=k$, we obtain a boundary of degree $\sigma-1$ supported in the last
row, and up to a sign depending only on $F$ and the fixed degrees it is
the image under \eqref{eq:last-row-map} of
\[
                    \sum \lambda_F\otimes [d_{\downarrow,N}\theta] .
\]
In $M_0=M/F$ we have $U_T=(U+V_F)/V_F$, and by the choice of $u$ we have
$C(T,U_T)=C_F(X,u)$, where both spaces are zero if $U\subseteq V_F$.
From Lemma~\ref{lem:last-row-detection} we see that this sum is zero when we restrict
its first tensor factor to $C_F(X,u)$.

Choose a subspace of $B_j(X)^*$ of dimension $\widetilde\sigma_j(X,u)$
complementary to the kernel of restriction to
$\bigoplus_{F<X}A_{j,F}^*\otimes C_F(X,u)$. Inside the span of the
evaluations $\theta$ of normal maps, we choose a subspace of dimension
$\varepsilon_b(N,\bar z)$ mapping isomorphically onto their image in
$B_b(N)$, where $\theta\mapsto[d_{\downarrow,N}\theta]$ is injective by
\eqref{eq:connecting-isomorphism}. Since the two maps are injective on the respective
subspaces, we see that \eqref{eq:product-tensor} embeds the tensor product of these
two subspaces into a subspace of $B_d(M)$ of dimension
$\varepsilon_d(M,z)$, and from Lemma~\ref{lem:complement-independence} we obtain
\eqref{eq:maximal-flat-bound}.
\end{proof}

To see why the condition $p_2<A$ is needed, take $b=0$ and a nonzero
normal map $\gamma\in\Nm(N)$, for which $A=m$ and $\gamma(\bar z)\ne0$
by Lemma~\ref{lem:normal-maps}. In $K^{<}(N)$ the chain
$d_{\downarrow,N}\gamma(\bar z)=\partial\gamma(\bar z)$ defines a
nonzero homology class of degree $m-1$ by \eqref{eq:connecting-isomorphism}, whereas with
column $p_2=m$ included it would be the boundary of $\gamma(\bar z)$.

\subsection{Interpolation for a flat of large rank}\label{sec:large-flat-interpolation}

When a flat has rank at least $a=d+s$, our interpolation construction
requires only that its restriction and contraction both be connected,
without any maximality assumption. Let $M$ be a simple connected matroid
of rank $n=2d+s$ represented over $\kk$, where $s\ge1$, and let $H$ be a
flat of rank $a+j$ with $0\le j<d$ such that $M|H$ and $N=M/H$ are both
connected. Set
\[
   \nu=r(N)=d-j,\qquad O=E(M)-H,\qquad W=V_H\cap V_O .
\]
Since $M$ is connected, we have $W\ne0$, and we retain all elements of
$O$ as labels of $N$. For
$\alpha\in\bigoplus_{F<H}A_{j,F}^*\otimes\Nm(H/F)$, we define a linear
map $e_j(H)(\alpha)\colon V_H\to B_j(H)$ by evaluating its $F$-component
modulo $V_F$ and projecting to the cokernel $B_j(H)$. Write
\[
 A=\{e_j(H)(\alpha)|_W:\alpha\in\operatorname{dom}e_j(H)\},
 \qquad m=\dim A,\qquad W_0=\bigcap_{\psi\in A}\ker \psi .
\]
Given a vector $u\in W$, the evaluation map $\operatorname{ev}_u\colon
A\to B_j(H)$ has rank $\varepsilon_j(H,u)$.

\begin{theorem}\label{thm:large-flat-bound}
Let $M$ be a simple connected matroid of rank $n=2d+s$ represented over
$\kk$, with $s\ge1$, and let $H$ be a flat of rank $d+s+j$ with $0\le
j<d$ such that $M|H$ and $M/H$ are connected. Suppose $m>0$ and set
$k=\min_{u\in W\setminus W_0}\rk\operatorname{ev}_u$. For every vector
$z\in V_M\setminus V_H$ we have
\begin{equation}\label{eq:large-flat-bound}
 q_d(M)\ge\varepsilon_d(M,z)
       \ge m+(\beta(N)-1)k\ge m+\beta(N)-1 .
\end{equation}
In particular, for $j=0$ we have
$\varepsilon_d(M,z)\ge\beta(M|H)\beta(M/H)$.
\end{theorem}

To build classes in $B_d(M)$ from the linear maps attached to the bases
of $N$, we interpolate across those bases to form a chain in the total
complex whose boundary belongs to the ordinary subcomplex $\mathscr U$
of Section~\ref{sec:external-cochains}, even though the chain itself need not lie in
$\mathscr U$. We first construct a map of complexes $\mathscr U\to K(M)$
taking this boundary to a cycle that represents a class in $B_d(M)$
under \eqref{eq:connecting-isomorphism}.

The summand of $K(M)$ in degree $p-g$ at a flat $B$ of rank $p+g$ is
\[
               E_g(B)^*\otimes\IH(M/B)^{a-p} ,
\]
with differential $D_K=d_{\downarrow}+(-1)^p d_{\uparrow}$, where
$d_{\downarrow}=\dhat^*\otimes\iota$ and $d_{\uparrow}=v^*\otimes\rho$.
When we identify $E_g(B)^*$ with $E_p(B)$ using the pairing
\eqref{eq:adjointness}, these two maps become $v\otimes\iota$ and
$\dhat\otimes\rho$, which we write without tensor product signs. Let
$K^\circ$ be the subcomplex of $K^{<}(M)$ spanned by supports $G$ with
\begin{equation}\label{eq:flat-support-bound}
                        G\le H,\qquad r(G)\le p+j .
\end{equation}
Since $H$ is a proper flat of $M$, we obtain from Lemma~\ref{lem:lower-ideal-injection} an
injection
\begin{equation}\label{eq:flat-homology-injection}
        H_{s-1}(K^\circ)\hookrightarrow
                         H_{s-1}(K^{<}(M)).
\end{equation}

We now extend the inclusion $K^\circ\hookrightarrow K(M)$ to a map of
complexes into $K(M)$ preserving $p$. Take $H$ as the internal ground
set and set $d_0=j$ in the total complex of Section~\ref{sec:higher-homotopies}. For an
internal flat $Y\le H$ of rank $p+f$ with $0\le f\le j$, the ordinary
subcomplex $\mathscr U$ from \eqref{ordinary-subcomplex} is spanned by
the summands
\begin{equation}\label{eq:ordinary-summands}
 \bigoplus_{\substack{G\ge Y\\ r(G\cap H)\le p+j}}
 E_p(Y)\otimes S(M/G)^{a-p}\otimes
                       \OS^i(N|(G\cap O))^*
\end{equation}
in total degree $p-f-i$. The total differential $D$ in \eqref{eq:total-differential}
restricts on $\mathscr U$ by Lemma~\ref{lem:ordinary-subcomplex} to
\[
 D=D_{\rm hor}+d_{\rm out},\qquad
 D_{\rm hor}=v\iota+(-1)^p\dhat\rho,\qquad
 d_{\rm out}=(-1)^{p-f}\partial_{\rm out}^* .
\]

We say that a flat $B\le G$ is \emph{transverse to $H$ over $Y$} in row
$i$ if
\[
    B\cap H=Y,\qquad r(B)=r(Y)+i,\qquad r_N(B\cap O)=i .
\]
If $B$ is transverse to $H$ over $Y$, then projection modulo $V_H$
preserves $\dim(V_B/V_Y)$ and is injective on $V_B/V_Y$, identifying
$B/Y$ with $N|(B\cap O)$ as labeled matroids. Conversely, when
$I\subseteq G\cap O$ is an $i$-element subset that is independent in
$N$, we have $V_I\cap V_H=0$ and $B=\cl_M(Y\cup I)$ is transverse to $H$
over $Y$.

Given $\theta\otimes w\otimes\phi$ in the $G$-summand of \eqref{eq:ordinary-summands},
for each flat $B\le G$ that is transverse to $H$ over $Y$ in row $i$ we
set
\begin{equation}\label{eq:extension-map}
 \mathfrak T_B(\theta\otimes w\otimes\phi)
  =\operatorname{Ext}_Y^B(\theta,\phi|_{B/Y})\otimes w
       \ \in\ E_p(B)\otimes S(M/G)^{a-p},
\end{equation}
where the socle coordinate $w$ at $G$ is viewed inside the fiber at $B$,
and define $\mathfrak T(\theta\otimes w\otimes\phi)$ as the sum of
$\mathfrak T_B(\theta\otimes w\otimes\phi)$ over all such flats $B$. By
\eqref{eq:extension-by-residues}, the $F$-component of the first tensor factor is
$(\theta_F\otimes\phi|_{B/Y})\Delta_{Y/F}^{B/F}$, with the sign for
moving a basis of $Y/F$ to the front. In $K(M)$ we have $g=f+i\le
j+\nu=d$, and hence $\mathfrak T$ preserves the total degree $p-f-i$.

\begin{lemma}\label{lem:extension-chain-map}
The map $\mathfrak T\colon\mathscr U\to K(M)$ commutes with the
differentials and preserves $p$. On row zero it is the natural
inclusion.
\end{lemma}

\begin{proof}
We first verify compatibility along a lower cover $L\lessdot B$. From
Lemma~\ref{lem:extension-over-covers} we see that we can have a nonzero term only if
$J=L\cap Y\lessdot Y$. When that holds, we have $L\cap H=J$ and $L\vee
Y=B$ with $r(L)-r(J)=i$, and we find
\[
 r_N(L\cap O)=r_{B/Y}(L\cap O)=r(L\vee Y)-r(Y)=i .
\]
We see that $L$ is transverse over $J$, while projection modulo $V_H$
identifies $L/J$ with a spanning restriction of $B/Y$, and from
\eqref{eq:extension-component} we see that the $L$-component of
$v\operatorname{Ext}_Y^B(\theta,\phi|_{B/Y})$ is
$\operatorname{Ext}_J^L((v\theta)_J,\phi|_{L/J})$. Conversely, suppose
that $J\lessdot Y$ and that $L$ is transverse over $J$ in row $i$. If
$I$ is a basis of $L/J$, then $I$ is independent in $N$, and hence
$B=Y\vee L=\cl_M(Y\cup I)$ is the only upper cover of $L$ containing $Y$
and is transverse over $Y$. From $r(B)+r(J)=r(L)+r(Y)$ and
\eqref{commute} we have
\[
                     \rho_L^J\iota_Y^J=\iota_B^L\rho_B^Y .
\]
On a coordinate supported at $G\ge Y$, both maps are zero unless $L\le
G$, in which case we have $B\le G$ as well and the external factor in
both compositions is $\phi|_{L/J}$. Hence $\mathfrak T$ commutes with
$v\iota$.

Next we compare the remaining components of the differentials at a flat
$B'$. To get a nonzero term in either order, we must have $Y\le B'\le G$
and $r(B')=r(Y)+i+1$. Fix such a flat $B'$ together with a flat $F\le
Y$, a coordinate on $A_{p,F}$, and an ordered basis $C$ of $B'/F$. Since
both compositions send $w$ to $\rho_{B'}^Yw$, we drop the fiber factor
from the notation. When we apply $\dhat$ to the sum of \eqref{eq:extension-map}
over $B$, we find
\begin{equation}\label{eq:extension-boundary}
 (-1)^{r(F)-p}\sum_e(-1)^{\operatorname{pos}_C(e)-1}
       (\theta_F\otimes\phi)\Delta_{Y/F}^{B_e/F}e_{C-\{e\}},
 \qquad B_e=\cl_M(F\cup(C-\{e\})) ,
\end{equation}
where $e$ runs over those elements of $C$ for which $B_e$ is transverse
over $Y$, and $\operatorname{pos}_C(e)\ge1$ is the position of $e$ in
$C$.

Set $b=r(Y)-r(F)$. Notice that $C$ has at most $b$ elements in $Y$,
whereas any nonzero term in \eqref{eq:extension-boundary} requires $C-\{e\}$ to have
$b$ elements in $Y$. In the opposite order, the term from an internal
cover $Y\lessdot Y'\le H$ evaluates on a basis of $Y'/F$ and deletes one
element to leave a basis of $Y/F$, while extending after $\partial_{\rm
out}^*$ likewise requires $b$ elements in $Y$. Thus both compositions
are zero unless $|C\cap Y|=b$, and when we move those $b$ elements to
the front of $C$, both sides change by the same permutation sign.

Partition the remaining $i+1$ elements of $C$ between $H-Y$ and $O$.
Suppose first that only one of those elements, say $e$, lies in $H-Y$,
which means that only the term for $e$ can appear in \eqref{eq:extension-boundary}. If
the other $i$ elements are dependent in $N$, then $B_e$ is not
transverse over $Y$, and the composite beginning along an internal cover
of $Y$ is zero as well. On the other hand, if those $i$ elements are
independent in $N$, then $Y'=Y\vee e$ covers $Y$ and $B'$ is transverse
over $Y'$, with only removal of $e$ contributing on $Y'/F$. When $e$
comes after $t$ external elements in $C$, its position after the $b$
initial elements of $C\cap Y$ is $b+t+1$, which contributes the sign
$(-1)^{b+t}$ in \eqref{eq:extension-boundary}. This sign agrees with the product of
$(-1)^t$ from moving $e$ past those $t$ external elements and $(-1)^b$
from $\partial_{Y'/F,Y/F}$. Notice also that this first case cannot
occur if $f=j$, since $r(G\cap H)\le p+j$ and no flat $Y'\le G\cap H$
can have rank $p+j+1$.

Suppose next that all $i+1$ remaining elements of $C$ belong to $O$ and
form an ordered tuple $C_O$. A face of $C_O$ that is dependent in $N$ is
zero in $\OS(N)$, whereas for any face $I=C_O-\{e\}$ independent in $N$,
the set $C\cap Y$ is a basis of $Y/F$ and $B_e=\cl_M(Y\cup I)$ is
transverse over $Y$. Hence \eqref{eq:extension-boundary} simplifies to
\[
             (-1)^{r(F)-p+b}\theta_F(e_{C\cap Y})\,
                                  \phi(\partial e_{C_O}) .
\]
If $C_O$ is dependent in $N$, this expression is zero. On the other
hand, if $C_O$ is independent in $N$, then $B'$ is transverse over $Y$,
and we recover \eqref{eq:extension-map} with $(-1)^f\partial_{\rm out}^*\phi$ in
place of $\phi$ since $(-1)^{r(F)-p+b}=(-1)^f$. No internal cover
$Y\lessdot Y'\le H$ can contribute since $C\cap(H-Y)=\oo$.

If two or more of the $i+1$ elements belong to $H-Y$, then no flat $B_e$
is transverse over $Y$. Since $C$ is independent modulo $F$ we have
$r(B'\cap H)\ge r(Y)+2$, so the opposite composition is zero as well.
The factor $(-1)^p$ from $D_K$ yields the sign $(-1)^{p+f}=(-1)^{p-f}$
on $\partial_{\rm out}^*$. We see from \eqref{eq:extension-map} that $\mathfrak T$
preserves $p$. On row zero $B=Y$ is the only flat transverse over $Y$,
and hence $\mathfrak T$ restricts to the inclusion on row zero.
\end{proof}

\subsection{From interpolation to normal maps}\label{sec:interpolation-to-normal-maps}

By interpolating over the bases of $N$, we now define a chain
$\Omega(x)$ depending linearly on $x\in V_M$ whose boundary lies in
$\mathscr U$. Fix a linear complement to $W$ in $V_O$ and identify it
with $V_N$, so that $V_M=V_H\oplus V_N$ and the columns $(a_e,b_e)$ for
$e\in O$ span $W\oplus V_N$. For any basis $I$ of $N$, we identify
$V_M/V_I$ with $V_H$ by sending $(x_H,\bar x)$ to $x_H-\ell_I(\bar x)$,
where $\ell_I\colon V_N\to W$ is the unique linear map satisfying
$\ell_I(b_e)=a_e$ for all $e\in I$.

Take $\alpha\in\bigoplus_{F<H}A_{j,F}^*\otimes\Nm(H/F)$ and $\phi\in
O_N^*$. For $x=(x_H,\bar x)\in V_M$, we define a chain
$\Omega(x)=\Omega_{\alpha,\phi}(x)$ concentrated in the summands
$(Y,p,f)=(H,a,j)$ at bases $I$ of $N$ in row $\nu$. Writing any basis
$I$ in increasing order, we set
\begin{equation}\label{eq:interpolation-cochain}
         \Omega_I(x)=\phi(e_I)\,\alpha(x_H-\ell_I(\bar x))
                         \in E_j(H)^* ,
\end{equation}
evaluating the $F$-component $\alpha_F$ modulo $V_F$. Write
$1_G=\rho_G^\oo 1$ for the unit of $\IH(M/G)$, and tensor \eqref{eq:interpolation-cochain}
with $1_M$. The pushforward of $1_M$ into $\IH(M/\cl_M I)$ is
$y_H1_{\cl_M I}$ since $I\cup H$ spans $M$. All other summands are taken
to be zero, including $\nu$-element subsets that are independent in $M$
and dependent in $N$, and hence $\Omega(x)$ has total degree
$a-j-\nu=s$.

\begin{lemma}\label{lem:interpolation-boundary}
We have $D\Omega(x)=d_{\downarrow}\Omega(x)\in\mathscr U$ at $p=a-1$.
Every support $G$ of this boundary is a hyperplane of $M$, and its
component vanishes for all $x\in V_G$.
\end{lemma}

\begin{proof}
If we adjoin $k>0$ external elements to a basis $I$ of $N$ to form an
independent subset of $M$, we see from \eqref{eq:internal-rank-drop} that the rank of
$H$ decreases by $k$, whereas $D_k$ connects flats whose rank decreases
by $k-1$. Since $d_{\uparrow}$ on row $I$ vanishes at $f=j$ as well, we
have $D\Omega(x)=d_{\downarrow}\Omega(x)$.

Fix a basis $I$ of $N$ and a lower cover $L\lessdot H$. Consider the
component of $d_{\downarrow}$ from $H$ to $L$ in row $I$, and set
$G=\cl_M(L\cup I)$. Since $V_I\cap V_H=0$, we have
\[
              r(G)=r(L)+\nu=n-1,\qquad V_G\cap V_H=V_L .
\]
In $M/\cl_M I$, pushforward from $H$ to $L$ agrees with $\iota_M^G$ and
maps $1_M$ to the normalized top-degree element $y_{M/G}1_G\in\IH(M/G)$
independently of $I$. Hence only the hyperplane support $G$ occurs, and
$r(G\cap H)=r(L)=(a-1)+j$.

Inside $(V_H/V_L)\oplus V_N$, the subspace $V_G/V_L$ is the graph of a
linear map $\ell_G\colon V_N\to V_H/V_L$. For any basis $I'$ of $N$
contained in $G\cap O$, we have $\cl_M(L\cup I')=G$, and when we compose
$\ell_{I'}$ with the quotient map modulo $V_L$ we obtain $\ell_G$. Let
$F\le L$ be a flat. Since $\alpha_F$ is normal, the map
$\partial_{H/F,L/F}\alpha_F$ is zero on $V_L/V_F$ and induces a linear
map $D_{F,L}\colon V_H/V_L\to A_{j,F}^*\otimes O_{L/F}$. The $F$-summand
of the downward differential in row $I'$ is
\begin{equation}\label{eq:hyperplane-component}
 (-1)^{r(F)-j}\phi(e_{I'})\,
      D_{F,L}\big([x_H]_L-\ell_G(\bar x)\big),
\end{equation}
where $[x_H]_L=x_H\bmod V_L$. When $x\in V_G$ we have
$[x_H]_L=\ell_G(\bar x)$, and \eqref{eq:hyperplane-component} is zero there. As $I'$ runs
over the bases of $N|(G\cap O)$, only the scalar $\phi(e_{I'})$ changes
in \eqref{eq:hyperplane-component}, which shows that $d_{\downarrow}\Omega(x)$ lies in
\eqref{eq:ordinary-summands}.
\end{proof}

Write $c(x)=\mathfrak T(d_{\downarrow}\Omega(x))$. From
Lemmas~\ref{lem:extension-chain-map} and~\ref{lem:interpolation-boundary} we know that $c(x)$ is a cycle in
$K^{<}(M)$ in bidegree $(p,g)=(a-1,j+\nu)=(a-1,d)$. On a hyperplane
$B\lessdot M$ only the support $G=B$ can appear, and hence the
$B$-component of $c(x)$ is zero on $V_B$. Since $g=d$ and $a-p=1$ is the
rank of $M/B$, we have $d_{\uparrow}c(x)=0$ and $d_{\downarrow}c(x)=0$
as well.

\begin{lemma}\label{lem:unique-normal-lift}
There is a unique element $\omega=\omega_{\alpha,\phi}$ of
$\bigoplus_{R<M} A_{d,R}^*\otimes\Nm(M/R)$ such that
$d_{\downarrow}\omega(x)=c(x)$ for all $x\in V_M$.
\end{lemma}

\begin{proof}
Fix a lower flat $R<M$ and consider the summands of $E_d(B)^*$ indexed
by $R$ as $B$ runs over the hyperplanes containing $R$. When
$A_{d,R}\ne0$, we have $r(R)<2d<n$. Since $a-p=n-r(B)$, only the top
degree of each fiber occurs and pushforward sends the normalized top
generator at $M$ to the normalized top generator at $B$. On the summands
for $R$, the map $d_{\downarrow}$ is $(-1)^{r(R)-d}$ times the
differential of the augmented Orlik--Solomon complex of $M/R$. Since
this Orlik--Solomon complex is exact and its top boundary is injective,
we obtain a unique preimage $\omega_R(x)\in A_{d,R}^*\otimes O_{M/R}$
depending linearly on $x$. We know that the $B$-component of $c(x)$ is
zero on $V_B$ for all hyperplanes $B\ge R$, and hence $\omega_R(x)$ is
zero on $V_R$ and factors through $V_M/V_R$, with zero boundary at $B/R$
on $V_B/V_R$. Thus we have $\omega_R\in A_{d,R}^*\otimes\Nm(M/R)$.
\end{proof}

\subsection{The rank of the evaluation map}\label{sec:evaluation-rank}

We now evaluate the normal maps $\omega_{\alpha,\phi}$ from
Lemma~\ref{lem:unique-normal-lift} at a vector $z\in V_M\setminus V_H$ and use a
triangular pairing against cycles of bases of $N$ to bound the dimension
of their image in $B_d(M)$.

\begin{proof}[Proof of Theorem~\ref{thm:large-flat-bound}]
Let $z=(z_H,w)\notin V_H$, where $w\in V_N$ is nonzero, and let
$Z=Z_{\rm ind}(N)$ be the space of top-degree cycles in the augmented
complex of independent sets of $N$. For a cycle $\eta=\sum_I\eta_I I\in
Z$ and a functional $\phi\in O_N^*$, we have as in \eqref{eq:cycle-pairing} the
vector
\[
             U(\eta,\phi)=\sum_I\eta_I\phi(e_I)\ell_I(w)\in W ,
\]
where $I$ ranges over bases on the full label set $O$, since two columns
that are parallel in $N$ can still have different components in $V_H$.

Choose a linear section $\psi\mapsto\alpha_\psi$ from $A$ into the
domain of $e_j(H)$ satisfying $e_j(H)(\alpha_\psi)|_W=\psi$ for all
$\psi\in A$. By \eqref{eq:interpolation-cochain} and the uniqueness in
Lemma~\ref{lem:unique-normal-lift}, we have a bilinear map
\[
           L(\psi,\phi)=[\omega_{\alpha_\psi,\phi}(z)]\in B_d(M)
\]
taking values in the subspace of $B_d(M)$ of dimension
$\varepsilon_d(M,z)$. We want to show that any linear relation among
elements $L(\psi,\phi)$ implies the corresponding linear relation among
vectors $\psi(U(\eta,\phi))\in B_j(H)$ for all cycles $\eta\in Z$.

The assertion reduces to row zero. Given a finite family of pairs
$(\psi_h,\phi_h)\in A\times O_N^*$, set
\[
 \Omega=\sum_h\Omega_{\alpha_{\psi_h},\phi_h}(z),\qquad
 \omega=\sum_h\omega_{\alpha_{\psi_h},\phi_h}(z),\qquad
 C=d_{\downarrow}\omega=\mathfrak T(d_{\downarrow}\Omega).
\]
We have $D\Omega=d_{\downarrow}\Omega\in\mathscr U$ with $p=a-1$ by
Lemma~\ref{lem:interpolation-boundary}. When $G,Y,p$, and $f$ are fixed in \eqref{eq:ordinary-summands},
the external differential $d_{\rm out}$ agrees up to sign with the
differential of the dual augmented Orlik--Solomon complex of $N|(G\cap
O)$ with constant coefficients. If $G\cap O\ne\oo$, then $N|(G\cap O)$
has positive rank since $H$ is a flat, so this dual complex is exact. On
the other hand, when $G\cap O=\oo$, we have $G\le H$ and only row zero
occurs, subject to \eqref{eq:flat-support-bound}. Hence
\[
 H^i(\mathscr U,d_{\rm out})=0\quad(i>0),\qquad
 \ker(d_{\rm out}|_{i=0})=K^\circ .
\]
We add corrections from $\mathscr U$ to $\Omega$ one row at a time so as
to obtain a chain of total degree $s$ of the form
\begin{equation}\label{eq:lifted-chain}
      \Xi=\Omega+\sum_{i<\nu}\Xi_i,\qquad
      \Xi_i\in\mathscr U\text{ in row }i\text{ with }p<a,\qquad
      D\Xi=y\in K^\circ .
\end{equation}
If at some step the current boundary $b\in\mathscr U$ has highest
nonzero row $i>0$, then we see from row $i+1$ of $Db=0$ that $d_{\rm
out}b_i=0$. On each summand for $(G,Y,p,f)$ we can pick $\Xi_{i-1}$
satisfying $d_{\rm out}\Xi_{i-1}=-b_i$. When we add $\Xi_{i-1}$, row $i$
of the boundary cancels and row $i-1$ changes by $D_{\rm hor}\Xi_{i-1}$.
Throughout this process we keep $p<a$, since $d_{\rm out}$ preserves $p$
and $D_{\rm hor}$ never increases $p$. After $\nu$ steps, the boundary
$y$ lies in row zero and satisfies both $d_{\rm out}y=0$ and $D_{\rm
hor}y=0$, which means that $y$ is a cycle in $K^\circ$. When we apply
Lemma~\ref{lem:extension-chain-map} to $y-d_{\downarrow}\Omega=D\sum_{i<\nu}\Xi_i$, we
find
\begin{equation}\label{eq:boundary-comparison}
       y-C=D_K\mathfrak T\left(\sum_{i<\nu}\Xi_i\right)
                         \quad\text{in }K^{<}(M).
\end{equation}

Suppose now that we have $\sum_h L(\psi_h,\phi_h)=0$ in $B_d(M)$. From
\eqref{eq:connecting-isomorphism} we know that $C=d_{\downarrow}\omega$ is a boundary in
$K^{<}(M)$, and hence $y$ is a boundary in $K^{<}(M)$ by
\eqref{eq:boundary-comparison}. Since \eqref{eq:flat-homology-injection} is injective, we can choose a
chain $x\in K^\circ$ with $D_{\rm hor}x=y$. We have $d_{\rm out}x=0$ as
well, and from \eqref{eq:lifted-chain} we see that $\Xi-x$ is a cycle of total
degree $s$ in $\operatorname{Tot}$ whose component in row $\nu>0$ is
$\Omega$. By Theorem~\ref{thm:total-vanishing} we can find a chain $R$ of total
degree $s+1$ with $\Xi-x=DR$.

We now read off the relation on bases of $N$. For a basis $I$ of $N$,
consider the $(Y,p,f)=(H,a,j)$ component of $DR=\Xi-x$ in row $I$ and
map it to $B_j(H)$. Since $H$ is the top internal flat, $d_{\downarrow}$
has no component into $H$, while $d_{\uparrow}$ takes values in $\im
v^*$ and maps to zero in $B_j(H)$. Furthermore, since $V_I\cap V_H=0$,
for any proper subset $I'\subset I$ the projection from $I'$ to $I$
preserves all ranks and labels on $H$. Thus all higher maps $D_k$ with
$k>1$ are zero there, whereas at $k=1$ the normalized comparison is the
identity by Lemma~\ref{interval-comparison} and fiber restriction
carries the unit of $\IH(M/\cl_M(I'\cup H))^0$ to $1_M$.

Given a $(\nu-1)$-element independent subset $I'$ of $N$, let $b_{I'}\in
B_j(H)$ be the image in $B_j(H)$ of the $(H,a,j)$-component of $R$ in
row $I'$. When we map $DR=\Xi-x$ in row $I$ to $B_j(H)$, we find
\[
 \sum_h\phi_h(e_I)\,e_j(H)(\alpha_{\psi_h})(z_H-\ell_I(w))
     =(-1)^{a-j}\sum_{e\in I}\epsilon(I-e,I)\,b_{I-e}.
\]
Up to the sign $(-1)^{a-j}$, the right-hand side is a simplicial
coboundary, so it pairs to zero with every cycle $\eta\in Z$. Since the
top boundary on $\OS(N)$ is injective, we have $\sum_I\eta_I e_I=0$ in
$O_N$ for every cycle $\eta\in Z$, and hence the terms evaluated at
$z_H$ cancel. Moreover, $\ell_I(w)\in W$ for all bases $I$, and hence
\begin{equation}\label{eq:cycle-relations}
     \sum_h L(\psi_h,\phi_h)=0
       \quad\Longrightarrow\quad
     \sum_h \psi_h\big(U(\eta,\phi_h)\big)=0
                          \quad\text{for all }\eta\in Z .
\end{equation}

To deduce \eqref{eq:large-flat-bound} from \eqref{eq:cycle-relations}, we use a triangular
pairing between cycles of bases and functionals. Let $c=\beta(N)>0$. The
projected columns $(a_e\bmod W_0,b_e)$ span $(W/W_0)\oplus V_N$, and
since $m>0$ implies $W/W_0\ne0$, those projected columns cannot lie in
the graph of a linear map $V_N\to W/W_0$. By Lemma~\ref{triangular}
applied to the projected columns, we can choose cycles
$\eta_1,\ldots,\eta_c\in Z$ and functionals $\phi_1,\ldots,\phi_c\in
O_N^*$ such that the vectors $u_{ih}=U(\eta_i,\phi_h)\in W$ satisfy
\[
 u_{ih}\in W_0\quad(i<h),\qquad
 u_{ii}\notin W_0\quad(1\le i\le c).
\]
Choose a complement $A_h$ to $\ker\operatorname{ev}_{u_{hh}}$ in $A$ for
$1\le h<c$ and set $A_c=A$. We claim that the linear map
\[
   \bigoplus_{h=1}^c A_h\longrightarrow B_d(M),\qquad
             (\psi_h)_h\longmapsto\sum_{h=1}^c L(\psi_h,\phi_h)
\]
is injective. Suppose that $(\psi_h)_h$ lies in its kernel. If we apply
\eqref{eq:cycle-relations} with $\eta=\eta_i$, all terms with $h>i$ vanish since
$u_{ih}\in W_0$. We take $i=1,\ldots,c-1$ in turn to find
$\psi_i(u_{ii})=0$, and hence $\psi_i=0$ by the choice of $A_i$. Once we
have $\psi_1=\cdots=\psi_{c-1}=0$, we see from \eqref{eq:cycle-relations} that
$\psi_c$ is zero on $U(Z,\phi_c)$. Since $U(Z,\phi_c)$ contains
$u_{cc}\ne0$, we know from Corollary~\ref{spaninterpolation} that
$U(Z,\phi_c)=W$, and thus $\psi_c=0$ as well. Here $\dim A_h\ge k\ge1$
for $h<c$ while $\dim A_c=m$ and $\dim B_d(M)=q_d(M)$, and hence we
obtain \eqref{eq:large-flat-bound}.

When $j=0$, we have $B_0(H)=O_H$, and by Lemma~\ref{lem:normal-maps} any nonzero
normal map on $H$ is injective and $\dim\Nm(H)=\beta(M|H)$. Thus $W_0=0$
and $k=m=\beta(M|H)$, and \eqref{eq:large-flat-bound} becomes
$\varepsilon_d(M,z)\ge\beta(M|H)\beta(M/H)$.
\end{proof}

We now give a family of examples with equality in \eqref{eq:large-flat-bound}. For an
integer $h\ge3$, let $M$ be the parallel connection of an $h$-point line
$H$ and a triangle along a common point $p$, so that $M$ is a simple
connected matroid of rank three on $h+2$ points. Aside from $H$ and the
triangle, any other line of $M$ has two points and joins a point of
$H-p$ to one of the two remaining points of the triangle, giving
$2+2(h-1)$ lines in all. From the formula of Elias, Proudfoot, and
Wakefield~\cite[Proposition~2.12]{EPW} for $p_1(M)$ together with
\eqref{inversion} in rank three, we obtain
\[
 q_1(M)=p_1(M)=2h-(h+2)=h-2=\beta(M|H)\beta(M/H),
\]
since $M/H$ is a parallel pair with $\beta(M/H)=1$. Combining this
equality with \eqref{eq:large-flat-bound}, we see that $\varepsilon_1(M,z)=h-2$ for
all $z\notin V_H$. Thus every positive integer occurs as the common
value of the quantities in \eqref{eq:large-flat-bound}.

\subsection{The rank-four case and the induction}\label{rankfour}

In rank $n=4$ at degree $d=1$, the maximal connected flat $X$ avoiding
$z$ in Section~\ref{sec:maximal-connected-flats} may be a line of rank $t=2$. We cannot apply
Theorem~\ref{thm:maximal-flat-bound} when $t=2$ and $d=1$, since $j\ge t-d=1$ conflicts
with $2j<2$. Instead, we handle this case directly by comparing our
degree-one presentation \eqref{linearrel} of $B_1(M)$ with that of
$B_1(M/x)$ for a suitable point $x\in X$.

\begin{lemma}\label{lem:rank-four-positivity}
Suppose Theorem~\ref{direction} holds in rank three. In the notation of
Section~\ref{sec:maximal-connected-flats}, if $n=4$ and $t=2$, then $\varepsilon_1(M,z)>0$.
\end{lemma}

\begin{proof}
We work with the degree-one presentation \eqref{linearrel} for $M$ and
for $\si(M/x)$. Since $U\ne0$ and the connected line $X$ has at least
three points, we can pick a point $x\in X$ with $U\not\subseteq V_x$.
Then $U$ has nonzero image modulo $V_x$, which means that the point
$X/x$ of $M/x$ lies in the span of the columns outside $X/x$ and cannot
be a connected component of $M/x$. If $M/x$ were disconnected, at least
two of its components would remain nonempty after we contract $X/x$,
contradicting the fact that $N$ is connected. Thus $M/x$ is connected.

Given $a=(a_p)_p$ in the codomain of $\mathscr R_M$ and a line $J$ of
$M$ through $x$, set
\begin{equation}\label{lineres}
       (L_xa)_{J/x}=\frac{1}{|J|-1}\sum_{p\in J}\Delta_{J/p}a_p
                              -\Delta_{J/x}a_x\in O_{M/J},
\end{equation}
where $|J|-1$ is invertible in $\kk$ since $\kk$ has characteristic
zero. The points of $\si(M/x)$ are the contractions $J/x$ as $J$ runs
over the lines of $M$ containing $x$. To show that $L_x$ induces a map
on the cokernels in \eqref{linearrel}, we check that $L_x\mathscr
R_M=\mathscr R_{M/x}S_x$, where $(S_x b)_{K/x}=\Delta_x b_K$ for each
hyperplane $K$ of $M$ containing $x$.

Let $J$ be a line containing $x$, and let $K$ be a hyperplane of $M$. If
$K\cap J=\oo$, then $\Delta_{J/p}\pi_{K,p}b_K=0$ for all $p\in J$, while
if $J\subseteq K$, then $b_K$ does not appear in the $p$-component of
$\mathscr R_M b$ for any point $p\in J$. In the remaining case we have
$K\cap J=\{y\}$ for a single point $y\in J$. For any point $p\in J-y$ we
have
\[
     \Delta_{J/p}\pi_{K,p}b_K
           =\pi_{K/y,J/y}\Delta_y b_K
\]
with $\pi_{K/y,J/y}$ taken in $M/y$, since both maps are zero on
monomials not containing $y$ and move $y$ to the front before projecting
the remaining elements modulo $J$. If $y\ne x$, all $|J|-1$ points $p\in
J-y$ contribute the same term in \eqref{lineres}, and their average
cancels $\Delta_{J/x}\pi_{K,x}b_K$. On the other hand, when $y=x$, the
subtracted term at $x$ is zero and the average over $p\in J-x$ equals
$\pi_{K/x,J/x}\Delta_x b_K$. Summing over all hyperplanes $K$, we find
$L_x\mathscr R_M=\mathscr R_{M/x}S_x$.

Since $z\notin V_x$, we may apply Theorem~\ref{direction} in rank three
to $M/x$ and $z\bmod V_x$ to find a line $L$ containing $x$ and a normal
map $\gamma\in\Nm(M/L)$ such that $\gamma(z\bmod V_L)$ in the single
summand $L/x$ represents a nonzero class in $B_1(M/x)$. We claim that
there is a point $p\in L-x$ such that $L/p$ is not a coloop of
$\si(M/p)$. Since $M$ is connected, we have $U_L=V_L\cap
V_{E(M)-L}\ne0$. When $|L|\ge3$, there are at least two points in $L-x$
and we can pick $p\in L-x$ with $U_L\not\subseteq V_p$, whereas when
$L=\{x,p\}$ we have $V_x\subseteq V_{E(M)-L}+V_p$ since $x$ is not a
coloop of $M$. In both cases $V_L/V_p$ lies in the span of the other
columns of $M/p$, so $L/p$ is not a coloop of $\si(M/p)$.

Applying \eqref{normaldel} to $\si(M/p)$, we obtain a normal map
$\alpha\in\Nm(M/p)$ with $\Delta_{L/p}\alpha=\gamma$. Let $w$ be the
element in the codomain of \eqref{linearrel} that has $\alpha(z\bmod
V_p)$ in component $p$ and $0$ in all other components. Since $L$ is the
only line containing both $x$ and $p$, the image $L_x(w)$ is supported
in component $L/x$ with value $\gamma(z\bmod V_L)/(|L|-1)$. From
$L_x(\im\mathscr R_M)\subseteq\im\mathscr R_{M/x}$ we conclude that $w$
represents a nonzero class in $B_1(M)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{direction}]
We argue by induction on the rank $n=2d+s$, where $s\ge1$ and $a=d+s$.
At $d=0$ we have $\varepsilon_0(M,z)=\beta(M)>0$ by Lemma~\ref{lem:normal-maps}
since $M$ is connected. Assume now that $d>0$. By Lemma~\ref{lem:complement-independence},
we can use the same complements on the common lattice of flats of $M$
and $\si(M)$, and then $\varepsilon_d(M,z)$ in \eqref{evaluation} is
unchanged since all column spans and Orlik--Solomon maps coincide. Hence
we may assume that $M$ is simple, while still keeping all labels when we
contract.

Let $X$ be a maximal connected flat avoiding $z$ as in
Section~\ref{sec:maximal-connected-flats}. Since $X$ and $N=M/X$ are both connected and of rank
less than $n$, we may apply the induction hypothesis to $X$ at $u\in U$
and to $N$ at $\bar z\ne0$.

If $t=r(X)\le d$, we apply Theorem~\ref{thm:maximal-flat-bound} with $j=0$ and $b=d-t$,
where $r(N)=2b+s+t$, obtaining
\[
   \varepsilon_d(M,z)\ge
       \dim C(X,U)\,\varepsilon_{d-t}(N,\bar z)>0.
\]
When $t\ge a$, we set $j=t-a$, so that $0\le j<d$ and $t-2j=n-t+s>0$,
and apply Theorem~\ref{thm:large-flat-bound} with $H=X$. Since the evaluations
restricted to $U$ span a space of dimension at least
$\varepsilon_j(X,u)>0$, we see from \eqref{eq:large-flat-bound} that
$\varepsilon_d(M,z)>0$.

When $s=1$, there is no integer $t$ with $d<t<a$. Suppose next that
$s\ge3$ and $d<t<a$. Then
\[
 \left\lfloor\frac{t-1}{2}\right\rfloor+
 \left\lfloor\frac{n-t-1}{2}\right\rfloor
          \ge\left\lfloor\frac{n-3}{2}\right\rfloor\ge d,
\]
and hence we can write $d=j+\ell$ with integers $j,\ell\ge0$ satisfying
$2j<t$ and $2\ell<n-t$. The hypothesis of Theorem~\ref{thm:split-product} holds by
the maximality of $X$, and both factors on the right-hand side of
\eqref{eq:split-product-bound} are positive by the induction hypothesis.

Finally, suppose that $s=2$ and $t=d+1=n-t$. If $d\ge2$, then $t>2$ and
we apply Theorem~\ref{thm:maximal-flat-bound} with $j=1$ and $b=0$ to obtain
$\varepsilon_d(M,z)\ge\widetilde\sigma_1(X,u)\beta(N)>0$, whereas if
$d=1$, then $\varepsilon_1(M,z)>0$ by Lemma~\ref{lem:rank-four-positivity}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{charzero}]
Set $d=\lfloor(r(M)-1)/2\rfloor$, and choose a nonzero vector $z$ in the
column span of a representation of $M$ in characteristic zero. By
\eqref{evaluation} and Theorem~\ref{direction}, we have
$q_d(M)\ge\varepsilon_d(M,z)>0$. Together with the upper bound on the
degree and Theorem~\ref{support}, this inequality shows that $\deg
P_M(t)=\deg Q_M(t)=d$.
\end{proof}

Theorem~\ref{charzero} also determines the admissible flags and the
common degree $d(M)$ for disconnected matroids representable in
characteristic zero. Both $d(M)$ and $\lambda(M)$ depend only on the
ranks of the connected components.

\begin{corollary}\label{components}
Let $M$ be a loopless matroid of rank $r$ representable over a field of
characteristic zero. A flag of $M$ is admissible if and only if each
successive minor is connected and of odd rank. If $M$ has $o$ connected
components of odd rank and $e$ of even rank, then
\[
 d(M)=\sum_{C\in\pi_0(M)}\left\lfloor\frac{r(C)-1}{2}\right\rfloor
     =\frac{r-o-2e}{2},\qquad \lambda(M)=o+2e,
\]
where $\pi_0(M)$ is the set of connected components of $M$.
\end{corollary}

\begin{proof}
Since $P_N(t)$ is multiplicative across direct
sums~\cite[Proposition~2.7]{EPW}, we have $\deg
P_N(t)=\sum_{C\in\pi_0(N)}\deg P_C(t)$ for any loopless minor $N$ of
$M$. If $N$ is disconnected and has odd rank, we see by summing the
upper bounds on $\deg P_C(t)$ over its components that $\deg P_N(t)\le
(r(N)-2)/2<(r(N)-1)/2$. Conversely, any connected minor of odd rank is
representable over the same field and is non-degenerate by
Theorem~\ref{charzero}, which proves the characterization of admissible
flags. Applying Theorems~\ref{support} and~\ref{charzero} on each
connected component of $M$, we obtain the expression for $d(M)$, and
$\lambda(M)=r-2d(M)$ follows from Theorem~\ref{flagchar}.
\end{proof}

\subsection{The coefficients of \texorpdfstring{$D_e(M;t)$}{the polynomial with a distinguished element}}\label{pointsection}

The term for $X=E$ in \eqref{pointed} is $D_e(M;t)$, and in odd rank $r$
all other terms have degree smaller than $(r-1)/2$. We now show that
$d_j(M,e)=[t^j]D_e(M;t)$ is the rank of the restriction to $B_j(M)^*$ of
a natural quotient map on $E_j(M)$. When $M$ is represented in
characteristic zero, this rank also equals the rank of evaluation at a
column representing $e$.

\begin{theorem}\label{pointrank}
Let $M$ be a loopless matroid with a distinguished point $e$, and let
$0\le 2j<r(M)$. Then
\begin{equation}\label{pointrankeq}
 d_j(M,e)=\rk\left[B_j(M)^*\lhook\joinrel\longrightarrow E_j(M)
      \longrightarrow
      E_j(M)\Big/\sum_{e\le H\lessdot M}\dhat_{H,M}E_j(H)\right].
\end{equation}
For any representation of $M$ in characteristic zero we have
\[
           d_j(M,e)=\widetilde\sigma_j(M,e)=\varepsilon_j(M,e),
\]
where in the evaluations $e$ denotes any column at the given point. In
particular, if $M$ is connected and representable in characteristic
zero, then $d_j(M,e)>0$.
\end{theorem}

\begin{proof}
Let $Y\ge e$ be a flat of $M$. On the interval $[e,Y]$, the operator $v$
from Theorem~\ref{thm:adjoint-maps} has components going to lower covers that do
not contain $e$, and for each flat $X\in[e,Y]$ we cut out the kernel of
those components by setting
\[
 \alpha_X=(v_{X,L})_{\substack{L\lessdot X\\ e\not\le L}},\qquad
 R_f(X)=\ker\left[E_f(X)\xrightarrow{\alpha_X}
       \bigoplus_{\substack{L\lessdot X\\ e\not\le L}}E_{f-1}(L)\right].
\]
When we list the flats of $Y$ containing $e$ before those omitting $e$,
let $v_+,v_-$ and $\dhat_+,\dhat_-$ denote the two diagonal blocks of
$v$ and $\dhat$. In this ordering the off-diagonal block of $\dhat$ goes
from flats omitting $e$ to flats containing $e$. A flat $L$ omitting $e$
has $L\vee e$ as its unique upper cover containing $e$, and hence
$\alpha=\bigoplus_{e\le X\le Y}\alpha_X$ is the entire off-diagonal
block of $v$ from flats in $[e,Y]$ to flats outside $[e,Y]$. In $v^2=0$
and in \eqref{eq:cover-relations}, where $\dhat v-v\dhat$ preserves the upper flat,
the blocks from flats containing $e$ to flats omitting $e$ give
\[
                \alpha v_+=-v_-\alpha,\qquad
                \alpha\dhat_+=\dhat_-\alpha .
\]
Thus $v_+$ and $\dhat_+$ preserve the direct sum of the spaces $R_f(X)$.

We show first that $\alpha_X$ is surjective for all $X\ge e$. Under the
adjunction between $v$ and $\dhat$, surjectivity of $\alpha_X$ amounts
to injectivity of the sum of $\dhat_{L,X}$ on $E_p(L)$ over all lower
covers $L\lessdot X$ with $e\not\le L$, where $p=r_X-f$. For a fixed
flat $G\le L$, when we pass to the dual on the Orlik--Solomon factor,
this sum agrees up to sign with the boundary on $O_{X/G}$ followed by
projection onto the hyperplanes of $X/G$ omitting $e$. Pick a label $x$
representing $e$. Then $z\mapsto e_x\wedge z$ is a right inverse to this
projected boundary map, since the second term in $\partial(e_x\wedge
z)=z-e_x\wedge\partial z$ lies on hyperplanes containing $e$, and hence
$\alpha_X$ is surjective.

Fix an integer $f$, and consider the cochain complexes $U_f$ and $V_f$
with differentials $\dhat_+$ and $\dhat_-$, placed in cohomological
degree $r_X$. Since $\alpha_X$ is surjective for every flat $X\in[e,Y]$,
we have a short exact sequence of cochain complexes
\[
                 0\longrightarrow R_f\longrightarrow U_f
                    \xrightarrow{\alpha} V_{f-1}^+
                    \longrightarrow0,
\]
where $V_{f-1}^+$ has the differential of $V_{f-1}$ and its summand at
$L$ lies in degree $r_L+1$. We verify that both $U_f$ and $V_{f-1}^+$
have cohomology concentrated in top degree $r_Y$. Decompose both
complexes according to the lower flat $G$, and suppose first that $e\le
G$. Then only $U_f$ can have a nonzero summand for $G$, and when $G<Y$
that summand is exact in degrees less than $r_Y$ since the augmented
Orlik--Solomon complex of $Y/G$ is exact. Suppose next that $e\not\le
G$, and set $B=Y/G$ with $n=r(B)>0$. The summands of $\OS(B)$ for flats
not containing $e$ form the subcomplex $C_\bullet(B,R)$ of
Lemma~\ref{os-projection} for the quotient matroid $R$ with rank
function $r_R(I)=r_B(I\cup e)-1$, where all labels of $e$ are kept as
loops. By Lemma~\ref{os-projection}, the homology of $C_\bullet(B,R)$ is
concentrated in degree $n-1$. The quotient complex on flats containing
$e$ has homology concentrated in degree $n$ since the full augmented
Orlik--Solomon complex of $B$ is exact. Dualizing and taking into
account the shifted degree $r_L+1$ on flats not containing $e$, we see
that both $U_f$ and $V_{f-1}^+$ have zero cohomology in degrees less
than $r_Y$.

By the long exact cohomology sequence, we have $H^i(R_f)=0$ for all
$i<r_Y$, while in degree $r_Y$ the induced map
\begin{equation}\label{inclpoint}
 R_f(Y)\Big/\sum_{e\le H\lessdot Y}\dhat R_f(H)
 \ \longrightarrow\
 E_f(Y)\Big/\sum_{e\le H\lessdot Y}\dhat E_f(H)
\end{equation}
is injective. Every $v$-cycle in $\bigoplus_{e\le H\lessdot Y}
R_{f-1}(H)$ becomes a $v$-cycle in $\bigoplus_{H\lessdot Y}E_{f-1}(H)$
when we set its components on hyperplanes not containing $e$ to zero.
When $1\le f\le r_Y$, we can lift it to $E_f(Y)$ by \eqref{eq:exact-sequence-v}, and
any lift belongs to $R_f(Y)$ since all of its $v$-components outside
$[e,Y]$ are zero.

For any flat $X\ge e$, pick a complement $S_j^e(X)$ in
$\ker(v|_{E_j(X)})\subseteq R_j(X)$ to its intersection with $\sum_{e\le
H\lessdot X}\dhat R_j(H)$, where we fix $v$ and $\dhat$ on all
contractions $M/X$ before restricting them to lower intervals. We show
by induction on $r_Y$ that there are isomorphisms
\begin{equation}\label{splitpoint}
  R_f(Y)\simeq\bigoplus_{\substack{e\le X\le Y\\ j\ge0}}
                  S_j^e(X)\otimes E_{f-j}(Y/X)
\end{equation}
under which $v_+$ and $\dhat_+$ correspond to $v$ and $\dhat$ acting on
the second tensor factor on the right-hand side.

The empty flat is the only lower cover of $e$ at $Y=e$, and hence
$R_f(e)=\ker(v|_{E_f(e)})=S_f^e(e)$. Assume now that $Y>e$, and let $T$
denote the system on $[e,Y]$ obtained when we omit the summands with
$X=Y$ on the right-hand side of \eqref{splitpoint}. Write $I_T\subseteq
T_f(Y)$ and $I_R\subseteq R_f(Y)$ for the sums of the incoming images of
$\dhat$ at $Y$. The isomorphisms already constructed on $[e,Y)$ induce
an isomorphism $\varphi\colon I_T\to I_R$ since both systems are exact
in degrees less than $r_Y$. To see that $\varphi$ commutes with $v$,
take any two-step composition from degree $f$ at a cover $H\lessdot Y$
containing $e$, through $Y$, to degree $f-1$ at a cover $H'\lessdot Y$
containing $e$. When $H\ne H'$, the first relation in \eqref{eq:cover-relations}
expresses this composition in terms of maps on the proper intervals
$[e,H]$ and $[e,H']$ through common lower covers of $H$ and $H'$, where
$\varphi$ commutes with both operators by the induction hypothesis. Both
compositions vanish when $H=H'$ by the second relation in \eqref{eq:cover-relations}.

We extend $\varphi$ to a map $T_f(Y)\to R_f(Y)$ commuting with $v$ by
choosing a complement to $I_T$ in $T_f(Y)$. On each basis vector of this
complement, we apply $v$ in $T$, carry the resulting cycle to $R$ on the
lower covers containing $e$, and lift it to $R_f(Y)$ via \eqref{eq:exact-sequence-v}.
The resulting map commutes with $v$ and is injective on $I_T$ as well as
on all lower covers, and hence it is injective on $T_f(Y)$ once we check
that $\ker(v|_{T_f(Y)})\subseteq I_T$. Every summand $S_j^e(X)\otimes
E_l(Y/X)$ of $T_f(Y)$ has $n=r(Y/X)>0$ and $l=f-j$. If $2l\ge n$, we see
from \eqref{eq:exact-sequence-v} that $\ker(v|_{E_l(Y/X)})=0$. Otherwise $2l<n$, in
which case $A_{l,Y/X}=0$, and hence any coordinate of $E_l(Y/X)$ is
indexed by a proper flat of $Y/X$ and lies in the incoming image of
$\dhat$ since the augmented Orlik--Solomon complexes are exact.
Consequently $\ker(v|_{T_f(Y)})\subseteq I_T$, and $T_f(Y)\to R_f(Y)$ is
injective.

In the other direction, for $u\in R_f(Y)$ we transport $vu$ to $T$ on
the lower covers containing $e$ and lift it to $T_f(Y)$ via
\eqref{eq:exact-sequence-v} on the intervals $[X,Y]$ with $e\le X<Y$. Its image in
$R_f(Y)$ differs from $u$ by a vector in $\ker(v|_{E_f(Y)})$, and hence
$R_f(Y)$ is spanned by the image of $T_f(Y)$ and $\ker(v|_{E_f(Y)})$.
Their intersection equals $I_R\cap\ker(v|_{E_f(Y)})$ since
$\ker(v|_{T_f(Y)})\subseteq I_T$, and $S_f^e(Y)$ is a complement to that
intersection. When we adjoin $S_f^e(Y)\otimes E_0(Y/Y)$, we obtain
\eqref{splitpoint} at $Y$.

Restricting \eqref{splitpoint} to $\ker v$ and using \eqref{eq:exact-sequence-v}, we
see that the generating functions in $t^f$ satisfy
\[
 Q_Y(t)=\sum_{e\le X\le Y}
          \left(\sum_j\dim S_j^e(X)t^j\right)Q_{Y/X}(t).
\]
When we compare this identity with \eqref{pointed} by induction on $r_Y$
starting at $Y=e$, we find $\dim S_j^e(Y)=d_j(Y,e)$ for all flats $Y\ge
e$. At $Y=M$ we have $B_j(M)^*=\ker(v|_{E_j(M)})$. The image of the
composite in \eqref{pointrankeq} is isomorphic to $S_j^e(M)$ since
\eqref{inclpoint} is injective, and \eqref{pointrankeq} follows.

Now assume that $M$ is represented over $\kk$, and let $z\in V_M$ be a
column representing $e$, with image $z_G$ in $V_M/V_G$. Since $\dhat$
acts on the Orlik--Solomon factor as the signed coboundary, the dual of
the quotient in \eqref{pointrankeq} decomposes over proper flats $G<M$
as the direct sum of $A_{j,G}^*\otimes C(M/G,z_G)$, where $G<M$ since
$2j<r(M)$. When $e\le G$ we have $z_G=0$, which lies in the span of
every hyperplane of $M/G$, so $C(M/G,z_G)=0$ since the top boundary is
injective. If instead $e\not\le G$, set $B=M/G$ and $\bar e=(G\vee
e)/G$. A flat of $B$ contains $z_G$ in its span if and only if it
contains $\bar e$, so $C(B,z_G)$ is the top homology of the quotient of
$\OS(B)$ on flats containing $\bar e$ from the proof of
\eqref{inclpoint}, and \eqref{beta} gives
\[
 \dim C(B,z_G)=(-1)^{r(B)}\!\sum_{H\ge\bar e}\mu_B(\oo,H)=\beta(B).
\]
By Lemma~\ref{lem:normal-maps}, the map $\gamma\mapsto\gamma(z_G)$ embeds
$\Nm(B)$ into $C(B,z_G)$, and since $\dim\Nm(B)=\beta(B)$ we obtain
$W_G(M,z)=C_G(M,z)$ for all $G<M$. When we dualize the composite in
\eqref{pointrankeq}, we recover \eqref{evaluation}, so
$d_j(M,e)=\widetilde\sigma_j(M,z)=\varepsilon_j(M,z)$. If $M$ is also
connected, we obtain $d_j(M,e)=\varepsilon_j(M,z)>0$ from
Theorem~\ref{direction}.
\end{proof}

\subsection{Strict product inequalities}

Given a flat $F$ of $M$ and $A=P$ or $A=Q$, write
\[
            G_A(M,F)=A_M(t)-A_{M|F}(t)A_{M/F}(t).
\]
Suppose that $M$ is connected and $F$ is a nonempty proper flat. We
first choose a flat $H\ge F$ for which $M/H$ is connected and
$G_A(M,F)\succeq G_A(M,H)$. The following lemma lets us contract points
of $H$ successively while preserving connectedness.

\begin{lemma}\label{connectedpoint}
Let $M$ be a connected matroid of rank at least two, and let $X<H$ be
flats such that $H=E$ or $M/H$ is connected. There is a point $p$ in
$H-X$ for which $M/p$ is connected.
\end{lemma}

\begin{proof}
Passing to the simplification of $M$, we keep all remaining labels when
we contract and identify connected components with their ground sets.
Suppose for a contradiction that $M/e$ is disconnected for every point
$e\in H-X$. When $H<E$, we obtain the connected matroid $M/H$ from $M/e$
by contracting $H/e$. Under contraction by $H/e$, distinct components of
$M/e$ cannot merge and all labels outside $H$ are preserved, which
implies that at most one component of $M/e$ can meet $E-H$. The same
conclusion is immediate when $H=E$. Thus, for any point $e\in H-X$,
there is at least one component of $M/e$ contained in $H$. Over all
points $e\in H-X$ and all components $C$ of $M/e$ with $C\subseteq H$,
choose a pair $(e,C)$ for which $|C|$ is minimal.

Note that any component $B$ of $M/e$ spans $e$ in $M$, for otherwise we
would have $r_M(B)=r_{M/e}(B)$ and hence $r_M(B)+r_M(E-B)=r(M)$,
contradicting the connectivity of $M$. Thus $e$ is not a coloop of
$M|(B+e)$, and since $(M|(B+e))/e=B$ is connected, $M|(B+e)$ is
connected too. Furthermore, the union $(E-e)-C$ of all components $B\ne
C$ is a flat of $M/e$, and hence $E-C$ is a flat of $M$ containing $e$.
The connected sets $B+e$ for $B\ne C$ all meet at $e$, and hence the
flat $E-C$ is connected in $M$.

Next, $C$ spans $e$ in $M$ whereas $e\notin X$, which means that
$C\not\subseteq X$ and we may pick a point $p\in C-X$. Since $E-C$ is a
flat of $M$ not containing $p$, no subset of $E-C$ spans $p$ in $M$, and
hence $(M/p)|(E-C)=M|(E-C)$. It follows that $E-C$ stays connected in
$M/p$ and lies in a single component of $M/p$. By assumption $M/p$ is
disconnected, and hence any other component of $M/p$ is contained in
$C-p\subseteq H$, contradicting the minimality of $|C|$.
\end{proof}

Set $L(M)=\st\IH(M)$ and $L_j(M)=L(M)^j$. For a flat $X$ of $M$, let
$K_X(M)$ be the kernel of the map $L(M)\to L(M/X)$ induced by
$\rho_X^\oo$. Since $\rho_X^\oo$ is surjective and maps the sum of the
images of the point operators onto the corresponding sum in $M/X$, the
map $L(M)\to L(M/X)$ is surjective and $K_X(M)$ is the image in $L(M)$
of $\ker\rho_X^\oo=\ker y_X$. In the coordinates \eqref{coords}, the
subspace $\ker y_X$ is spanned by the summands at flats not containing
$X$, and hence for any two flats $X$ and $Y$ we have
\begin{equation}\label{sumkernels}
                 K_X(M)+K_Y(M)=K_{X\vee Y}(M).
\end{equation}
Thus two classes in $L(M/X)$ and $L(M/Y)$ have a common lift in $L(M)$
whenever they have the same image in $L(M/(X\vee Y))$. Indeed, the
difference of any two lifts in $L(M)$ lies in $K_{X\vee Y}(M)$, and we
can decompose it via \eqref{sumkernels} to modify the two lifts until
they agree.

Let $M$ be a connected matroid of rank $r$, let $j$ be an integer with
$0<2j<r$, and define
\[
 m_j(M)=\min\{p_j(M/Y):Y\in\LL(M),\
                M/Y\text{ connected},\ r(M/Y)=2j+1\}.
\]
If we apply Lemma~\ref{connectedpoint} repeatedly with $H=E$, we find
such a flat $Y$, taking $Y=\oo$ when $r=2j+1$. Given any point $p$ of
$M$, we can ensure $p\not\le Y$ as well by setting $X$ at each step
equal to the closure of $p$ in the current contraction and choosing the
next point outside $X$. When $p\not\le Y$, the contraction $M/(Y\vee p)$
has rank $2j$, which implies that its stalk vanishes in degree $j$ and
$K_{Y\vee p}(M)^j=L_j(M)$. By \eqref{sumkernels}, the subspace
$K_p(M)^j$ maps onto $L_j(M)/K_Y(M)^j\simeq L_j(M/Y)$, giving
\begin{equation}\label{pointdrop}
               p_j(M)-p_j(M/p)\ge m_j(M).
\end{equation}

\begin{theorem}\label{strict}
Let $M$ be a connected loopless matroid of rank $r$, and let $F$ be a
nonempty proper flat of $M$. Write
\[
                h=r-\min_{C\in\pi_0(M/F)}r(C).
\]
For $0<2j<r$ we have
\[
       [t^j]G_P(M,F)\ge\min\{h,r-2j\}\,m_j(M).
\]
In degree zero we have $[t^0]G_Q(M,F)\ge h$. If $M$ is representable in
characteristic zero, then
\begin{equation}\label{strictineq}
       [t^j]G_A(M,F)\ge\min\{h,r-2j\}\qquad(A=P,Q,\ 0<2j<r).
\end{equation}
\end{theorem}

\begin{proof}
Pick a connected component $C$ of $M/F$ of minimal rank, and write
$H=E-E(C)$. Then $H$ is a flat of rank $h$ containing $F$ with $M/H=C$.
Since $M/F=(H/F)\oplus C$, when we apply Theorem~\ref{product} to $M|H$
at $F$ we obtain $G_A(M,F)\succeq G_A(M,H)$, and thus we need only prove
the inequalities for $H$.

Fix $j$ with $0<2j<r$, and set $s=r-2j$. We treat $A=P$ first. Applying
Lemma~\ref{connectedpoint} repeatedly inside $H$, we find a flat $Y\le
H$ of rank $\min\{h,s\}-1$ such that $M/Y$ is connected, since at all
steps the further contraction by the image of $H$ is the connected
matroid $M/H$. Applying Lemma~\ref{connectedpoint} once more in $M$ with
$X=Y$, we obtain a point $p\in H-Y$ for which $M/p$ is connected.

Let $B=M|H$. In the proof of Theorem~\ref{surjection}, we constructed a
right inverse
\[
              \sigma\colon L(B)\otimes L(C)\longrightarrow L(M)
\]
to the surjection onto $L(B)\otimes L(C)$ from a module homomorphism
that commutes with $y_Z$ for all flats $Z\le H$. Since $K_Z$ is the
image of $\ker y_Z$ in the stalk, we have $\sigma(K_Z(B)\otimes
L(C))\subseteq K_Z(M)$ for all $Z\le H$. Next we show that
\[
           (K_p(B)\otimes L(C))^j\subseteq(K_Y(B)\otimes L(C))^j.
\]
If $s\le h$, then $B/Y$ and $C$ both have positive rank and
$r(B/Y)+r(C)=2j+1$, and by the degree bound on stalks we have
$(L(B/Y)\otimes L(C))^j=0$ and $(K_Y(B)\otimes L(C))^j=(L(B)\otimes
L(C))^j$. On the other hand, when $h\le s$, the contraction $B/Y$ has
rank one, which means that $K_Y(B)$ contains all components of $L(B)$ in
positive degrees while $K_p(B)^0=0$.

Hence $\sigma$ embeds $(K_p(B)\otimes L(C))^j$ into $K_p(M)^j\cap
K_Y(M)^j$. Comparing dimensions and applying \eqref{sumkernels} together
with \eqref{pointdrop}, we find
\[
\begin{aligned}
 \relax [t^j]\bigl(G_P(M,H)-G_P(M/p,H/p)\bigr)
   &=\dim K_p(M)^j-\dim(K_p(B)\otimes L(C))^j\\
   &\ge\dim K_p(M)^j-\dim(K_p(M)^j\cap K_Y(M)^j)\\
   &=p_j(M/Y)-p_j(M/(Y\vee p))\\
   &\ge m_j(M/Y)\ge m_j(M),
\end{aligned}
\]
since any contraction of $M/Y$ is also a contraction of $M$. If
$\min\{h,s\}=1$, we have $G_P(M/p,H/p)\succeq0$ by
Theorem~\ref{product}. When $\min\{h,s\}\ge2$, on $(M/p,H/p)$ both $h$
and $s$ decrease by $1$ while $m_j(M/p)\ge m_j(M)$, so the inequality
for $G_P$ follows by induction. If $M$ is representable in
characteristic zero, we have $m_j(M)\ge1$ by Theorem~\ref{charzero}.

Take $A=Q$ instead. We pick a point $p$ of $H$ for which $M/p$ is
connected, and we order $E(M)$ so that the elements of $p$ come first,
those of $H\setminus p$ come second, and those of $E-H$ come last. Among
the flags in Theorem~\ref{flagexp} that omit $H$, the flag $\oo<E$ of
length one contributes $D_p(M;t)$. Those flags omitting $H$ whose first
nonempty flat is $F_1=p$ contribute $G_Q(M/p,H/p)$ when $p<H$ since
$D_p(M|p;t)=1$, while for $p=H$ no flag omitting $H$ can have $F_1=p$.
Thus we have
\[
            G_Q(M,H)\succeq D_p(M;t)+G_Q(M/p,H/p),
\]
where the second term on the right is zero when $H=p$. Just before each
of the $h$ contractions, the matroid we contract is connected and has
rank at least $r(C)+1\ge2$. By \eqref{beta}, the polynomial $D_p$ at
each step has a positive integer constant term, and hence
$[t^0]G_Q(M,H)\ge h$. If $M$ is representable in characteristic zero, we
have $d_j(M,p)>0$ whenever $r>2j$ by Theorem~\ref{pointrank}, and hence
each of the $\min\{h,r-2j\}$ steps where the rank is greater than $2j$
contributes at least $1$ to $[t^j]G_Q(M,H)$.
\end{proof}

\begin{corollary}\label{strictcases}
Let $M$ be a loopless matroid representable in characteristic zero. If
$M$ is connected and of rank $r$, then
\[
                      p_j(M)\ge r-2j,\qquad q_j(M)\ge r-2j\qquad(0<2j<r).
\]
For a possibly disconnected matroid $M$ and a flat $F$, the equality
$P_M(t)=P_{M|F}(t)P_{M/F}(t)$ holds if and only if $F$ meets each
component of rank at least three either in the whole component or in the
empty set. Otherwise $G_P(M,F)$ has positive coefficients in degrees $1$
through $d(M)$. If $F$ is not a union of components, then $G_Q(M,F)$ has
positive coefficients in degrees $0$ through $d(M)$.
\end{corollary}

\begin{proof}
When $M$ is connected and of rank $r\ge3$ and $F$ is a hyperplane, we
have $h=r-1$, and the bounds on $p_j(M)$ and $q_j(M)$ follow directly
from \eqref{strictineq}. Suppose now that $M$ is an arbitrary loopless
matroid representable in characteristic zero, and assume first that $F$
meets some connected component $C$ of $M$ in a nonempty proper flat
$F\cap E(C)$. Since $P_M(t)$ and $Q_M(t)$ are multiplicative across
connected components, we see from Theorem~\ref{product} that
\[
       G_A(M,F)\succeq G_A(C,F\cap E(C))
                    \prod_{C'\ne C} A_{C'}(t).
\]
When $A=Q$, we know from Theorem~\ref{strict} that $G_Q(C,F\cap E(C))$
has positive coefficients in degrees $0$ through $d(C)$, and from
Theorem~\ref{support} that the factors $Q_{C'}(t)$ have positive
coefficients in degrees $0$ through $d(C')$. The product on the right
has positive coefficients in degrees $0$ through $d(M)$ since
$d(M)=d(C)+\sum_{C'\ne C}d(C')$. When $A=P$ and $r(C)\ge3$, we see in
the same way from Theorem~\ref{strict} that $G_P(C,F\cap E(C))$ has
positive coefficients in degrees $1$ through $d(C)$. By
Theorem~\ref{support}, the product of this difference with $\prod_{C'\ne
C} P_{C'}(t)$ has positive coefficients in degrees $1$ through $d(M)$.
Conversely, suppose that for every component $C$ of rank at least three
we have either $F\cap E(C)=\oo$ or $F\cap E(C)=E(C)$. Since $P_N(t)=1$
whenever $r(N)\le2$, we have $P_C(t)=P_{C|(F\cap E(C))}(t)P_{C/(F\cap
E(C))}(t)$ for all components $C$, and when we multiply over all
components we obtain $P_M(t)=P_{M|F}(t)P_{M/F}(t)$.
\end{proof}

\section{Simultaneous contractions and non-degeneracy}\label{jointsec}

Let $B$ be a simple matroid and let $b\ge0$ be an integer. At any single
point $x$ of $B$, the restriction map from $L_b(B)$ to $L_b(B/x)$ is
surjective, and we see from \eqref{sumkernels} that two classes in
$L_b(B/x)$ and $L_b(B/x')$ admit a common lift in $L_b(B)$ if and only
if they have the same image in $L_b(B/(x\vee x'))$.

For three or more points, pairwise agreement on joins is no longer
enough to guarantee a common lift to $L_b(B)$. When $r(B)=2b+2$ with
$b>0$, every line $Y$ of $B$ has contraction $B/Y$ of rank $2b$ with
$L_b(B/Y)=0$. Two classes at distinct points then agree automatically on
the line joining them, even when simultaneous restriction from $L_b(B)$
fails to be surjective. Given a simple matroid $M$ of odd rank $2d+1$
and an element $e$ of $M$ that is not a coloop, write $B=\si(M/e)$. In
this section we bound $p_d(M)=[t^d]P_M(t)$ from the cokernel of
simultaneous restriction at the points of $B$ coming from two-point
lines of $M$ through $e$, and in Section~\ref{pairsection} we express
the dimension of this cokernel via differences on fibers over pairs of
points.

\subsection{Restriction to several points}

When we restrict simultaneously to a set of points, we collect the
images in the direct sum of the stalks and pass to the cokernel. Let $B$
be a simple matroid, let $T$ be a set of points of $B$, and let $b\ge0$
be an integer. We set
\begin{equation}\label{jointcok}
 C_T^b(B)=\operatorname{coker}\left(
     L_b(B)\xrightarrow{\,(\rho_x)_{x\in T}\,}
                    \bigoplus_{x\in T} L_b(B/x)\right),
\end{equation}
where $\rho_x$ denotes both the restriction map on fibers and the
induced map on stalks.

\begin{proposition}\label{twopoints}
Let $M$ be a simple matroid of rank $2d+1$, where $d\ge1$, and let $e$
be an element of $M$ that is not a coloop. Write $N=\si(M/e)$, and let
$T$ be a set of points $x\ne e$ such that $\{e,x\}$ is a flat of $M$.
Then $T$ is a set of points of $N$ and there is a surjection
\[
                      L_d(M)\longrightarrow C_T^{d-1}(N).
\]
In particular, $p_d(M)=q_d(M)\ge\dim C_T^{d-1}(N)$.
\end{proposition}

\begin{proof}
Instead of passing directly to $L_d(M)$, we divide $\IH(M)^d$ by the
images of all point operators other than $y_e$. If $B$ is a matroid in
which $\{e\}$ is a flat, we define
\[
 V(B,e)=\IH(B)^d\Big/\sum_{p\ne e}y_p\IH(B)^{d-1}.
\]
We claim that there is a short exact sequence
\begin{equation}\label{omitpoint}
  0\longrightarrow L_{d-1}(B/e)
   \xrightarrow{\,\iota_e\,} V(B,e)
   \longrightarrow L_d(B)\longrightarrow0 .
\end{equation}
Under the perfect symmetric pairing on $\IH(B)$, the annihilator of
$\sum_{p\ne e}y_p\IH(B)^{d-1}$ is the component of $W_e=\bigcap_{p\ne
e}\ker y_p$ in degree $r(B)-d$. In the coordinates \eqref{coords}, an
element of $W_e$ can have nonzero entries only at $\oo$ and at $\{e\}$,
and hence $\rho_e$ maps $W_e$ onto $S(B/e)$ with kernel $S(B)$. When we
dualize this short exact sequence in degree $r(B)-d$, we obtain
\eqref{omitpoint}.

If $x\in T$, then $\{e,x\}$ is a flat of $M$, and hence $\{x\}$ is a
flat of $M/e$ while $\{e\}$ is a flat of $M/x$. In particular, $T$ is a
set of points of $N$, and we can apply \eqref{omitpoint} to $M$ and to
each contraction $M/x$ with $x\in T$. The restriction map $\rho_x$
induces a linear map $V(M,e)\to V(M/x,e)$. Since $r(M/x)=2d$, we have
$L_d(M/x)=0$, and $\iota_e$ in \eqref{omitpoint} is an isomorphism from
$L_{d-1}(N/x)$ onto $V(M/x,e)$. Under these identifications, it follows
from \eqref{commute} that the map $V(M,e)\to\bigoplus_{x\in T}V(M/x,e)$
restricts on $\iota_e(L_{d-1}(N))$ to the map in \eqref{jointcok} for
$N$ in degree $d-1$.

To deduce the surjection $L_d(M)\to C_T^{d-1}(N)$ from
\eqref{omitpoint}, it remains to show that $V(M,e)\to\bigoplus_{x\in
T}V(M/x,e)$ is surjective. Fix $x\in T$ and restrict $\IH(M/x)$ to the
labels other than $e$. Since $e$ is not a coloop of $M$, the matroid
$(M\del e)/x$ has rank $2d$, and by Lemma~\ref{lem:deletion-center} all pure summands
in Proposition~\ref{decompose} have center $2d$. Every summand supported
on a flat of positive rank has zero stalk in degree $d$, and hence any
class in $V(M/x,e)$ is represented by a vector $w_x\in\IH(M/x)^d$ coming
from the summands at $\oo$. This vector $w_x$ belongs to $W_e$ for
$M/x$, and since $S(M/x)^d=0$ its only possibly nonzero coordinate in
\eqref{coords} lies at the flat $\{e\}$ of $M/x$, which corresponds to
the flat $\{e,x\}$ of $M$. Let $w\in\IH(M)^d$ be the vector having this
coordinate of $w_x$ at $\{e,x\}$ for each point $x\in T$ and zero at all
other flats. From $\{e,x\}\cap T=\{x\}$ we see that $\rho_x(w)=w_x$ for
every point $x\in T$. Hence $V(M,e)\to\bigoplus_{x\in T}V(M/x,e)$ is
surjective, and we obtain the surjection $L_d(M)\to C_T^{d-1}(N)$ from
\eqref{omitpoint}.
\end{proof}

Notice that for $r(B)=2d\ge4$, the dimension $\dim C_T^{d-1}(B)$ can
depend on how $T$ lies in $B$ and not merely on $|T|$. In particular, we
may drop a point $x\in T$ without altering the cokernel whenever we can
find a hyperplane containing $T-x$ and omitting $x$ that meets every
line of $B$ through $x$.

\begin{proposition}\label{omitx}
Let $B$ be a simple matroid of rank $2d\ge4$, let $T$ be a set of points
of $B$, and fix $x\in T$. Suppose there is a hyperplane $H$ with
$T-x\subseteq H$ and $x\notin H$. If $H$ meets every line through $x$,
then projection induces an isomorphism
\[
                 C_T^{d-1}(B)\simeq C_{T-x}^{d-1}(B).
\]
\end{proposition}

\begin{proof}
Write $R=B|(H+x)$, which decomposes as the direct sum of $B|H$ and the
coloop $x$. Since $R$ spans $B$, the restriction of $\IH(B)$ to $H+x$
has a one-dimensional fiber in degree zero at $H+x$, and by
Proposition~\ref{decompose} we can embed $\IH(R)$ into it as a graded
direct summand. On the fiber at $x$ this embedding is an isomorphism,
since $H$ meets every line of $B$ through $x$ and hence contains at
least one point from each parallel class of $B/x$. From the
multiplicativity of $P_R(t)$ on direct sums we have $\dim
L_{d-1}(R)=\dim L_{d-1}(R/x)$, which means that the surjection
$L_{d-1}(R)\to L_{d-1}(R/x)$ is an isomorphism. For any point $y\in
T-x$, the element $x$ remains a coloop of $R/y$ while the other summand
has even rank $2d-2$, and hence $L_{d-1}(R/y)=0$. Thus the image of
$L_{d-1}(R)$ inside $L_{d-1}(B)$ maps onto $L_{d-1}(B/x)$ and has zero
image in $L_{d-1}(B/y)$ for all $y\in T-x$, which shows that the image
in \eqref{jointcok} contains the summand at $x$ and that the projection
away from $x$ is an isomorphism.
\end{proof}

This proposition shows that $C_T^{d-1}(B)$ can be zero even when $T$ is
large. Let $c,t_1,\ldots,t_{2d-1},e$ be a basis of a rational vector
space, where $d\ge2$, and let $B$ and $M$ be the simple matroids
represented by the vector sets
\[
 \begin{aligned}
 E_B&=\{c\}\cup\{t_i,t_i+c:1\le i\le 2d-1\},\qquad
 T=\{t_1,\ldots,t_{2d-1}\},\\
 E_M&=E_B\cup\{e\}\cup\{u+e:u\in E_B-T\}.
 \end{aligned}
\]
The elements $c$ and $e$ lie in the same component of $M$ because
$\{c,e,c+e\}$ is a triangle. Since each vector in $E_M$ lies in a
triangle containing $c$ or $e$, the matroid $M$ is connected.
We have $\si(M/e)=B$, and the two-point lines
of $M$ through $e$ are the pairs $\{e,t_i\}$ for $1\le i\le 2d-1$. The
hyperplane $E_B-\{t_i,t_i+c\}$ of $B$ contains $T-t_i$ and meets all
lines of $B$ through $t_i$. We apply Proposition~\ref{omitx} to
$t_1,\ldots,t_{2d-1}$ in turn to find $C_T^{d-1}(B)=0$, whereas
$\tau(M)>0$ by Theorem~\ref{charzero}.

\subsection{Differences on pairs of points}\label{pairsection}

Let $B$ be a simple matroid and let $T$ be a set of points of $B$. Write
$U_F=\IH(B)_F$ for the fiber at $F\in\LL(B)$. A tuple in
$\bigoplus_{x\in T}U_x^b$ comes from $U_\oo^b=\IH(B)^b$ if and only if
its components at any two distinct points $x,x'\in T$ have equal
restrictions in $U_{x\vee x'}^b$. Hence we can lift a tuple of stalk
classes in $\bigoplus_{x\in T}L_b(B/x)$ simultaneously to $L_b(B)$ if
and only if we can choose fiber representatives at the points of $T$
whose pairwise differences after restriction to the joins are zero.

We choose a total order on $T$ and define linear maps
\[
\begin{aligned}
 \delta\colon\bigoplus_{x\in T}U_x^b
       &\longrightarrow\bigoplus_{x<x'} U_{x\vee x'}^b,
 &(\delta v)_{xx'}&=\rho_Y^x v_x-\rho_Y^{x'}v_{x'},\\
 I\colon\bigoplus_{x\in T}\bigoplus_{L\gtrdot x}U_L^{b-1}
       &\longrightarrow\bigoplus_{x\in T}U_x^b,
 &(Ia)_x&=\sum_{L\gtrdot x}\iota_L^x a_{x,L},
\end{aligned}
\]
where $Y=x\vee x'$ in the summand for $x<x'$, and the domain of $I$ is
zero when $b=0$.

\begin{theorem}\label{pairformula}
Let $n=r(B)$ and $b\ge0$. For $Z\in\LL(B)$ set $m_Z=|T\cap Z|$ and
$w_Z=p_{n-r_Z-b}(B/Z)$. Then
\begin{equation}\label{jointdimension}
 C_T^b(B)\simeq\im\delta/\im(\delta I),\qquad
 \dim C_T^b(B)=\sum_{Z\in\LL(B)}(m_Z-1)_+w_Z-\rk(\delta I),
\end{equation}
where $u_+=\max\{u,0\}$. The map $\delta I$ involves only the fibers at
flats of ranks two and three.
\end{theorem}

\begin{proof}
Fix a flat $Z\in\LL(B)$ and examine the summand $S(B/Z)^b$ in
\eqref{coords}, whose dimension is $w_Z$ by \eqref{soc}. We have one
copy of $S(B/Z)^b$ in the domain of $\delta$ for each point of $T\cap Z$
and one copy in the codomain for each pair $x<x'$ in $T\cap Z$. On these
copies, $\ker\delta$ consists of the tuples that take a single constant
value across $T\cap Z$. Since we may pick those constant values
independently on different flats $Z$, we find
\[
       \ker\delta=\im\left(U_\oo^b\longrightarrow
                     \bigoplus_{x\in T} U_x^b\right),\qquad
       \rk\delta=\sum_Z(m_Z-1)_+w_Z .
\]
For $x\in T$, the points of $B/x$ are the lines $L\gtrdot x$ of $B$, and
the point operator for $L$ on $U_x$ factors as a surjection
$U_x^{b-1}\to U_L^{b-1}$ followed by $\iota_L^x$. Thus the direct sum
$\bigoplus_{x\in T}L_b(B/x)$ in \eqref{jointcok} is the quotient of
$\bigoplus_{x\in T}U_x^b$ by $\im I$. Before we divide by $\im I$, the
simultaneous restriction map from $U_\oo^b$ into $\bigoplus_{x\in
T}U_x^b$ has image $\ker\delta$. After we pass to the quotient by $\im
I$, the induced map from $U_\oo^b$ factors through $L_b(B)$ and has
image $(\ker\delta+\im I)/\im I$. Hence $\delta$ induces an isomorphism
$C_T^b(B)\simeq\im\delta/\im(\delta I)$, and \eqref{jointdimension}
follows.

Now let $x<x'$ in $T$ and write $Y=x\vee x'$. We have
$\rho_Y^x\iota_Y^x=0$ and $\rho_Y^{x'}\iota_Y^{x'}=0$ by
\eqref{commute}. If $L$ is a line covering $x$ or $x'$ with $L\ne Y$,
then $Y\vee L$ is a flat of rank three. From \eqref{commute} only the
fibers at flats of ranks two and three enter
\[
 (\delta I a)_{xx'}=
     \sum_{\substack{L\gtrdot x\\L\ne Y}}
        \iota_{Y\vee L}^Y\rho_{Y\vee L}^L a_{x,L}
    -\sum_{\substack{L\gtrdot x'\\L\ne Y}}
        \iota_{Y\vee L}^Y\rho_{Y\vee L}^L a_{x',L}.
 \qedhere
\]
\end{proof}

We can also pass to dual vector spaces. On the summands indexed by a
flat $Z$, the linear relations among the pairwise differences on $T\cap
Z$ form the cycle space of the complete graph on $T\cap Z$ tensored with
$(S(B/Z)^b)^*$. This space has dimension $\binom{m_Z-1}{2}w_Z$ when
$m_Z\ge3$ and is zero when $m_Z\le2$. In terms of the transpose $(\delta
I)^*$, we have
\[
       \dim C_T^b(B)=\dim\ker\bigl((\delta I)^*\bigr)
          -\sum_{m_Z\ge3}\binom{m_Z-1}{2}w_Z.
\]
At $b=0$ we have $I=0$, and $Z=E(B)$ with $w_{E(B)}=1$ is the only flat
having $w_Z\ne0$. Thus $\dim C_T^0(B)=(|T|-1)_+$.

\subsection{Lower bounds from cycles of bases}\label{jointcycles}

When we pair cohomology classes against cycles of bases of a
contraction, we obtain lower bounds both for $\tau(B)$ in odd rank and
for $\dim C_T^b(B)$ in even rank. Fix integers $b\ge1$ and
$\epsilon\in\{0,1\}$, and set $a=b+1+\epsilon$. Let $B$ be a simple
matroid of rank $a+b$, and let $T\subseteq E(B)$ be a subset of rank $a$
in $B$. Write
\[
  A=B|T,\quad X=\cl_B T,\quad \Omega=E(B)-X,\quad P=B/X,\qquad
  \mathcal U(B,T)=
   \begin{cases}
     L_b(B),&\epsilon=0,\\
     C_T^b(B),&\epsilon=1 .
   \end{cases}
\]
We have $r(P)=b$. The matroid $B$ has odd rank $2b+1$ and $\dim\mathcal
U(B,T)=\tau(B)$ when $\epsilon=0$. At $\epsilon=1$ the matroid $B$ has
even rank $2b+2$ and $C_T^b(B)$ is the cokernel in
Proposition~\ref{twopoints} for $d=b+1$.

Let $V=\bigwedge^b\QQ^{E(B)}$. Write $(\mathbf u_g)_{g\in E(B)}$ for the
standard basis of $\QQ^{E(B)}$, and set $\mathbf u_J=\mathbf
u_{j_1}\wedge\cdots\wedge\mathbf u_{j_k}$ for any tuple
$J=(j_1,\ldots,j_k)$ of elements of $E(B)$. For a flat $F\in\LL(A)$, set
$\bar F=\cl_B F$ and define
\[
                \psi_F\colon V\longrightarrow\OS^b(B/\bar F)
\]
by setting $\psi_F(\mathbf u_J)=e_J$ if $J\cap\bar F=\oo$ and
$\psi_F(\mathbf u_J)=0$ otherwise, for each $b$-tuple $J$ of elements of
$E(B)$. We regard $Z_{\rm ind}(P)$ as a subspace of $V$.

\begin{theorem}\label{thm:basis-cycle-bound}
Let $\mathcal D$ be the space of linear maps $\Theta\colon V\to O_A$
such that $\partial_{A,K}\Theta$ factors through $\psi_K$ for every
hyperplane $K$ of $A$. Then
\begin{equation}\label{eq:basis-cycle-bound}
       \dim\mathcal U(B,T)\ \ge\
       \dim\{\,\Theta|_{Z_{\rm ind}(P)}:\Theta\in\mathcal D\,\}.
\end{equation}
\end{theorem}

\begin{proof}
We write $U_G=\IH(B)_G$ for $G\in\LL(B)$ and first form a double complex
$C$ on flats of $A$ and $B$ whose cohomology in total degree $\epsilon$
is $\mathcal U(B,T)$. For $0\le i\le b$, let
\[
 C^{s,i}=\bigoplus_{\substack{F\in\LL(A),\ r_F=s\\
                  G\in\LL(B),\ G\ge\bar F,\ r_G=s+i}}
          O_F^*\otimes O_{G/\bar F}\otimes U_G^{b-i},
\]
placed in total degree $s-i$. Along covers $H\lessdot G$ with $\bar F\le
H$, we let $v\colon C^{s,i}\to C^{s,i-1}$ keep the first factor fixed,
apply the boundary $O_{G/\bar F}\to O_{H/\bar F}$ on the second, and
apply $\iota_G^H$ on the third. For covers $F\lessdot F'$ in $\LL(A)$,
we set $G'=G\vee\bar F'$ and let $\delta\colon C^{s,i}\to C^{s+1,i}$ act
by $\partial_{F',F}^*$ on $O_F^*$, by the quotient map to $\OS(B/\bar
F')$ on $O_{G/\bar F}$, and by $\rho_{G'}^G$ on $U_G^{b-i}$. Here we
obtain the quotient map to $\OS(B/\bar F')$, which sends all generators
in $\bar F'-\bar F$ to zero, by taking the algebra map of
Section~\ref{os} for $\bar F'/\bar F$ and projecting its first factor to
degree zero. Note that when $\bar F'\le G$ we have $r(G/\bar F')<i$, and
hence this quotient map is zero on $O_{G/\bar F}$.

Along flags in $\LL(A)$, the maps on the second and third tensor factors
compose functorially, and $(\partial^*)^2=0$ implies $\delta^2=0$. In
the same way we have $v^2=0$. We verify that $v\delta=\delta v$ on a
cover $F\lessdot F'$ at $G\ge\bar F$. When $\bar F'\not\le G$, the
quotient map to $\OS(B/\bar F')$ preserves the ranks of all subsets of
$G/\bar F$ and commutes on $O_{G/\bar F}$ with the Orlik--Solomon
boundary, whereas $\rho$ and $\iota$ commute by \eqref{commute}. Suppose
on the other hand that $\bar F'\le G$, in which case $\delta$ is zero at
$G$. If we apply $v$ to reach $H\lessdot G$ and follow it by $\delta$, a
nonzero term can arise only if $\bar F'\not\le H$, where $H\vee\bar
F'=G$ and $\rho_G^H\iota_G^H=0$ by \eqref{commute}. Thus
$D=\delta+(-1)^s v$ satisfies $D^2=0$.

To compute the cohomology of $(C,D)$, we take homology with respect to
$v$ first. In the coordinates dual to \eqref{coords}, the map
$\iota_G^H$ preserves the coordinates present at $G$ and is zero on the
remaining coordinates at $H$. Fix flats $F\in\LL(A)$ and $Z\in\LL(B)$
with $Z\ge\bar F$. Since $r(B/G)-(b-i)=a-s$ is independent of $i$, the
summands indexed by $Z$ across $G\in[\bar F,Z]$ form the augmented
Orlik--Solomon complex of $Z/\bar F$ tensored with
\[
                     O_F^*\otimes (S(B/Z)^{a-s})^*.
\]
Whenever this tensor factor is nonzero, we see from the degree bound on
$S(B/Z)$ that $a-s\le a+b-r_Z$, or $r_Z-s\le b$, which means that we
have the entire complex for $Z/\bar F$ inside $0\le i\le b$. This
augmented complex is exact when $Z>\bar F$. Thus vertical homology
appears only in row $i=0$, where the quotient by the image of $v$ is
$\bigoplus_{r_F=s}O_F^*\otimes L_b(B/\bar F)$. For $s>\epsilon$ we have
$0<r(B/\bar F)\le 2b$, and hence $L_b(B/\bar F)=0$ by the degree bound
on stalks. When $\epsilon=0$ we only have $L_b(B)$ in column $s=0$,
whereas when $\epsilon=1$ we have columns $s=0$ and $s=1$ joined by the
map in \eqref{jointcok}. In both cases we obtain
\[
                       H^\epsilon(C,D)\simeq\mathcal U(B,T).
\]

We now pass to a complex indexed by independent sets. With the oriented
independent sets of Section~\ref{interpolate}, we define for a flat
$F\in\LL(A)$ of rank $s$ the space
\[
 \widetilde C^{s,i}_F=
  \bigoplus_{\substack{J\ \mathrm{independent\ in}\ P\\|J|=i}}
      O_F^*\otimes\QQ J\otimes U_{\cl_B(F\cup J)}^{b-i},
\]
and write $\widetilde C^{s,i}=\bigoplus_{r_F=s}\widetilde C_F^{s,i}$. On
$\widetilde C$ we let the horizontal differential act by
$\partial_{F',F}^*$ on $O_F^*$ and $\rho$ on the fibers while keeping
$J$ fixed, and we let the vertical differential act by the simplicial
boundary on $J$ tensored with $\iota$ on the fibers. Since an
independent set $J$ of $P$ is independent modulo $X$, we have $r_B(F\cup
J)=r_F+i$ for all $F\in\LL(A)$, and we see from \eqref{commute} that the
horizontal and vertical maps commute. The maps sending an oriented set
$J$ to $e_J\in\OS(B/\bar F)$ define a map of double complexes
$\pi\colon\widetilde C\to C$.

To see that $H^t(\widetilde C,D)=0$ for $t>0$, we fix an independent set
$J$ of $P$ and compute horizontal cohomology in the coordinates
\eqref{coords} on the fibers. For any flat $Z$ of $B$ containing $J$,
the summand $S(B/Z)^{b-i}$ appears in $U_{\cl_B(F\cup J)}^{b-i}$ at
those flats $F\in\LL(A)$ with $F\le Z\cap T$. Across those flats $F$, we
obtain the dual augmented Orlik--Solomon complex of $A|(Z\cap T)$
tensored with $\QQ J\otimes S(B/Z)^{b-i}$, which has zero cohomology
unless $Z\cap T=\oo$ and $s=0$. Then $s-i\le0$, and we conclude that
$H^t(\widetilde C,D)=0$ for all $t>0$.

Given $\omega\in O_A^*$ and $\eta\in Z_{\rm ind}(P)$, we take
$u=\omega\otimes\eta\otimes 1$ in bidegree $(a,b)$. When we delete an
element from a basis $J$ of $P$ to form $J'$, the closure $\cl_B(T\cup
J')$ is a hyperplane of $B$, and $\iota$ sends $1\in U_{E(B)}^0$ to the
normalized generator of $U_{\cl_B(T\cup J')}^1$ regardless of which
basis $J$ contains $J'$. Since $\partial\eta=0$, we see that all terms
in $vu$ cancel, which means that $vu=0$ and $Du=0$. In $O_P$ the image
of $\eta$ has zero boundary with $b>0$, and hence $\pi u=0$. Since
$a-b=1+\epsilon>0$, we can choose $\widetilde w\in\widetilde C$
depending linearly on $u$ such that $D\widetilde w=u$. Then
$D(\pi\widetilde w)=\pi u=0$, and we obtain a linear map
\[
 O_A^*\otimes Z_{\rm ind}(P)\longrightarrow H^\epsilon(C,D),
          \qquad \omega\otimes\eta\longmapsto[\pi\widetilde w].
\]

To detect the classes from cycles of bases, we construct a functional.
Take $\Theta\in\mathcal D$ and write
$\partial_{A,K}\Theta=\theta_K\psi_K$ for all hyperplanes $K$ of $A$. In
the top row $i=b$ we have $U_G^0=\QQ 1$. We pair the maps
$\theta_K\colon\OS^b(B/\bar K)\to O_K$ with $O_K^*$ to obtain a linear
functional $\Lambda$ on $C^{a-1,b}$ and set $\Lambda=0$ on all other
summands of total degree $\epsilon$. Since $C^{s,i}=0$ for $i>b$, no
image of $v$ reaches row $i=b$. Next, $\Lambda$ is zero on horizontal
coboundaries from $C^{a-2,b}$. Given a flat $F\in\LL(A)$ of rank $a-2$,
we have
\[
     \sum_{F\lessdot K\lessdot A}
         \partial_{K,F}\theta_K\psi_K
      =\sum_{F\lessdot K\lessdot A}
         \partial_{K,F}\partial_{A,K}\Theta=0,
\]
and $\psi_F$ is surjective. Thus $\Lambda$ induces a well-defined linear
functional on $H^\epsilon(C,D)$. In bidegree $(a,b)$ we see from
$D\widetilde w=\omega\otimes\eta\otimes 1$ that $\delta(\widetilde
w^{a-1,b})=\omega\otimes\eta\otimes 1$, and since
$\theta_K\psi_K=\partial_{A,K}\Theta$ on all summands of $\widetilde
C^{a-1,b}$, the functional $\Lambda$ sends $[\pi\widetilde w]$ to
$\omega(\Theta(\eta))$ for all $\omega\in O_A^*$. Under the transpose
map from $H^\epsilon(C,D)^*$ to $O_A\otimes Z_{\rm ind}(P)^*$, the image
contains $\Theta|_{Z_{\rm ind}(P)}$ for all $\Theta\in\mathcal D$, which
proves \eqref{eq:basis-cycle-bound}.
\end{proof}

\subsection{A product of beta invariants}

Retain the notation of Section~\ref{jointcycles}, assume that $B$ is
connected, fix a representation of $B$ over a field $\kk$ of
characteristic zero, and extend scalars to $\kk$. We construct maps in
$\mathcal D$ by interpolating independently over the bases of the
connected components of $P$.

Let $P_1,\ldots,P_l$ be the connected components of $P$, with ground
sets $E_1,\ldots,E_l$. For $1\le h\le l$, let
\[
                  W_h=V_{E_h}\cap V_X .
\]
Since the subspaces $V_{E_1},\ldots,V_{E_l}$ form a direct sum modulo
$V_X$, we have $W_h=V_{E_h}\cap V_{E(B)-E_h}$, and since $B$ is
connected we have $W_h\ne0$ for $1\le h\le l$.

\begin{theorem}\label{betaproduct}
Let $\mathcal M$ be the space of linear maps $F\colon\bigotimes_{h=1}^l
W_h\to O_A$ such that for each hyperplane $K$ of $A$ the map
$\partial_{A,K}F$ factors through $\bigotimes_{h=1}^l(W_h/(W_h\cap
V_K))$. Then
\[
               \dim\mathcal U(B,T)\ge
                         \dim\mathcal M\prod_{h=1}^l\beta(P_h).
\]
In particular, if $A$ and $P$ are connected, then
\begin{equation}\label{betabound}
             \dim\mathcal U(B,T)\ge\beta(A)\beta(P).
\end{equation}
\end{theorem}

\begin{proof}
We pick a linear complement to $W_h$ in $V_{E_h}$ for $1\le h\le l$ and
identify it with $V_{P_h}$ via projection modulo $V_X$. Write the column
at $e\in E_h$ as $(a_e,b_e)\in W_h\oplus V_{P_h}$. As in
Section~\ref{interpolate}, for any basis $J$ of $P_h$ we let
$\ell_J\colon V_{P_h}\to W_h$ be the linear map sending $b_e$ to $a_e$
for all $e\in J$, and we fix a nonzero vector $v_h\in V_{P_h}$. Since
the columns $(a_e,b_e)$ for $e\in E_h$ span $W_h\oplus V_{P_h}$, no
linear map from $V_{P_h}$ to $W_h$ can send $b_e$ to $a_e$ for all $e\in
E_h$. From Lemma~\ref{triangular} we obtain $c_h=\beta(P_h)$ linear
functionals $\phi_{h,i}$ on $O_{P_h}$ such that the linear maps
\[
 U_{h,i}\colon Z_{\rm ind}(P_h)\longrightarrow W_h,\qquad
 \eta\longmapsto\sum_J\eta_J\phi_{h,i}(e_J)\ell_J(v_h)
\]
are linearly independent. A nontrivial linear combination of
$U_{h,1},\ldots,U_{h,c_h}$ comes from the same linear combination of
$\phi_{h,1},\ldots,\phi_{h,c_h}$ and maps onto $W_h$ by
Corollary~\ref{spaninterpolation}. Hence, for any nonzero functional
$\lambda\in W_h^*$, the linear functionals $\lambda
U_{h,1},\ldots,\lambda U_{h,c_h}$ on $Z_{\rm ind}(P_h)$ are linearly
independent.

Given a tuple $\mathbf i=(i_1,\ldots,i_l)$ with $1\le i_h\le c_h$, let
$F_{\mathbf i}\in\mathcal M$. When a basis of $P$ is ordered as the
concatenation of bases $J_1,\ldots,J_l$ of $P_1,\ldots,P_l$, we set
\[
 \Theta_{\mathbf i}(\mathbf u_{J_1}\wedge\cdots\wedge\mathbf u_{J_l})
   =\left(\prod_h\phi_{h,i_h}(e_{J_h})\right)
       F_{\mathbf i}\left(\bigotimes_h\ell_{J_h}(v_h)\right).
\]
We extend $\Theta_{\mathbf i}$ to other orderings of the same basis by
the sign of the permutation, and define $\Theta_{\mathbf i}$ to be zero
on all other exterior monomials in $V$.

To check that $\Theta_{\mathbf i}\in\mathcal D$, we fix a hyperplane $K$
of $A$. The flat $X/\bar K$ in $B/\bar K$ is a point, and no hyperplane
of $B/\bar K$ containing $X/\bar K$ can contain a basis of $P$. Take a
hyperplane $Y$ of $B/\bar K$ that does not contain $X/\bar K$. On $Y$,
projection to $P$ preserves all ranks and induces an isomorphism from
its linear span modulo $V_K$ onto $V_P$. If $J_1\cup\cdots\cup J_l$ is a
basis of $Y$ with $J_h\subseteq E_h$, the inverse isomorphism sends
$v_h$ to the coset of $v_h+\ell_{J_h}(v_h)$ modulo $V_K$, which shows
that the coset of $\ell_{J_h}(v_h)$ modulo $W_h\cap V_K$ is independent
of the chosen basis. Since $\partial_{A,K}F_{\mathbf i}$ factors through
$\bigotimes_{h=1}^l(W_h/(W_h\cap V_K))$, the restriction of
$\partial_{A,K}\Theta_{\mathbf i}$ to $Y$ is
$\bigotimes_{h=1}^l\phi_{h,i_h}$ times a fixed element of $O_K$, where
$O_P$ is identified with $\bigotimes_{h=1}^l O_{P_h}$ in the order of
the components. From the direct-sum decomposition of $\OS^b(B/\bar K)$
over hyperplanes of $B/\bar K$, we see that
$\partial_{A,K}\Theta_{\mathbf i}$ factors through $\psi_K$, and hence
$\Theta_{\mathbf i}\in\mathcal D$.

Assume now that $\sum_{\mathbf i}\Theta_{\mathbf i}$ is zero on $Z_{\rm
ind}(P)$. On an exterior product $\eta_1\wedge\cdots\wedge\eta_l$ of
cycles $\eta_h\in Z_{\rm ind}(P_h)$, this equation becomes
\[
            \sum_{\mathbf i} F_{\mathbf i}
              \left(\bigotimes_h U_{h,i_h}(\eta_h)\right)=0.
\]
Let $K$ be a hyperplane of $A$ and apply $\partial_{A,K}$. When
$W_h\subseteq V_K$ for some index $h$, we have $\partial_{A,K}F_{\mathbf
i}=0$ for all $\mathbf i$ by the definition of $\mathcal M$. In the
remaining case, pick a linear functional on $V_X$ with kernel $V_K$ and
write $\lambda_h\in W_h^*$ for its nonzero restriction to $W_h$. All
quotients $W_h/(W_h\cap V_K)$ then have dimension one, and we can write
$\partial_{A,K}F_{\mathbf i}=z_{\mathbf i}\bigotimes_{h=1}^l\lambda_h$
with $z_{\mathbf i}\in O_K$, obtaining
\[
                \sum_{\mathbf i}z_{\mathbf i}
                     \prod_h(\lambda_h U_{h,i_h})(\eta_h)=0 .
\]
For $1\le h\le l$, the functionals $\lambda_h U_{h,1},\ldots,\lambda_h
U_{h,c_h}$ are linearly independent, and thus their tensor products over
$1\le h\le l$ are linearly independent as well. It follows that
$z_{\mathbf i}=0$ for all $\mathbf i$, and hence
$\partial_{A,K}F_{\mathbf i}=0$ for all hyperplanes $K$ of $A$. Since
the top boundary map on $O_A$ is injective, we conclude that $F_{\mathbf
i}=0$ for all $\mathbf i$, and Theorem~\ref{thm:basis-cycle-bound} yields the first
inequality.

Finally, if $A$ and $P$ are both connected, then $l=1$ and the
restriction to $W_1$ of any normal map in $\Nm(A)$ belongs to $\mathcal
M$. Since $W_1\ne0$ and any nonzero normal map on $A$ is injective by
Lemma~\ref{lem:normal-maps}, these restrictions span a subspace of $\mathcal M$
of dimension $\beta(A)$, proving \eqref{betabound}.
\end{proof}

In odd rank, \eqref{betabound} yields a direct proof of non-degeneracy
whenever $B$ admits a suitable flat of middle rank. Specifically, let
$B$ be a simple connected matroid of rank $2b+1\ge3$ representable in
characteristic zero and let $X$ be a flat of rank $b+1$ for which $B|X$
and $B/X$ are both connected. With $T=X$ and $\epsilon=0$ in
\eqref{betabound} we obtain $\tau(B)=\dim
L_b(B)\ge\beta(B|X)\beta(B/X)>0$ directly from Section~\ref{jointcycles}
without any induction on evaluation maps. However, the circuit
$U_{2b+1,2b+2}$ has no such flat, since all of its proper flats are
independent and have disconnected restrictions in rank $b+1\ge2$.

\subsection{A bound from quotients of matroids}

Without choosing any representation of $B$, we can still produce maps in
$\mathcal D$ with image in the line spanned by the monomial of one basis
of $A$. When we restrict those maps to $Z_{\rm ind}(P)$, the dimension
we obtain is at least the integer $h(N,P)$ from \eqref{quotdim} under
the hypotheses on $N$ in Theorem~\ref{commonclosures}, and we first
characterize when $h(N,R)>0$.

\begin{lemma}\label{quotpositive}
Let $R$ be a quotient of a loopless matroid $N$ on $E$ and let $b=r(R)$.
Then $h(N,R)>0$ if and only if
\begin{equation}\label{quotcondition}
          r_N(C)+r_R(E-C)>b
                 \qquad\text{for every component $C$ of $N$.}
\end{equation}
\end{lemma}

\begin{proof}
If \eqref{quotcondition} fails for some component $C$ of $N$, then from
$r_R(C)\le r_N(C)$ and $r_R(C)+r_R(E-C)\ge b$ we obtain $r_N(C)=r_R(C)$
and $r_R(C)+r_R(E-C)=b$. Hence $R$ decomposes as the direct sum of $R|C$
and $R|(E-C)$, and since $r_N-r_R$ is nondecreasing, $R$ agrees with $N$
on all subsets of $C$. Since $C$ is nonempty, the sum $\sum_{J\subseteq
C}(-1)^{|J|}=0$ factors out of the second sum in \eqref{quotdim}, and we
obtain $h(N,R)=0$.

Conversely, assume that \eqref{quotcondition} holds, and argue by
induction on $|E|$. For $b=0$ we have $h(N,R)=1$, so we may assume that
$b\ge1$. As in the proof of Lemma~\ref{os-projection}, we can replace
$N$ by its simplification and restrict $R$ to the same ground set
without changing either $h(N,R)$ or the ranks in \eqref{quotcondition}.
No element $p\in E$ can be a coloop of $R$, for otherwise the inequality
$r_N(E)-r_N(E-p)\ge r_R(E)-r_R(E-p)$ would imply that $\{p\}$ is a
component of $N$ violating \eqref{quotcondition}. If $p$ is a nonloop of
$R$, we partition the subsets in \eqref{quotdim} according to whether
they contain $p$ and find
\[
         h(N,R)=h(N\del p,R\del p)+h(N/p,R/p),
\]
where both terms on the right-hand side are nonnegative by
Lemma~\ref{os-projection}.

It remains to find a nonloop $p$ of $R$ such that $(N/p,R/p)$ still
satisfies \eqref{quotcondition}. Choose a component $C$ of $N$
containing at least one nonloop of $R$, set $S=E-C$, and define
\[
          F=\begin{cases}
              C\cap\cl_R S,&r_R(S)<b,\\
              C\cap\cl_R\oo,&r_R(S)=b .
             \end{cases}
\]
The set $F$ is a flat of $N|C$ since $R$ is a quotient of $N$. When
$r_R(S)<b$ the set $S$ does not span $R$, while when $r_R(S)=b$ the
component $C$ contains a nonloop of $R$. Thus $F$ is a proper flat of
$N|C$ in both cases. If $r_N(C)\ge2$, we apply
Lemma~\ref{connectedpoint} to $N|C$ to pick a point $p\in C-F$ such that
$(N|C)/p$ is connected, whereas if $|C|=1$ we take $p$ to be the unique
element of $C$.

Suppose first that $r_R(S)<b$. Then $p\notin\cl_R S$ and hence
$r_{R/p}(S)=r_R(S)$, so whenever $C-p$ is nonempty both $r_N(C)$ and the
right-hand side $b$ of \eqref{quotcondition} drop by one while $r_R(S)$
is unchanged. Suppose next that $r_R(S)=b$. Since $p$ is not a loop of
$R$, the quotient $R/p$ has rank $b-1$ and is spanned by $S$, so the
inequality holds strictly on $C-p$ whenever $C-p$ is nonempty. On any
other component $C'\ne C$ of $N$ we have $p\in E-C'$, so
$r_{R/p}((E-p)-C')=r_R(E-C')-1$ and $r_{N/p}(C')=r_N(C')$. Hence
\eqref{quotcondition} continues to hold on $C'$. By the induction
hypothesis we have $h(N/p,R/p)>0$, and hence $h(N,R)>0$.
\end{proof}

Let $B,T,A,X,\Omega$, and $P$ be as in Section~\ref{jointcycles}, and
order $E(A)$ linearly so that each basis $S$ of $A$ defines a monomial
$e_S\in O_A$. Given a basis $S$ of $A$ and an element $x\in S$, write
$K_{S,x}=\cl_A(S-x)$ and set
\[
 c_S=\rk\left(Z_{\rm ind}(P)\longrightarrow
                  V\Big/\sum_{x\in S}\ker\psi_{K_{S,x}}\right).
\]
When the monomials of several bases are linearly independent in $O_A$,
their subspaces in Theorem~\ref{thm:basis-cycle-bound} form a direct sum.

\begin{theorem}\label{commonclosures}
For any family $\mathcal S$ of bases of $A$ such that the monomials
$e_S$ for $S\in\mathcal S$ are linearly independent in $O_A$, we have
\[
                       \dim\mathcal U(B,T)\ge\sum_{S\in\mathcal S}c_S.
\]
Given a basis $S\in\mathcal S$, suppose that $N$ is a matroid on
$\Omega$ with quotient $P$ such that
\begin{equation}\label{closurecondition}
 \Omega\cap\cl_B(K_{S,x}\cup J)\subseteq\cl_N J
       \qquad(x\in S,\ J\text{ a basis of }P).
\end{equation}
Then $c_S\ge h(N,P)$. The matroid $N$ may depend on $S$. In particular,
$c_S>0$ if $P$ is connected and $r(N)>b$.
\end{theorem}

\begin{proof}
Given $S\in\mathcal S$ and a linear functional $f\in V^*$ that is zero
on $\sum_{x\in S}\ker\psi_{K_{S,x}}$, consider the linear map $w\mapsto
f(w)e_S$ from $V$ to $O_A$. The nonzero components of $\partial e_S$ lie
only at the hyperplanes $K_{S,x}$ for $x\in S$, and hence this map
belongs to $\mathcal D$. When $f$ varies over the annihilator of
$\sum_{x\in S}\ker\psi_{K_{S,x}}$, the restrictions to $Z_{\rm ind}(P)$
span a subspace of dimension $c_S$, and since the monomials $e_S$ for
$S\in\mathcal S$ are linearly independent in $O_A$, these subspaces form
a direct sum over $S\in\mathcal S$. The first inequality now follows
from Theorem~\ref{thm:basis-cycle-bound}.

To show that $c_S\ge h(N,P)$, we define a linear map $\Phi\colon V\to
C_b(N,P)$ on $b$-tuples $J$ in $E(B)$ by setting $\Phi(\mathbf
u_J)=e_J\in\OS^b(N)$ when the entries of $J$ form a basis of $P$ and
$\Phi(\mathbf u_J)=0$ otherwise. It suffices to show that $\Phi$ factors
through $\psi_K$ at $K=K_{S,x}$ for each element $x\in S$. As in the
proof of Theorem~\ref{betaproduct}, no hyperplane of $B/\bar K$
containing the point $X/\bar K$ contains a basis of $P$. Every
hyperplane $Y$ of $B/\bar K$ not containing $X/\bar K$ meets $\Omega$ in
$H=\Omega\cap\cl_B(K\cup J)$ for some basis $J$ of $P$, and the
restriction of $B/\bar K$ to $H$ is $P|H$. From \eqref{closurecondition}
we have $J\subseteq H\subseteq\cl_N J$, which implies $r_N(H)=b=r_P(H)$.
Since $r_N-r_P$ is nondecreasing, we have $r_N=r_P$ on all subsets of
$H$ and hence $N|H=P|H$. The inclusion $O_{P|H}\hookrightarrow
O_{N|\cl_N J}$ on the summand $O_{P|H}$ of $\OS^b(B/\bar K)$ agrees with
$\Phi$ on the monomials of all bases of $P$ contained in $H$, which
shows that $\Phi$ factors through $\psi_K$. The restriction of $\Phi$ to
$Z_{\rm ind}(P)$ has rank $h(N,P)$ by Lemma~\ref{os-projection}, and
hence $c_S\ge h(N,P)$. Finally, assume that $P$ is connected and
$r(N)>b$. If $C$ is a proper component of $N$, then
$r_N(C)+r_P(\Omega-C)\ge r_P(C)+r_P(\Omega-C)>b$ since $P$ is connected,
whereas for $C=\Omega$ we have $r_N(\Omega)+r_P(\oo)=r(N)>b$ by
hypothesis. Thus $h(N,P)>0$ by Lemma~\ref{quotpositive}.
\end{proof}

For example, let $B$ be obtained by adjoining $m\ge b$ coloops to $A$
and truncating the direct sum to rank $a+b$. Then $P=U_{b,m}$, and the
left-hand side of \eqref{closurecondition} is $J$. Let $N$ be the free
matroid on the $m$ new elements, and take $\mathcal S$ to be the set of
bases of $A$ containing no broken circuit, whose monomials form a
linearly independent set of size $|\mu_A(\oo,T)|$ in $O_A$. By
Theorem~\ref{commonclosures} and \eqref{quotdim}, we have
\[
 \dim\mathcal U(B,T)\ge
       |\mu_A(\oo,T)|\sum_{i=0}^b(-1)^{b-i}\binom mi
       =|\mu_A(\oo,T)|\binom{m-1}b .
\]

\begin{corollary}\label{clonebound}
If $T$ is independent and every permutation of $T$ fixing all other
labels is an automorphism of $B$, then
\[
                 \dim\mathcal U(B,T)\ge h(B\del T,B/T).
\]
Here $B/T$ retains the labels in $\cl_B(T)-T$ as loops, so both matroids
in $h$ have ground set $E(B)-T$. The right side is positive if and only
if $T$ meets every component of $B$.
\end{corollary}

\begin{proof}
We apply Theorem~\ref{commonclosures} to the single basis $S=T$ of $A$
with $N=B|\Omega$. Given a basis $J$ of $P$, the set $T$ is a basis of
$B/J$. If an element $g\in\Omega-J$ belongs to the closure of $T-x$ in
$B/J$ for some point $x\in T$, then by symmetry it belongs to the
closure of $T-y$ in $B/J$ for every point $y\in T$. Hence the
fundamental circuit of $g$ with respect to $T$ in $B/J$ is disjoint from
$T$, which means that $g$ is a loop of $B/J$ and $g\in\cl_N J$,
verifying \eqref{closurecondition}. An element of $X-T$ is a loop of
$B/T$ and is not a loop of $B\del T$, and hence no subset meeting $X-T$
has the same rank in $B\del T$ and in $B/T$. We have $h(N,P)=h(B\del
T,B/T)$ by \eqref{quotdim}, and the inequality follows.

For a component $C$ of $B\del T$, the inequality in
Lemma~\ref{quotpositive} for $(B\del T,B/T)$ becomes
$r_B(C)+r_B(E(B)-C)>r(B)$. Since $B|C$ is connected, equality holds in
$r_B(C)+r_B(E(B)-C)\ge r(B)$ if and only if $C$ is a component of $B$
disjoint from $T$, and conversely any component of $B$ disjoint from $T$
is also a component of $B\del T$.
\end{proof}

To see how Corollary~\ref{clonebound} applies to
Proposition~\ref{twopoints}, suppose that $N=U_{2d,k}$ in
Proposition~\ref{twopoints}, where $k>2d$ and $|T|\ge d+1$. When
$d\ge2$, choose a $(d+1)$-element subset $S\subseteq T$. Projection onto
the summands indexed by $S$ induces a surjection $C_T^{d-1}(N)\to
C_S^{d-1}(N)$, and we can apply Corollary~\ref{clonebound} to $(N,S)$ at
$b=d-1$. Since a subset of $E(N)-S$ has the same rank in $N\del S$ and
in $N/S$ if and only if it has at most $d-1$ elements, we see from
Proposition~\ref{twopoints} and \eqref{quotdim} that
\[
                   \tau(M)\ge\binom{k-d-2}{d-1}.
\]
This bound follows directly from $\dim C_T^0(N)=|T|-1$ when $d=1$.

\subsection{Point sets of rank three in rank four}

Let $B$ be a simple matroid of rank four, and let $T\subseteq E(B)$ be a
subset of rank three. Rank four is the smallest even rank covered by
Theorem~\ref{thm:basis-cycle-bound}. Here equality holds in \eqref{eq:basis-cycle-bound}, and we
can compute $\dim C_T^1(B)$ from the point--line incidence graph of
$A=B|T$ together with the equivalence relations $\sim_L$ on $E(B)-\cl_B
T$, without requiring $T$ to be independent or closed in $B$. As in
Section~\ref{jointcycles}, write $X=\cl_B T$ and $\Omega=E(B)-X$. For
any line $L$ of $A$, we define an equivalence relation $\sim_L$ on
$\Omega$ by
\[
       g\sim_L g'\quad\Longleftrightarrow\quad H_L(g)=H_L(g'),
       \qquad H_L(g)=\cl_B(L+g).
\]

Orient the edges of the incidence graph of $A$ from points to lines. The
cycle space $\mathcal Z$ of this graph is the space of functions
$z(x,L)$ on incident pairs $x\in L$ whose sum over $x\in L$ is zero for
all lines $L$ of $A$ and whose sum over $L\ni x$ is zero for all points
$x\in T$. We set
\[
 \mathcal F=\{(z_g)\in\mathcal Z^\Omega:
      z_g(x,L)=z_{g'}(x,L)\text{ whenever }g\sim_L g',\ x\in L\}.
\]

\begin{theorem}\label{rankfourcok}
Let $B$ be a simple matroid of rank four, and let $T\subseteq E(B)$ be a
subset of rank three. There is an isomorphism
\begin{equation}\label{graphformula}
                  C_T^1(B)^*\simeq\mathcal F/\operatorname{diag}\mathcal Z,
\end{equation}
where the denominator consists of constant families. Equality holds in
\eqref{eq:basis-cycle-bound}. In particular,
\[
               \dim C_T^1(B)\le (|\Omega|-1)|\mu_A(\oo,T)|,
\]
with equality if every class of every relation $\sim_L$ is a singleton.
\end{theorem}

\begin{proof}
By \eqref{soc} and \eqref{coords}, the nonzero summands of $\IH(B)^1$
are the one-dimensional spaces $S(B/H)^1$ indexed by hyperplanes $H$ of
$B$. We use the top generator of $\IH(B/H)$ as a basis of $S(B/H)^1$.
Restriction to a point $x$ keeps the coordinates at hyperplanes $H\ni
x$, while for $p\in E(B)$ the element $y_p 1$ has coordinate
$\one_{p\notin H}$ at $H$. Thus $C_T^1(B)^*$ is the space of scalar
families $u_x(H)$, indexed by points $x\in T$ and hyperplanes $H$ of
$B$, satisfying
\begin{equation}\label{eq:hyperplane-weights}
 u_x(H)=0\quad(x\notin H),\qquad
 \sum_{x\in T}u_x(H)=0,\qquad
 \sum_{H\not\ni p}u_x(H)=0\quad(p\in E(B)).
\end{equation}
Here a family satisfies the middle equation in \eqref{eq:hyperplane-weights} when it
is zero on the image of simultaneous restriction from $\IH(B)^1$, and it
satisfies the third equation when its component at $x\in T$ is zero on
all point operators of $B/x$.

From the first two equations in \eqref{eq:hyperplane-weights}, we have $u_x(H)=0$
whenever $|H\cap T|\le1$. Every hyperplane $H\ne X$ meets $X$ in rank at
most two, and hence the hyperplanes other than $X$ that contain at least
two points of $T$ are the flats $H_L(g)$ for lines $L$ of $A$ and
elements $g\in\Omega$. For any such hyperplane, we have $H_L(g)\cap T=L$
and $H_L(g)\cap X=\cl_B L$. When $x\in L$, we set
$w_{x,L}(g)=u_x(H_L(g))$, and we let $a_{x,L}$ be the sum of $u_x(H)$
over the distinct hyperplanes $H$ of the form $H_L(g)$ with
$g\in\Omega$. Let $p\in T-x$. Since $p\in X$, a hyperplane $H_L(g)$
containing $x$ does not contain $p$ if and only if $L\ne\cl_A\{x,p\}$,
and hence at $p$ the third equation in \eqref{eq:hyperplane-weights} becomes
\[
                  \sum_{L\ni x}a_{x,L}=a_{x,\cl_A\{x,p\}} .
\]
In rank three, all lines of $A$ through $x$ have the form $\cl_A\{x,p\}$
with $p\in T-x$, and at least two lines of $A$ pass through $x$. It
follows that $a_{x,L}=0$ for all incident pairs $x\in L$. Elements $p\in
X-T$ impose no further conditions, since $H_L(g)\cap X=\cl_B L$ does not
depend on $g$ and $a_{x,L}=0$.

Each element $g\in\Omega$ lies outside $X$ and belongs to a unique
hyperplane $H_L(g)$ in the family attached to a line $L$ of $A$. Once
$a_{x,L}=0$, the remaining equations in \eqref{eq:hyperplane-weights} reduce to
\[
      \sum_{x\in L} w_{x,L}(g)=0,\qquad
      \sum_{L\ni x} w_{x,L}(g)=u_x(X),
\]
from which we obtain $\sum_{x\in T}u_x(X)=0$ by summing over $x\in T$.
Choose an element $g_0\in\Omega$ and set
$z_g(x,L)=w_{x,L}(g)-w_{x,L}(g_0)$ for $g\in\Omega$. Then
$(z_g)\in\mathcal F$, and its class in $\mathcal
F/\operatorname{diag}\mathcal Z$ does not depend on $g_0$.

Conversely, let $(z_g)\in\mathcal F$. Let $c_{x,L}$ be the unweighted
average of $z_g(x,L)$ over the equivalence classes of $\sim_L$, and set
\[
           w_{x,L}(g)=z_g(x,L)-c_{x,L},\qquad
           u_x(X)=-\sum_{L\ni x}c_{x,L}.
\]
Then $a_{x,L}=0$ by definition, and $\sum_{x\in L}c_{x,L}=0$ since
$z_g\in\mathcal Z$ for all $g\in\Omega$. These scalars satisfy
\eqref{eq:hyperplane-weights} and are unchanged when we add an element of
$\operatorname{diag}\mathcal Z$ to $(z_g)$, so we obtain the inverse map
for \eqref{graphformula}.

To check that equality holds in \eqref{eq:basis-cycle-bound}, note that on any line
$L$ of $A$ the boundary map identifies $O_L$ with the space of functions
on $L$ whose values sum to zero. Since the augmented Orlik--Solomon
complex of $A$ is exact in degree two, the boundary components
$\partial_{A,L}$ identify $O_A$ with $\mathcal Z$. In $B/\cl_B L$, two
elements $g,g'\in\Omega$ are parallel if and only if $g\sim_L g'$. When
$b=1$, a map $\Theta\in\mathcal D$ in Theorem~\ref{thm:basis-cycle-bound} sends
$(\mathbf u_g)_{g\in\Omega}$ to a family $(\Theta(\mathbf
u_g))_{g\in\Omega}$ in $\mathcal F$, and conversely any family in
$\mathcal F$ comes from a map in $\mathcal D$ that is zero on all labels
in $X$. The differences $\mathbf u_g-\mathbf u_{g_0}$ for
$g\in\Omega\setminus\{g_0\}$ form a basis of $Z_{\rm ind}(P)$ since
$r(P)=1$, and hence two maps in $\mathcal D$ have the same restriction
to $Z_{\rm ind}(P)$ if and only if their families in $\mathcal F$ differ
by a constant family in $\operatorname{diag}\mathcal Z$. Together with
\eqref{graphformula}, this description shows that equality holds in
\eqref{eq:basis-cycle-bound}. Finally, since $\dim\mathcal Z=|\mu_A(\oo,T)|$, we
obtain the stated upper bound, with equality whenever $\mathcal
F=\mathcal Z^\Omega$.
\end{proof}

If $T$ consists of three independent points, then the incidence graph of
$A$ is a $6$-cycle, so $\dim\mathcal Z=1$ and a cycle in $\mathcal Z$ is
determined by its value on a single edge. In that case $\dim C_T^1(B)$
is one less than the number of equivalence classes on $\Omega$ under the
equivalence relation generated by the three relations $\sim_L$. At the
other extreme, suppose we adjoin $m\ge1$ coloops to a simple matroid $A$
of rank three and truncate the direct sum to rank four. All equivalence
classes of all relations $\sim_L$ are then singletons, and at $T=E(A)$
the lower bound after Theorem~\ref{commonclosures} holds with equality.

\section{Non-degeneracy of paving matroids}\label{sec:paving}

Let $M$ be a paving matroid of rank $r\ge4$ on an $n$-element ground set
$E$, where $n>r$. Xie and Zhang~\cite[Proposition~4.3]{XZ} showed that
$q_j(M)>0$ for $0\le j<\topdeg$, and the sparse paving matroids for
which $\deg P_M(t)<\topdeg$ were characterized in earlier
work~\cite[Theorem~5.2]{XZZ}. We determine when the coefficient of
$t^{\topdeg}$ in $P_M(t)$ is nonzero for a paving matroid. When $r\ge5$
is odd and $M$ has no coloops, we bound this coefficient by comparing
the cardinalities of two hyperplanes spanned by $(r-1)$-element subsets
of a randomly chosen basis.

\begin{proof}[Proof of Theorem~\ref{thm:paving}]
We have $d(M)=\deg P_M(t)=\deg Q_M(t)$ by Theorem~\ref{support}. Since
$M$ is a paving matroid of rank $r$, all $(r-1)$-element subsets of $E$
are independent. In particular, $M$ is simple, any $(r-1)$-element
subset of $E$ spans a unique hyperplane, and two distinct hyperplanes
meet in at most $r-2$ elements.

If $M$ has a coloop $e$, then all $(r-1)$-element subsets of $E-e$ are
bases of $M\del e$, so $M=U_{r-1,n-1}\oplus U_{1,1}$ and
$Q_M(t)=Q_{U_{r-1,n-1}}(t)$. Since $n-1>r-1$, we see from the formula of
Gao and Xie~\cite[Theorem~3.3]{GX} for uniform matroids that $d(M)=\deg
Q_{U_{r-1,n-1}}(t)=\lfloor(r-2)/2\rfloor$.

Assume from now on that $M$ has no coloops, which means that $|E-H|\ge2$
for all hyperplanes $H$ of $M$. When $r\ge6$ is even, pick an element
$e\in E$. All $(r-2)$-element subsets of $E-e$ are independent in $M/e$,
and $(M/e)^*=M^*\del e$ is loopless, so $M/e$ is a coloopless paving
matroid of odd rank $r-1$ on $n-1>r-1$ elements. We have $P_M(t)\succeq
P_{M/e}(t)$ by Theorem~\ref{product} at $\{e\}$, and both polynomials
have degree at most $(r-2)/2$. Hence it suffices to consider $r=4$ and
odd ranks $r\ge5$.

Let $\mathcal H$ be the set of hyperplanes of $M$. Suppose first that
$r=4$. Choose a hyperplane $H\in\mathcal H$ of largest size $h=|H|\ge3$,
and write $k=n-h\ge2$. Since all three-element subsets of $E$ are
independent, if we take one point in $E-H$ and two points in $H$ we
obtain a hyperplane whose intersection with $H$ consists of those two
points. Hence a point of $E-H$ belongs to $\binom{h}{2}$ hyperplanes
that meet $H$ in two points, whereas by the maximality of $h$ no such
hyperplane contains more than $h-2$ points of $E-H$. When we count
incidences between $E-H$ and these hyperplanes and use $p_1(M)=|\mathcal
H|-n$~\cite[Proposition~2.12]{EPW}, we obtain
\[
 p_1(M)=|\mathcal H|-n\ge 1+\frac{k}{h-2}\binom h2-h-k
 \ge \frac{2}{h-2}>0,
\]
where we used $k\ge2$ in the second step.

Suppose next that $r=2i+1\ge5$, and set $m=n-r$. For a hyperplane
$H\in\mathcal H$, write $x_H=|H|-r+1$, which satisfies $0\le x_H<m$
since $M$ has no coloops. Given an integer $x\ge0$, set
$A_x=p_i(U_{r,r+x})=q_i(U_{r,r+x})$ by \eqref{inversion}. By the
relaxation formula of Ferroni, Nasr, and Vecchi~\cite[Corollary~4.2 and
Theorem~4.4]{FNV}, each hyperplane $H$ of size at least $r$ contributes
$-\bigl(A_{x_H}-p_i(U_{2i,2i+x_H})\bigr)=-A_{x_H}$ to $p_i(M)$, since
$\deg P_{U_{2i,2i+x_H}}(t)\le i-1$. Hyperplanes of size $r-1$ have
$A_0=p_i(U_{r,r})=0$, so we can sum over all $H\in\mathcal H$. From the
formula of Gao and Xie~\cite[Theorem~3.3]{GX} for $x\ge1$, we have
\[
 p_i(M)=A_m-\sum_{H\in\mathcal H}A_{x_H},\qquad
 A_x=\binom{r+x}{r}\binom ri\frac{x}{(x+i)(x+i+1)}
 \quad(x\ge0).
\]
To compare $A_m$ and the terms $A_{x_H}$ with the same binomial sum, we
set
\[
 R_x=\frac{(x+i)(x+i+1)}{x+1}=x+2i+\frac{i(i-1)}{x+1},
 \qquad a_x=1-\frac{i(i+1)}{(x+i)(x+i+1)},
\]
for which
\[
 \frac{rA_x}{\binom ri}=\binom{r+x}{r-1}\frac{x}{R_x}
                       =\binom{r+x-1}{r-1}a_x.
\]
An $(r-1)$-element subset of $E$ is contained in a unique hyperplane,
and hence $\sum_{H\in\mathcal H}\binom{|H|}{r-1}=\binom{n}{r-1}$. When
we use the first expression for $A_m$ and the second for $A_{x_H}$, we
obtain
\begin{equation}\label{eq:paving-degree}
 \frac{rR_m}{\binom ri}p_i(M)
 =\sum_{H\in\mathcal H}\binom{|H|}{r-1}(m-R_m a_{x_H}).
\end{equation}

To estimate the right-hand side of \eqref{eq:paving-degree}, we compare
two hyperplanes obtained from one basis. Choose a basis $B$ of $M$
uniformly at random, and choose an ordered pair $(e,f)$ of distinct
elements of $B$ uniformly at random. Write $H_z=\cl(B-z)$ for $z\in B$,
and set $X=x_{H_e}$ and $Y=x_{H_f}$. The hyperplanes $H_e$ and $H_f$ are
distinct since $e\in H_f-H_e$ and meet in the $(r-2)$-element set
$B-\{e,f\}$. Thus $r+X+Y=|H_e\cup H_f|\le n$, and we have $X+Y\le m$.

Let $H\in\mathcal H$, and write $h=|H|$ and $x=x_H$. We have $H_e=H$ if
and only if $B-e$ is an $(r-1)$-element subset of $H$ and $e$ lies in
$E-H$, which has $m+1-x$ elements. If $b$ is the number of bases of $M$,
then the $rb$ pairs $(B,e)$ are equally likely, and hence
$\Pr(H_e=H)=\binom{h}{r-1}(m+1-x)/(rb)>0$.

To match the weight $\binom{h}{r-1}$ in \eqref{eq:paving-degree}, we
define $d_x=(x+1)(m+1-x)$ so as to cancel the factor $m+1-x$. Since
$d_X-d_Y=(X-Y)(m-X-Y)$, the distribution of $(X,Y)$ is symmetric in $X$
and $Y$, and $X+Y\le m$, we find
\[
 \mathbb E\left[\frac{Y-X}{d_X}\right]
 =\frac12\mathbb E\left[\frac{(X-Y)^2(m-X-Y)}{d_Xd_Y}\right]\ge0.
\]

We claim that the expectation of $Y$ given $H_e=H$ satisfies
\[
 \mathbb E[Y\mid H_e=H]\le \frac{(i+1)(m-x)}{2R_x}.
\]
Conditioned on $H_e=H$ and a fixed element $e\in E-H$, the subset
$S=B-\{e,f\}$ is uniform over all $(r-2)$-element subsets of $H$, since
for any such subset $S$ there are $x+1$ choices for $f\in H-S$. Take a
point $g\notin H+e$ and examine those $(r-2)$-element subsets
$S\subseteq H$ satisfying $g\in\cl(S+e)$. As $S$ varies, the hyperplanes
$\cl(S+e)$ are pairwise distinct since $\cl(S+e)\cap H=S$. Whenever two
such hyperplanes both contain $g$, their intersection contains $e$, $g$,
and $S\cap S'$, which implies $|S\cap S'|\le r-4$. Consequently, an
$(r-3)$-element subset of $H$ is contained in at most one such subset
$S$, and an $(r-1)$-element subset of $H$ contains at most one such
subset $S$. From these two incidence bounds we obtain
\[
 \Pr(g\in\cl(S+e))
 \le\min\left\{\frac{\binom h{r-3}}{(r-2)\binom h{r-2}},
 \frac{\binom h{r-1}}{(x+1)\binom h{r-2}}\right\}
 =\frac{1}{\max\{x+2,2i\}}.
\]
When $(i,x)=(2,2)$, the subsets $S$ of the six-element set $H$ with
$g\in\cl(S+e)$ are three-element subsets, no two of which share more
than one element. An element of $H$ lies in at most two such triples, so
there are at most four triples in all and $\Pr(g\in\cl(S+e))\le
4/\binom{6}{3}=1/5$. Define $D_x=5$ when $(i,x)=(2,2)$ and
$D_x=\max\{x+2,2i\}$ in all other cases. Then $\Pr(g\in\cl(S+e))\le
1/D_x$ for all $i$ and $x$.

The random variable $Y$ is the number of elements $g\notin H+e$ in $H_f$
since $H_f=\cl(S+e)$ intersects $H+e$ in the $r-1$ elements of $S+e$.
When we sum $\Pr(g\in\cl(S+e))$ over the $m-x$ elements $g\notin H+e$
and average over $e\in E-H$, we obtain $\mathbb E[Y\mid
H_e=H]\le(m-x)/D_x$. To prove the claimed upper bound on $\mathbb
E[Y\mid H_e=H]$, it suffices to verify that $2R_x\le(i+1)D_x$.

Assume first that $i\ge3$. If $x\le 2i-2$, then $D_x=2i$, and since
$2i-1\le i(i-1)$ we have $R_x-i(i+1)=x(1-i(i-1)/(x+1))\le0$. When $x\ge
2i-2$ we have $D_x=x+2$, and the quotient
\[
 \frac{R_x}{x+2}=1+\frac{2i-2}{x+2}+
 \frac{i(i-1)}{(x+1)(x+2)}
\]
is a decreasing function of $x$. Thus $R_x/(x+2)\le R_{2i-2}/(2i)$ and
$2R_x\le(i+1)(x+2)$. For $i=2$ the values of $2R_x/3$ at $x=0,1,2$, and
$3$ are $4,4,40/9$, and $5$, respectively, so $2R_x/3\le D_x$ for
$x\le3$. When $x\ge3$, the quotient $R_x/(x+2)$ is again decreasing in
$x$.

Next, we combine these estimates to show that $p_i(M)>0$. We have the
algebraic identities
$R_m-R_x=(m-x)\bigl(1-\frac{i(i-1)}{(m+1)(x+1)}\bigr)$,
$(x+1)(1-a_x)=i(i+1)/R_x$, and $(x+1)(R_xa_x-x)=2ix$. Together with this
upper bound on $\mathbb E[Y\mid H_e=H]$, these identities yield
\[
 (x+1)(m-R_ma_x)
 =\frac{i(i+1)(m-x)}{R_x}-2ix+
 \frac{i(i-1)(m-x)a_x}{m+1}
 \ge 2i\bigl(\mathbb E[Y\mid H_e=H]-x\bigr).
\]
If $x>0$, then the third term in the middle expression is strictly
positive since $i\ge2$, $a_x>0$, and $x<m$. When we divide by $d_x$,
take the expectation over $H_e$, and use \eqref{eq:paving-degree} on the
left-hand side, we find
\[
 \frac{R_m}{b\binom ri}p_i(M)
 =\mathbb E\left[\frac{m-R_ma_X}{m+1-X}\right]
 \ge 2i\,\mathbb E\left[\frac{Y-X}{d_X}\right]\ge0.
\]
Since $\Pr(H_e=H)>0$ for all $H\in\mathcal H$, the first inequality is
strict as soon as some hyperplane has $x_H>0$. In the remaining case all
hyperplanes satisfy $x_H=0$, so $p_i(M)=A_m>0$ since $m=n-r>0$.
\end{proof}

\section{Non-unimodal inverse Kazhdan--Lusztig polynomials}\label{shape}

The nonzero coefficients of $Q_M(t)$ occupy an interval of consecutive
degrees by Theorem~\ref{support}, yet the coefficient sequence of
$Q_M(t)$ need not be unimodal. In this section we construct an infinite
family of simple connected matroids $M$ of rank $11$ satisfying
$q_1(M)>q_2(M)<q_3(M)$, obtained as parallel connections of two matroids
indexed by prime powers $x$ and $y$.

We examine the leading terms of $q_1(M)-q_2(M)$ and $q_3(M)-q_2(M)$ as
$x$ and $y$ tend to infinity with $x/y$ fixed. The terms of total degree
$45$ in $x$ and $y$ cancel in both differences, and the homogeneous
parts of total degree $44$ are
\[
   x^{34}y^9\bigl(x-\tfrac92y\bigr)
   \qquad\text{and}\qquad \tfrac12 x^{34}y^{10},
\]
respectively. The first expression is negative when $x=y$, whereas for
$x=5y$ both homogeneous parts equal $\tfrac12 x^{34}y^{10}$ and are
larger than all terms of lower total degree once $y=5^m$ is sufficiently
large.

\subsection{Parallel connections of free extensions}

We begin by computing $Q_M(t)$ when $M$ is a parallel connection of two
free extensions. Let $N$ be a loopless matroid of rank $d\ge3$. We write
$T_b(N)$ for its truncation to rank $b$ and $N^+$ for its free extension
by a new element $e$. Then $N^+$ has rank $d$, its circuits containing
$e$ are the sets $B+e$ as $B$ ranges over the bases of $N$, and
$N^+/e=T_{d-1}(N)$. Throughout this section we omit the variable $t$
from polynomials in $\mathbb Z[t]$, writing $f(t^{-1})$ when $t$ is
replaced by $t^{-1}$, and set
\[
 C_N=Q_{T_{d-1}(N)},\qquad H_N=h_e(N^+),\qquad D_N=D_e(N^+).
\]

Let $L$ and $R$ be loopless matroids of ranks $7$ and $5$ on disjoint
ground sets, and let $M=\Par_e(L^+,R^+)$ be the parallel connection of
their free extensions, which has rank $11$. The matroid $M$ is connected
since each element of $M$ belongs to a circuit containing $e$. We claim
that
\begin{equation}\label{joint}
 Q_M=C_L C_R+D_L C_R+D_R C_L+[(1-t)H_L H_R]_{\le5},
\end{equation}
where $[f]_{\le5}$ denotes the sum of the terms of $f$ of degree at most
$5$ in $t$.

Observe first that if a loopless matroid has a connected component $K$
not containing $e$, then the sum over the flats of $K$ factors out of
the definition of $D_e$ and is equal to $(\mathbf Q*\mathbf
Q^{-1})(\oo,E(K))=0$ since $K$ is nonempty. Hence $D_e$ is zero on any
disconnected loopless matroid.

A flat of $M$ containing $e$ has the form $X_L\cup X_R$, where $X_L$ and
$X_R$ are flats of $L^+$ and $R^+$ containing $e$. The set $\{e\}$ is a
flat in both $L^+$ and $R^+$, and $e$ is a coloop of the restriction to
any proper flat containing $e$. If $\{e\}<X_L<E(L^+)$, then the nonempty
set $X_L-e$ is a union of connected components of $M|(X_L\cup X_R)$ that
do not contain $e$, and the same holds when $\{e\}<X_R<E(R^+)$.

Only the four flats $\{e\}$, $E(L^+)$, $E(R^+)$, and $E(M)$ have nonzero
terms in \eqref{pointed}. At the first three flats we have
$D_e(M|\{e\})=1$, $D_e(M|E(L^+))=D_L$, and $D_e(M|E(R^+))=D_R$, while
the corresponding contractions are
\[
 M/e=T_6(L)\oplus T_4(R),\qquad M/E(L^+)=T_4(R),\qquad
 M/E(R^+)=T_6(L).
\]
The term at $E(M)$ is $D_e(M)=[(1-t)H_LH_R]_{\le5}$ by
Proposition~\ref{parallel} and \eqref{strings}, and \eqref{pointed}
becomes \eqref{joint}.

We now express $C_N$ and $H_N$ in terms of the sums
$A_g(N)=\sum_{r(F)=g}Y_{N|F}$ of inverse $Z$-polynomials over flats of
rank $g$ and their alternating sums $U_b(N)=\sum_{0\le g<b}(-1)^{b-1-g}
A_g(N)$. Fix an integer $b$ with $1\le b\le d$. Since the proper flats
of $T_b(N)$ are the flats of $N$ of rank smaller than $b$, when we
evaluate $\mathbf Q=\mathbf Y*\zeta_{-t}$ between $\oo$ and $E(N)$ in
$\LL(T_b(N))$ we obtain
$Q_{T_b(N)}=Y_{T_b(N)}+\sum_{g<b}(-t)^{b-g}A_g(N)$. Both $Y_{N|F}$ and
$Y_{T_b(N)}$ are palindromic of formal degrees $r(F)$ and $b$. If we
replace $t$ by $t^{-1}$ and multiply by $t^b$, we find
\begin{equation}\label{recover}
 Y_{T_b(N)}=U_b(N)+t^b Q_{T_b(N)}(t^{-1}),\qquad
 q_i(T_b(N))=[t^i]U_b(N)-[t^{b-i}]U_b(N)\quad(2i<b),
\end{equation}
where the formula for $q_i(T_b(N))$ follows by comparing the
coefficients of $t^i$ and $t^{b-i}$ and using
$[t^i]Y_{T_b(N)}=[t^{b-i}]Y_{T_b(N)}$ together with $\deg
Q_{T_b(N)}<b/2$.

In the sum defining $H_N=h_e(N^+)$, the flats of $N^+$ omitting $e$ are
the proper flats of $N$. For any hyperplane $F$ of $N$ we have
$F^+=E(N^+)$, and hence the hyperplanes of $N$ together contribute
$A_{d-1}(N)$. When $F$ is a flat of $N$ of rank at most $d-2$, the
restriction of $N^+$ to $F$ coincides with that of $N^+/e$, while
$[F^+,E(N^+)]$ in $\LL(N^+)$ is isomorphic to $[F,E(N)]$ in
$\LL(N^+/e)=\LL(T_{d-1}(N))$. Across all flats $F$ with $r(F)\le d-2$,
these summands match the terms for proper flats in $(\mathbf Y*\mathbf
Y^{-1})(\oo,E(N))=0$ on $T_{d-1}(N)$, which sum to $-Y_{T_{d-1}(N)}$.
Combining $A_{d-1}(N)=U_d(N)+U_{d-1}(N)$ with \eqref{recover} at
$b=d-1$, we obtain
\begin{equation}\label{free}
 H_N=A_{d-1}(N)-Y_{T_{d-1}(N)}=U_d(N)-t^{d-1} C_N(t^{-1}).
\end{equation}

\subsection{The projective Gabidulin matroid}\label{gabidulin}

Let $x$ and $y$ be prime powers, and take $L=T_7(G\oplus U_{2,2})$ and
$R=\PG(4,y)$, where $G=G_{6,x}$ is the projective Gabidulin matroid of
B\'erczi, Coron, Eur, and Li~\cite[Construction~A.2]{BCEL}. We describe
$G$ directly through its bases so that we can compare $A_5(G)$ with a
direct sum.

Write $K=\mathbb F_{x^5}$, realize $\PG(9,x)$ on the $\mathbb
F_x$-vector space $K\oplus K$, and adjoin a coloop $e_c$ for each
element $c\in K$ to form $B=\PG(9,x)\oplus U_{x^5,x^5}$. Given a tuple
$(a_0,\ldots,a_4)\in K^5$, we define the linearized polynomial and
subset
\[
 \phi(z)=\sum_{j=0}^4 a_jz^{x^j},\qquad
 F_\phi=\mathbb P(\operatorname{graph}\phi)\cup\{e_{a_4}\}.
\]
Here $F_\phi$ is a flat of $B$ whose restriction is isomorphic to
$J=\PG(4,x)\oplus U_{1,1}$. The difference of two distinct polynomials
of this form has at most $x^4$ roots in $K$, and at most $x^3$ roots
whenever their top coefficients $a_4$ agree. Since $|K|=x^5$, these
$x^{25}$ polynomials define distinct $\mathbb F_x$-linear maps $K\to K$
and hence give all such maps. Two distinct graphs intersect in dimension
at most $4$ over $\mathbb F_x$, and in dimension at most $3$ when the
corresponding flats $F_\phi$ share their coloop, which means that the
$x^{25}$ flats $F_\phi$ meet pairwise in rank at most $4$ in $B$.

To form $G$, we remove from $T_6(B)$ all bases lying inside the flats
$F_\phi$. For any five-element independent subset $I$ of $B$, let $H_I$
be the unique flat $F_\phi$ containing $I$ if one exists, and set
$H_I=\cl_B(I)$ otherwise. Since $H_I$ is a proper flat of $B$, we can
extend $I$ to a retained basis, and $I+u$ is a retained basis if and
only if $u\notin H_I$. To check basis exchange, let $B_1$ and $B_2$ be
retained bases and pick $u\in B_1-B_2$. With $I=B_1-u$, the basis $B_2$
cannot lie inside $H_I$, so $u$ may be replaced by any element of
$B_2-H_I$.

Thus the retained bases define a matroid $G$. Every five-element
independent subset $I$ of $B$ has closure $H_I$ in $G$. All independent
sets of size at most five in $B$ extend to retained bases, and hence $G$
and $B$ have the same flats of rank at most $4$. The flats of $B$ of
rank $5$ inside a flat $F_\phi$ merge into a single hyperplane whose
restriction is $T_5(J)$, while all other flats of $B$ of rank $5$ remain
hyperplanes.

To compare the flats of $G$ with the construction of B\'erczi, Coron,
Eur, and Li~\cite[Proposition~A.3]{BCEL}, consider an $\mathbb
F_x$-linear subspace of $K\oplus K$ that intersects $0\oplus K$ only at
the origin. A five-dimensional subspace of this kind is the graph of a
unique map $\phi$. A four-dimensional subspace of this kind lies in the
graph of a unique map $\phi$ for any given coefficient $a_4$ by
polynomial interpolation~\cite[Lemma~A.1]{BCEL}. Those two classes of
subspaces correspond inside $F_\phi$ to the flats of $B$ of rank $5$
having zero and one coloop. No flat of $B$ of rank $5$ lies in two
distinct flats $F_\phi$, and hence the $x^{25}$ flats $F_\phi$ replace
the contribution $A_5(J)$ of their flats of rank $5$ by $Y_{T_5(J)}$. We
obtain
\begin{equation}\label{replace}
 A_5(G)=A_5(B)+x^{25}\bigl(Y_{T_5(J)}-A_5(J)\bigr).
\end{equation}

\subsection{A strict local minimum in degree two}

The matroids $L$ and $R$ of Section~\ref{gabidulin} are simple, and
hence the free extensions $L^+$ and $R^+$ and the parallel connection
$M=\Par_e(L^+,R^+)$ are simple connected matroids of ranks $7$, $5$, and
$11$, respectively. We now combine \eqref{joint}--\eqref{replace} with
asymptotic expansions of Gaussian binomial coefficients to compare
$q_1(M)$, $q_2(M)$, and $q_3(M)$.

\begin{proof}[Proof of Theorem~\ref{valley}]
For $M=\Par_e(L^+,R^+)$, we compute the terms of the two highest total
degrees in $x$ and $y$. All asymptotic estimates hold coefficientwise in
$t$, and we write $s_i=1+t+\cdots+t^i$. In terms of Gaussian binomial
coefficients, for $0\le g\le n$ we have
\[
 A_g(\PG(n-1,x))=
 \genfrac{[}{]}{0pt}{}{n}{g}_x\sum_{i=0}^g\genfrac{[}{]}{0pt}{}{g}{i}_x
        x^{\binom i2+\binom{g-i}2}t^i,\qquad
 A_g(U_{n,n})=\binom ng(1+t)^g.
\]
For $M=\PG(n-1,x)$ or $U_{n,n}$, every interval $[F,H]$ of $\LL(M)$ is
modular and $Q_{(M|H)/F}=|\mu(F,H)|$. The formulas follow from $\mathbf
Y=\mathbf Q*\zeta_{-t}^{-1}$ together with
$\zeta_{-t}^{-1}(F,H)=\mu(F,H)(-t)^{r(H)-r(F)}$. On direct sums we have
$A_g(N\oplus N')=\sum_{i+j=g}A_i(N)A_j(N')$. When $0<i<g$, we see from
the product formula that the two leading coefficients of
$\genfrac{[}{]}{0pt}{}{g}{i}_x$ in $x$ are both equal to one, so for
$2\le g\le n$ we have
\begin{equation}\label{geom}
 A_g(\PG(n-1,x))=x^{g(n-g)+\binom g2}
 \left(s_g+\frac{\one_{g<n}s_g+t s_{g-2}}x+O(x^{-2})\right).
\end{equation}

Set $A=A_5(G)$. The flats containing $b$ coloops contribute
$\binom{x^5}{b}(1+t)^b A_{g-b}(\PG(9,x))$ to $A_g(B)$. This contribution
has degree $(g-b)(10-g+b)+\binom{g-b}{2}+5b$ in $x$. That degree is at
most $30$ when $g\le4$, and equals $35-\binom{b}{2}$ when $g=5$. Modulo
$t^3$, we have $Y_{T_5(J)}-A_5(J)\equiv U_5(J)-A_5(J)=-U_6(J)\equiv
-Y_J$ by \eqref{recover} for $b=5$ and $b=6$. When we add the correction
in \eqref{replace} to the term for one coloop in $A_5(B)$, the terms of
degree $35$ in $x$ cancel modulo $t^3$ and leave
\[
 (1+t)\left(x^5 A_4(\PG(9,x))-x^{25}Y_{\PG(4,x)}\right)
       \equiv x^{34}(1+t)s_4+O(x^{33}).
\]
The terms in $A_5(B)$ for zero and two coloops come from \eqref{geom},
while every term with $b\ge3$ has degree at most $32$ in $x$. Since $A$
is palindromic of formal degree $5$ in $t$, its first three coefficients
determine the remaining three, and using $s_5+t s_3=(1+t)s_4$ we obtain
\[
 A=x^{35}s_5+x^{34}\left(2(1+t)s_4+
                  \tfrac12(1+t)^2s_3\right)+O(x^{33}).
\]
For $L=T_7(G\oplus U_{2,2})$, we have $U_6(L)=A+O(x^{30})$ from the
bounds on the degree in $x$ for $g\le4$. The flats of rank $6$
containing exactly one of the two elements of $U_{2,2}$ contribute
$2(1+t)A$ to $A_6(L)$, and hence
$U_7(L)=A_6(L)-U_6(L)=Y_G+(1+2t)A+O(x^{30})$. Modulo $t^4$, we have
$Y_G\equiv A+O(x^{30})$ by \eqref{recover}. Since $t^6 A(t^{-1})=tA$ by
palindromicity, we deduce from \eqref{recover}, \eqref{free}, and
\eqref{strings} that modulo $t^4$,
\begin{align*}
 C_L&\equiv (1-t)A+O(x^{30})
     \equiv x^{35}+x^{34}\left(\tfrac52+3t+\tfrac12t^2\right)+O(x^{33}),\\
 D_L&\equiv (1-t)H_L\equiv 2(1+t)C_L+O(x^{30}).
\end{align*}
For $R=\PG(4,y)$, we have $U_4(R)=y^9s_3+O(y^8)$ by \eqref{geom}, while
$H_R\equiv U_5(R)\equiv Y_R$ modulo $t^3$ by \eqref{recover} and
\eqref{free}. Since $H_R$ is palindromic of formal degree $4$, we obtain
\[
 C_R=y^9+O(y^8),\qquad H_R=y^{10}s_4+y^9t s_2+O(y^8),
 \qquad D_R=y^{10}+y^9t+O(y^8).
\]

All Gaussian binomial coefficients are polynomials in the field size, as
is $\binom{x^5}{b}$ for a fixed integer $b\ge0$, and hence the
coefficients in \eqref{joint} are polynomials in $x$ and $y$. Modulo
$t^4$ we have $(1-t)H_LH_R\equiv D_LH_R$. Up to terms of total degree at
most $43$ in $x$ and $y$, the expression \eqref{joint} reduces modulo
$t^4$ to
\[
 Q_M\equiv C_L W,\qquad W=(3+2t)C_R+D_R+2(1+t)H_R.
\]
The coefficients of $1,t,t^2$, and $t^3$ in $W$ are
\[
 y^{10}(3,4,4,4)+y^9(3,5,4,4)+O(y^8).
\]
When we multiply $W$ by $C_L$, the terms of total degrees $45$ and $44$
in $(q_1(M),q_2(M),q_3(M))$ sum to
\[
 4x^{35}y^{10}(1,1,1)+x^{35}y^9(5,4,4)
      +x^{34}y^{10}(19,\tfrac{47}2,24).
\]
At $y=5^m$ and $x=5y$, both $q_1(M)-q_2(M)$ and $q_3(M)-q_2(M)$ have
positive leading term $5^{34}y^{44}/2$, so $q_2(M)$ is a strict local
minimum for all sufficiently large integers $m$. Since $|E(M)|$
increases strictly with $m$, these matroids are pairwise nonisomorphic.
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process}

During the preparation of this manuscript, the authors used AI-assisted
tools to explore proofs and examples, to write and check code, to verify
references, and to improve the English. The authors have reviewed part
of the manuscript and will continue to check the proofs and refine the
exposition. They take full responsibility for the content of the
manuscript.

\end{document}